\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage{lmodern,microtype,booktabs,tabularx,longtable,array,enumitem,tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{23,66,110}
\definecolor{teal}{RGB}{0,112,112}
\definecolor{gold}{RGB}{176,104,20}
\usepackage[colorlinks=true,citecolor=linkblue,urlcolor=linkblue,linkcolor=linkblue]{hyperref}
\hypersetup{pdftitle={The Motzkin--Schmidt strip problem: sharp inequalities, extremal geometry and higher occupancy},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\dist}{dist}

\newtheorem*{question}{Question}
\newcommand{\cP}{\mathcal P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\as}{\arcsin}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\per}{per}
\title[The Motzkin--Schmidt strip problem]{The Motzkin--Schmidt strip problem:\\ sharp inequalities, extremal geometry\\ and higher occupancy}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{15 December 2026}
\subjclass[2020]{52C10, 52A38, 31C15, 60G55, 11K38}
\keywords{Motzkin--Schmidt strip problem, pairwise width, Riesz energy, angular separation, projective stress, stationary point processes, quasiperiodic configurations}
\begin{document}
\begin{abstract}
We prove sharp inequalities for the Motzkin--Schmidt strip problem. For
each pair $p,q$ in a planar $n$-point set $P$, divide the $k$th smallest
triangle width through the pair by $|p-q|$ to obtain $x_{pq}$. Put
$\Omega(x)=2(1-\sqrt{1-x^2})$. For every $p$,
\[
 \sum_{q\ne p}\Omega(x_{pq})\le2k,\qquad \sum_{q\ne p}x_{pq}^2\le3k/2.
\]
Normalize the first sum by the sum of reciprocal distances from $p$ after
omitting its $k$ nearest neighbours. The total over $p$ is at most
$(1/2+o(1))k\operatorname{per}(\operatorname{conv}P)/\log(n/k)$ as
$n/k\to\infty$. All three constants are optimal.

If every four points require width at least $\delta>0$, omitting one
shortest pair gives $\delta^2\sum^*_{p\ne q}|p-q|^{-2}=O(T\log\log T/\log
T)$ as $T=\operatorname{diam}(P)/\delta\to\infty$. We extend this estimate
to narrow clusters containing more than half the allowed occupancy at every
finite depth. Under a covering and line-separation condition at scale
$n^{-1/2}$, three points in the unit square lie in a strip of width
$O(n^{-7/6})$.

With no collinear triple, the unnormalized triangle-gradient covariance
weighted by twice the area retains trace at least $(1/\pi-o(1))n^3\log n$
after removal of any $o(n)$ leading modes. Regular polygons attain this
order. The projective stresses of a strictly convex polygon are independent
for $n\ge7$. For $n=6$ they are dependent exactly when the vertices lie on
a conic.

At finite depth, independent thinning of a stationary shear-invariant
process with bounded velocities determines a countable set containing all
deleted velocities. For one-frequency rotations with Lipschitz profile
derivative and positive Lipschitz spacings, every point lies in a $k$-tuple
of width $O(k^4/N^2)$ uniformly in frequency and phase. In every $m$-point
subset with $k^4N^2=o(m^3)$, disjoint $k$-tuples of width $o(1/m)$ cover
all but $o(m)$ points.
\end{abstract}
\maketitle

\section{Introduction}

For a finite planar set $S$, let $w(S)$ be the least width of a closed
strip containing $S$. The width of a triangle is its smallest altitude;
a collinear triple therefore has width zero. For $2\le m\le n$, put
\[
 w_m(P)=\min_{\substack{S\subseteq P\\|S|=m}}w(S),\qquad
 \Phi_m(n)=\sup_{\substack{P\subset[0,1]^2\\|P|=n}}w_m(P).
\]
The Motzkin--Schmidt problem concerns the decay of $\Phi_3(n)$.
Bhowmick and Gottwald~\cite{BG} obtain the lower bound
$10^{-13}n^{-194/103}$ and upper asymptotic coefficients $3/4$
for three points and $5/3$ for four points.
The preprint contributed by Speciel~\cite{Speciel} gives
$\lim_{n\to\infty}n\Phi_3(n)=0$ by retaining the relative velocity
scales in random projections. The asymptotic order remains
undetermined. Bourgain asked whether for every $n$ one can place $n$ points
in the unit square with a uniform bound on the number in any strip
of width $1/n$. The stronger question is whether the maximum occupancy
tends to infinity uniformly over all configurations. By subdivision,
this is equivalent to $n\Phi_m(n)\to0$ for every fixed $m\ge4$.
See \cite[Section 7]{CPZ} and \cite[Section 6.2]{BG}.

This paper studies the information carried by individual pairs,
by the triangles attaining the minimum width, and by groups of
trajectories in a projection. The pairwise estimates still distinguish
a configuration when one collinear triple makes $w_3(P)=0$.
Their common-strip form controls prescribed endpoints at higher
occupancy. The extremal-geometry and covariance results describe
consequences of imposing all triangle constraints, while the
four-point estimates control the singular contribution of short
pairs. The rotation theorems establish higher occupancy for one and two
frequencies, with polynomial rates in the smooth one-frequency case.
We prove the finite estimates independently of the qualitative
limit in~\cite{Speciel}. The \hyperref[sec:results]{results table} lists the hypotheses and proof locations.

\subsection{Sharp inequalities for individual pairs}

Let $P$ consist of $n\ge3$ distinct points, and write
\[
 d_{pq}=|p-q|,\qquad D=\operatorname{diam}P,\qquad
 \mathcal P=\operatorname{per}(\operatorname{conv}P).
\]
The perimeter of a segment is twice its length. For $1\le k\le n-2$,
let $\delta_{pq,k}$ be the $k$th smallest member, with multiplicity,
of $\{w(\{p,q,r\}):r\in P\setminus\{p,q\}\}$. Equivalently,
\begin{equation}\label{intro:deletions}
 \delta_{pq,k}=
 \max_{\substack{B\subseteq P\setminus\{p,q\}\\|B|\le k-1}}
 \min_{r\in P\setminus(B\cup\{p,q\})}w(\{p,q,r\}).
\end{equation}
The omitted third points may depend on the pair.
Every triangle containing $p,q$ has width at most $d_{pq}$.
Define
\begin{equation}\label{intro:energy}
 \Omega(x)=2(1-\sqrt{1-x^2}),\qquad
 \mathcal E_k(P)=\sum_p\frac1{U_{p,k}}
       \sum_{q\ne p}\Omega(\delta_{pq,k}/d_{pq}),
\end{equation}
where $U_{p,k}$ is the reciprocal-distance sum after the $k$
nearest neighbours of $p$ have been omitted.

\begin{maintheorem}[Sharp pairwise estimates]
\label{intro:pairwise-main}\label{thm:sharp-intro}
For every $p\in P$,
\begin{equation}\label{intro:pointwise-main}
 \sum_{q\ne p}\Omega(\delta_{pq,k}/d_{pq})\le2k,
 \qquad
 \sum_{q\ne p}(\delta_{pq,k}/d_{pq})^2\le\frac{3k}{2}.
\end{equation}
Both coefficients $2$ and $3/2$ are optimal. Moreover, uniformly over all
configurations and all admissible $k$, as $n/k\to\infty$,
\begin{equation}\label{intro:sharp}
 \mathcal E_k(P)\le
 \left(\frac12+o(1)\right)\frac{k\mathcal P}{\log(n/k)}.
\end{equation}
The coefficient $1/2$ is optimal, with general-position examples
attaining the reverse inequality with $1/2-o(1)$.
\end{maintheorem}

The two row estimates hold at every point without a hypothesis on
its reciprocal potential. The weighted inequality combines information from
different points and gains the factor $\log(n/k)$. A finite local
version permits restriction to a subset and independent additional
omissions in the potentials (Theorem~\ref{sharp:local}).
The quadratic row bound uses the stronger angular constraint
that the sum of the forbidden half-angles, together with their
maximum, is at most $\pi$. The nonlinear weight $\Omega$ retains
the exact angular integral needed for the weighted coefficient.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,
  every node/.style={font=\small},line cap=round,line join=round]
\begin{scope}
\node[anchor=west,font=\bfseries\small] at (0,0)
  {(a) The third altitude};
\coordinate (p) at (.65,-2.05);
\coordinate (q) at (3.248,-.55);
\coordinate (r) at (3.248,-3.55);
\coordinate (h) at (3.248,-2.05);
\fill[teal!7] (p)--(q)--(r)--cycle;
\draw[teal,very thick] (p)--node[above left] {$d_{pq}$}(q);
\draw[gold,very thick] (p)--node[below left] {$d_{pr}$}(r);
\draw[thick] (q)--(r);
\draw[densely dashed,thick] (p)--node[above] {$h_p$}(h);
\draw ($(h)+(-.14,0)$)--++(0,.14)--++(.14,0);
\foreach \v in {p,q,r} \fill (\v) circle (1.5pt);
\node[left] at(p){$p$};\node[above] at(q){$q$};\node[below] at(r){$r$};
\draw[thin] ($(p)+(30:.57)$) arc[start angle=30,end angle=-30,radius=.57];
\node at ($(p)+(.83,0)$) {$\vartheta$};
\draw[teal] ($(q)+(-150:.43)$) arc[start angle=-150,end angle=-90,radius=.43];
\node[teal] at ($(q)+(-120:.68)$) {$\gamma_q$};
\draw[gold] ($(r)+(90:.43)$) arc[start angle=90,end angle=150,radius=.43];
\node[gold] at ($(r)+(120:.68)$) {$\gamma_r$};
\node[align=center] at (5.0,-1.8)
 {$h_p\ge a_q,a_r$\\[8pt]$\alpha_q\le\gamma_q$\\[4pt]$\alpha_r\le\gamma_r$};
\node at (3.35,-4.25)
 {$\alpha_q+\alpha_r\le\gamma_q+\gamma_r=\pi-\vartheta$};
\end{scope}
\begin{scope}[xshift=7.65cm]
\node[anchor=west,font=\bfseries\small] at (0,0)
  {(b) Antipodal forbidden arcs};
\coordinate (o) at (3.15,-2.04);
\fill[teal!10] (o)--++(90:1.34)
  arc[start angle=90,end angle=-90,radius=1.34]--cycle;
\fill[black!5] (o)--++(90:1.34)
  arc[start angle=90,end angle=270,radius=1.34]--cycle;
\draw[black!35] (o) circle(1.34);
\draw[teal,line width=2.5pt] ($(o)+(-30:1.45)$)
  arc[start angle=-30,end angle=90,radius=1.45];
\draw[gold,line width=2.5pt] ($(o)+(-90:1.22)$)
  arc[start angle=-90,end angle=30,radius=1.22];
\draw[black!45,densely dashed] ($(o)+(90:1.65)$)--($(o)+(-90:1.65)$);
\draw[teal,-{Latex[length=2mm]}] (o)--++(30:1.05);
\draw[gold,-{Latex[length=2mm]}] (o)--++(-30:1.05);
\fill ($(o)+(90:1.34)$) circle (1.8pt);
\fill ($(o)+(-90:1.34)$) circle (1.8pt);
\node[above right] at ($(o)+(90:1.55)$) {$\phi_C$};
\node[below right] at ($(o)+(-90:1.51)$) {$\phi_C+\pi$};
\node[teal,anchor=west] at ($(o)+(48:1.58)$) {$I_q$};
\node[gold,anchor=west] at ($(o)+(-48:1.52)$) {$I_r$};
\node at ($(o)+(-.65,0)$) {$-\mathcal A$};
\node[teal] at ($(o)+(.65,0)$) {$\mathcal A$};
\node at (3.15,-4.25) {$\mathcal A\cap(-\mathcal A)=\varnothing$};
\node at (3.15,-4.90)
 {$\displaystyle\sum_{q\in C}g_{pq}(\theta)
       \le|u_\theta\cdot u_{\phi_C}|$};
\end{scope}
\draw[black!18] (0,-5.5)--(14.65,-5.5);
\begin{scope}[yshift=-6.05cm]
\node[anchor=west,font=\bfseries\small] at (0,0)
  {(c) Clustered columns};
\foreach \x in {.75,2.05,3.35,4.65,5.95}{
  \draw[black!20] (\x,-.65)--(\x,-1.9);
  \foreach \y in {-.98,-1.16,-1.34,-1.52}
    \fill[teal] (\x,\y) circle (2.15pt);
}
\draw[gold,line width=2pt] (3.35,-1.16)--(3.35,-1.52);
\draw[<->,black!50] (.3,-.98)--node[left] {$\varepsilon$}(.3,-1.52);
\draw[<->] (.75,-2.1)--node[below] {$1+o(1)$}(5.95,-2.1);
\node at (3.35,-2.85) {$m\text{ columns},\quad k+1\text{ points per column}$};
\node at (3.35,-3.35) {$p,q\text{ in one column}$};
\node at (3.35,-4.15)
 {$\displaystyle\frac{\delta_{pq,k}}{d_{pq}}\longrightarrow1,
   \qquad\Omega(\delta_{pq,k}/d_{pq})\longrightarrow2$};
\end{scope}
\begin{scope}[xshift=7.65cm,yshift=-6.05cm]
\node[anchor=west,font=\bfseries\small] at (0,0)
  {(d) The sharp constants};
\node at (3.15,-.85)
 {$\displaystyle\Omega(\sin\alpha)=2(1-\cos\alpha)$};
\node at (3.15,-1.7)
 {$\displaystyle\sum_{q\ne p}\Omega(\delta_{pq,k}/d_{pq})\longrightarrow2k$};
\node at (3.15,-2.65)
 {$\displaystyle n=m(k+1),\qquad U_{p,k}\sim2n\log m$};
\node at (3.15,-3.65)
 {$\displaystyle\mathcal E_k(P)\sim\frac{k}{\log m}
       \sim\frac{k\mathcal P}{2\log(n/k)}$};
\end{scope}
\end{tikzpicture}
\caption{The angular mechanism and its sharpness. In (a), compatible
partners satisfy $w(p,q,r)\ge\max(a_q,a_r)$, where
$a_q=\delta_{pq,k}$ and $\alpha_q=\arcsin(a_q/d_{pq})$.
The altitude from $p$ makes the two oriented forbidden arcs disjoint
from their antipodes.  Panel (b) displays the equilateral equality
case; the two squared ratios at $p$ sum to $3/2$. A missing direction
controls the angular sum of the class, with integral $2$. Panels
(c)--(d) attain the coefficients $2$ and $1/2$ in
Theorem~\ref{intro:pairwise-main}.  The potential asymptotic in
(d) holds away from a vanishing proportion of the end columns;
the proof sums all columns.}
\label{fig:motzkin-mechanism}
\end{figure}

A short-column configuration explains the constants
(Figure~\ref{fig:motzkin-mechanism}). Put $k+1$ points in each of
$m$ very short vertical columns at spacing $1/m$. For a same-column
pair, only $k-1$ third points share its column. The next triangle
width is nearly the pair length, so its $\Omega$-weight is nearly
$2$. Removing the nearest $k$ neighbours removes the same-column
distances from the potential. The remaining reciprocal distances
form a harmonic sum of order $2m(k+1)\log m$. The local sum
approaches $2k$, while the weighted total approaches $k/\log m$
and the perimeter approaches $2$. For the potential-normalized quadratic weight $x^2$, microscopic
diamonds improve the lower coefficient to $9/32$, while the
upper coefficient is $1/2$. That optimal coefficient remains
undetermined; the sharp row coefficient $3/2$ is a separate result.

\paragraph{The angular mechanism.}
At a fixed point, colour the partner directions into $k$ classes
so that triangles within a class have width at least both pair
thresholds. A partner has at most $k-1$ earlier exceptions, which
makes this colouring possible. For a projection normal $u_\theta$,
let $\beta_{pq}$ be the signed projective angle from the projection
tangent to $pq$. The angular weight
\[
 g_{pq}(\theta)=
 \sin\bigl((\arcsin(\delta_{pq,k}/d_{pq})-|\beta_{pq}|)_+\bigr)
 \quad\text{satisfies}\quad
 \int_0^\pi g_{pq}(\theta)\,d\theta
 =\Omega(\delta_{pq,k}/d_{pq}).
\]
A class has at most two active partners. The altitude from their
common vertex bounds the union of their forbidden angular intervals;
this is what permits both sine weights to be added. A direction
outside those intervals gives an integral bound $2$ for a class.
For the weighted estimate, the same angle inequality dominates
projected distances outside a bounded exceptional set. It produces
a weighted energy on the projection line, where the critical kernel
$|y-y'|^{-1}$ gives the logarithm. Cauchy's perimeter formula then
integrates the projection range. The detailed two-partner
calculation accompanies Figure~\ref{fig:angular}.

The result also bounds the critical Riesz energy when the global
minimum width is positive. Pair sums indexed by $p\ne q$ are ordered.

\begin{theorem}[Critical Riesz energy]\label{thm:riesz}
If $0<t\le w_3(P)$, then for every $s>0$,
\begin{equation}\label{eq:finite-riesz}
 t^2\sum_{p\ne q}d_{pq}^{-2}
 \le\sum_{p\ne q}\Omega(\delta_{pq,1}/d_{pq})
 \le\frac{(\pi/t+10/s)\mathcal P}
              {2\log(1+\mathcal P/(\pi s))}.
\end{equation}
Consequently, as $D/t\to\infty$,
\[
 t^2\sum_{p\ne q}d_{pq}^{-2}
 \le\left(\frac\pi2+o(1)\right)
       \frac{\mathcal P}{t\log(D/t)}
 \le\left(\frac{\pi^2}2+o(1)\right)
       \frac{D/t}{\log(D/t)}.
\]
\end{theorem}

Angular separation bounds the reciprocal potential at each point
by $\pi/t$, so the finite pairwise theorem applies with a constant
normalizing weight. The exponent $2$ is critical in the plane.
This energy also occurs in Schmidt's approach to the Heilbronn
triangle problem; see Schmidt~\cite{Schmidt} and~\cite[Section 2]{CPZ}.

\subsection{The spectrum of triangle-gradient covariance}

For an unordered triple $T$, let $A_T$ be twice its area and let
$U_T:\mathbb R^n\to\mathbb R^2$ send scalar values on the points
to the gradient of their affine interpolant on $T$, with zero
columns outside $T$. Assume no collinear triple and define
\[
 V=\sum_TA_T,\quad Q=\sum_TA_TU_T^TU_T,\quad
 M=\sum_TA_TU_T,\quad B=Q-\frac{M^TM}{V}.
\]
Thus $B$ is the unnormalized area-weighted covariance of the
gradients, with their two output coordinates summed. Its kernel
is exactly the space of affine data. Write
$\lambda_1(B)\ge\cdots\ge\lambda_n(B)\ge0$.

\begin{maintheorem}[Covariance after removal of spectral modes]
\label{intro:covariance-main}
Uniformly over configurations with no collinear triple, for every
nonnegative integer sequence $r=o(n)$,
\[
 \sum_{j=r+1}^n\lambda_j(B)
 \ge\left(\frac1\pi-o(1)\right)n^3\log n.
\]
For each fixed $0<\rho<1/3$ there is a constant $c_\rho>0$ such that
\[
 \lambda_{\lfloor\rho n\rfloor+1}(B)\ge c_\rho n^2\log n
\]
for all sufficiently large $n$. Regular polygons satisfy
$\operatorname{tr}B=(2/\pi)n^3\log n+O(n^3)$, so the order of the
spectral-tail bound is optimal.
\end{maintheorem}

The result controls an extensive part of the spectrum, without a
positive lower bound for the strip parameter. The decisive fact
is the support of an interpolation map: each triangle uses three
vertex labels. If $E_j$ projects onto the rows of triangles
containing $j$ in the stacked gradient matrix, then
\[
 \sum_jE_j=3I,\qquad
 \sum_j\operatorname{tr}(\Pi E_j)=3\operatorname{rank}\Pi.
\]
A projection of small rank can have large overlap with the
supports of only a small number of labels. Remove those labels
and apply the raw angular harmonic sum to the remaining triangles.
This proves the spectral bound while including the centering
projection in the removed rank
(Theorem~\ref{spectral:tail}).

The same argument applies to the full $2n$-coordinate Fisher
information matrix $\mathsf F$ of the probability law $A_T/V$.
If its eigenvalues are $\eta_j$ in decreasing order, then
\[
 r=o(n)\quad\Longrightarrow\quad
 \sum_{j>r}\eta_j\ge
 \left(\frac{4\sqrt3}{\pi}-o(1)\right)\frac{\log n}{D^2}.
\]
For each fixed $0<\rho<1/3$, a linear number of its eigenvalues
are at least $c_\rho\log n/(nD^2)$
(Corollary~\ref{spectral:fisher}).

\subsection{Several witnesses in one strip}

Individual triangle witnesses may use different directions.
For prescribed endpoints define the common-strip statistic
\[
 \Delta_{pq,k}=
 \min_{\substack{S\subseteq P\\p,q\in S,\ |S|=k+2}}w(S).
\]
The witnesses and their strip direction are chosen together.
One has $\delta_{pq,k}\le\Delta_{pq,k}$, while $\Delta_{pq,k}$
may exceed $d_{pq}$.

\begin{maintheorem}[Common strips through prescribed pairs]
\label{intro:common-main}
The graph $B_1=\{\{p,q\}:\Delta_{pq,k}>d_{pq}\}$ has maximum
degree at most $2k-1$, and
\[
 \sum_{\{p,q\}\notin B_1}\frac{\Delta_{pq,k}^2}{d_{pq}}
 \le\binom{k+1}{2}\mathcal P.
\]
For every $R>0$,
\[
 \#\{\{p,q\}:\Delta_{pq,k}>R\}
 \le\frac{(2k-1)n}{2}
       +\frac{k(k+1)D\mathcal P}{2R^2}.
\]
The order $k^2$ in the energy bound is optimal uniformly in $k$.
\end{maintheorem}

For $0<\varepsilon<1$, all but at most
$\bigl(\varepsilon+(2k-1)/(n-1)\bigr)\binom n2$ pairs admit a
common strip with $k$ witnesses and width at most
\[
 \sqrt{\frac{\pi k(k+1)}{\varepsilon n(n-1)}}\,D.
\]
This is the scale $kD/n$ for most prescribed pairs.
The proof starts with projection rank: an interval shorter than
the common-strip threshold has endpoint rank difference at most
$k$, so it contributes to a multiplicity budget $1+\cdots+k$.
Integration gives the perimeter estimate, initially capped at
$d_{pq}$. The degree bound removes that cap. Among $2k$ neighbours
of $p$, take a farthest one $q$; at least $k$ others lie on one
side of $pq$ in the radius-$d_{pq}$ disc, which fits in the required
strip. The complete statement is Theorem~\ref{common:uncapped}.

\subsection{The finite geometry of the width constraints}

Write $t=w_3(P)>0$. A triangle attaining $t$ is called minimal.
For $n\ge5$ it has a unique longest side, its base, and the
opposite vertex is its apex.

\begin{maintheorem}[Extremal triangles and Riesz-energy maximizers]
\label{intro:geometry-main}
\begin{enumerate}[label=(\roman*)]
 \item If $n\ge4$, every three-point subset of diameter $d$
       satisfies
       \[
        d\ge2t,\qquad n\le6+\frac{4D}{t}\left(\frac dt-2\right).
       \]
       Thus $d\ge2t+(n-6)t^2/(4D)$ for $n\ge7$.
 \item If $n\ge5$, the apex angle $\theta$ of a minimal
       triangle satisfies
       \[
        -\cos\theta\ge\frac{(n-4)t}{4D}.
       \]
       If its apex is $r$ and base is $ab$, every other point
       on the apex side of the base line has distance at least
       \[
        t\left(1+\frac{|r-a|+|r-b|}{|a-b|}\right)>2t
       \]
       from that line. The constant $2$ is optimal.
 \item If $n\ge5$, then
       \[
        \sum_{T\ {\rm minimal}}
        (|r_T-a_T|+|r_T-b_T|-|a_T-b_T|)\le\mathcal P.
       \]
 \item For every $s>0$, the similarity-invariant objective
       \[
        \mathcal F_s(P)=\frac{2t^{s+1}}D
             \sum_{\{p,q\}\subset P}d_{pq}^{-s}
       \]
       has a positive maximum at every fixed cardinality $n\ge3$.
       At each positive local maximum with $n\ge5$, every point
       belongs to a minimal triangle, and the hypergraph of minimal
       triangles and diameter pairs is connected.
\end{enumerate}
\end{maintheorem}

The diameter bound follows by covering the other points with at most
three strips. Their angular apertures are constrained by the sides
and altitudes of the chosen triple
(Theorem~\ref{geo:pin:thm:diameter}).

For a minimal triangle, every line strictly separating its apex
from its base separates the remaining points in the same way.
The two other vertices are consequently adjacent in the
projective order at each vertex. Each pair belongs to at most
two minimal triangles, and it cannot be a base of one and a leg
of another. Triangles with distinct apices that share a leg
form paths and cycles of convex ears; there is at most one cycle,
consisting of all ears of the convex hull
(Theorem~\ref{geo:core:thm:chains}).
The same separation property makes their projected excesses
occupy distinct gaps. Integrating those gap lengths proves
part (iii).

The reciprocal-energy member $\mathcal F_1$ satisfies, with
$c(P)=nt/D$,
\[
 (1-1/n)c(P)^2\le\mathcal F_1(P)\le\pi c(P).
\]
At a positive local maximum of any $\mathcal F_s$ with $n\ge5$, let $\kappa$
be the number of path components in the different-apex graph.
Then
\[
 c(P)\le\frac{\pi^2(\kappa+1)^2}{n}
 \qquad\text{(Theorem~\ref{geo:maximizers}).}
\]
The proof translates a putative component while preserving its
active constraints and uses
$\Delta|x|^{-s}=s^2|x|^{-s-2}>0$ in the plane.
Coverage by minimal triangles combines the resulting convex chains
with the turning inequality
$\sum_{\text{edges }e}\arcsin(t/|e|)\le\pi$.

\subsection{Critical energy and separation for four points}

A four-point restriction allows a single pair to be arbitrarily
short. For example, two points may approach each other while
their four-point hull tends to a nondegenerate triangle.
The next bound isolates precisely that possible singularity.

\begin{maintheorem}[Four-point critical energy and separation]
\label{intro:four-point-main}
Let $n\ge4$, $0<\delta\le w_4(P)$, $D=\operatorname{diam}P$,
and $T=D/\delta\to\infty$. If $e_*$ is one shortest pair, then
\[
 \delta^2
 \sum_{\substack{p\ne q\\\{p,q\}\ne e_*}}\frac1{|p-q|^2}
 =O\!\left(\frac{T\log\log T}{\log T}\right).
\]
Only the two ordered terms from $e_*$ are omitted. Collinear
triples are permitted.

If every strip of width $\delta=cD/n$, with fixed $c>0$,
contains at most three points, then for all sufficiently large
$n$ one can discard
\[
 O_c\!\left(n\sqrt{\frac{\log\log n}{\log n}}\right)
\]
points and leave pairwise separation at least
\[
 \delta\sqrt{\frac{\log(D/\delta)}
                    {\log\log(D/\delta)}}.
\]
\end{maintheorem}

Any two distinct pairs have lengths whose sum is at least
$\delta$: a strip through suitable endpoints contains their
vertices, and, when they share an endpoint, one adds a fourth
point. Consequently every pair except $e_*$ has length at least
$\delta/2$. This makes a short-pair counting estimate integrable
against the derivative of $R^{-2}$.

The counting estimate comes from trajectories obtained by projection.
At depth $q$, each open unit interval contains at most $q$ trajectories
at every time. Two narrow blocks of size $r$ cannot meet while they
remain narrow when $2r>q$. Theorem~\ref{thm:heavy-blocks} quantifies
this restriction, and angular averaging gives the planar count
\[
 \#\{\{p,q\}:d_{pq}\le C\delta\}
 =O\!\left(C\sqrt T+
 \frac{CT}{\log T}[1+\log(1+C\log T)]\right)
 \qquad(C\ge1).
\]
Speciel~\cite[Lemma 1]{Speciel} uses a qualitative close-pair estimate
at depth two. The finite estimate here also treats pairs at depth
three and keeps the distance parameter $C$ explicit. Allowing $C$
to grow proves separation; integration over $C$ gives critical energy.

\paragraph{An invariant-component consequence.}
The finite depth-two estimate also forces atomicity under a
centred count-variance hypothesis. Let a locally finite process
on $K\times\mathbb R$, with compact velocity set $K$, have depth
two and law invariant under $(x,y)\mapsto(x,y+a+bx)$.
For its spatial-component velocity intensity $\mu$, assume
\[
 \mathbb E[N_J(W)\mid\mu]=|W|\mu(J),\qquad\mu(K)\le2,\qquad
 \mathbb E(N_J(W)-|W|\mu(J))^2\le|W|\nu(J)
\]
for a finite deterministic measure $\nu$. Then $\mu$ is purely
atomic almost surely (Theorem~\ref{atoms:theorem}).
The theorem gives the quantitative rates
$O(Tf(T)^{1/2})$ for distinct velocities and $O(f(T)^{1/4})$
for small-atom mass on separated-interval events, where
$f(T)=\log\log T/\log T$.
The atom locations may be random. The proof converts the
exclusion caused by a narrow pair into an empty-window event;
the variance hypothesis controls its probability.

\subsection{Higher occupancy in rotation configurations}

Let $\mathbb T=\mathbb R/\mathbb Z$,
$f:\mathbb T\to\mathbb R$, and $g:\mathbb T\to(0,\infty)$.
For frequency $\omega$ and phase $\theta$, define
\[
 P_N(f,g;\omega,\theta)=
 \left\{
 \left(\frac1N\sum_{r=0}^{j-1}g(\theta+r\omega),
                   f(\theta+j\omega)\right):0\le j<N
 \right\}.
\]
Rotation configurations already arise in the occupancy problem:
Demeter and Zhang~\cite[Section 4]{DZ} study a fractional-part model
at badly approximable frequencies and exhibit many collinear points.
Here the profile and accumulated spacings vary, and the conclusions
include strips through prescribed points and disjoint tuples.
Positivity of the spacing function makes the points distinct.
For continuous $f,g$ with $g>0$, their diameters are bounded above and away
from zero as $N\to\infty$.

\begin{maintheorem}[Common strips in rotation configurations]
\label{intro:rotation-main}
Put $g_*=\min g$ and, when $f'$ and $g$ are Lipschitz, set
\[
 A_{f,g}=\operatorname{Lip}(f')+
       \frac{\|f'\|_\infty}{g_*}\operatorname{Lip}(g).
\]
\begin{enumerate}[label=(\roman*)]
 \item If $f\in C^1(\mathbb T)$ and $g$ is positive and continuous,
       then for every fixed $k\ge2$, every prescribed point belongs
       to a $k$-point subset in a strip of width $o(N^{-1})$,
       uniformly in $\omega,\theta$, including rational frequencies.
       Moreover, all but $o(N)$ points can be partitioned into
       disjoint $k$-point subsets, each lying in its own strip
       of width $o(N^{-1})$.
 \item If $f'$ and $g$ are Lipschitz, then
       \[
        \frac{2A_{f,g}k^2(k-1)^2}{N^2}
       \]
       is a valid strip-width bound through every prescribed point,
       for every $2\le k\le N$.
 \item If the continued-fraction coefficients of irrational
       $\omega$ are at most $A$, $f\in C^{2,1}(\mathbb T)$,
       and $g\in C^{1,1}(\mathbb T;(0,\infty))$, then
       \[
        w_k(P_N)\le
        256(A+1)\left[\operatorname{Lip}(f'')+
        \frac{\|f'\|_\infty}{g_*}\operatorname{Lip}(g')\right]
        \frac{k^6}{N^3}.
       \]
 \item For the same construction on $\mathbb T^2$, a fixed dense
       rotation $\omega$, $f\in C^2(\mathbb T^2)$ and
       $g\in C^1(\mathbb T^2;(0,\infty))$ satisfy
       $\sup_\theta Nw_k(P_N)\to0$ for every fixed $k$.
\end{enumerate}
The finite bound in (iii) holds for $2\le k\le(N+1)/2$.
All bounds are uniform in the initial phase.
\end{maintheorem}

For part (i), writing $\omega_h$ for the modulus of continuity
of $h$ and $H_N=k(k-1)/N$, the finite bound through every point is
\[
 2H_N\left[\omega_{f'}(H_N)+
       \frac{\|f'\|_\infty}{g_*}\omega_g(H_N)\right]
 \qquad\text{(Corollary~\ref{rotation:prescribed-point}).}
\]
The disjoint tuples also give stability under a fixed positive
fraction of deletions: after any $\alpha N$ deletions with
$\alpha<1/k$, at least $(1/k-\alpha-o(1))N$ of the tuples remain
(Corollary~\ref{rotation:near-partition}).
The dependence on $k$ in parts (ii)--(iii) is explicit.
For $A_{f,g}>0$, part (ii) places every point in a strip of width
$1/N$ containing at least
$\lfloor(N/(2A_{f,g}))^{1/4}\rfloor$ points, uniformly in the
frequency and phase, for all sufficiently large $N$. Under the same Lipschitz assumptions,
the almost complete partition holds for every growing sequence
$k_N=o(N^{1/4})$, with strip widths $o(1/N)$.
For any subset of $m$ points, Corollary~\ref{rotation:subsets}
gives $w_k\le32 A_{f,g}k^4N^2/m^4$. For fixed $k$ this is
$o(1/m)$ whenever $m/N^{2/3}\to\infty$.
For bounded-type frequencies and $f\in C^{1,1}$, the occupancy
consequence at width $1/N$ improves to $\Omega_{f,A}(\sqrt N)$:
a horizontal strip near a maximum of
$f$ contains that many points
(Proposition~\ref{hist:horizontal-occupancy}).

For the one-frequency theorem, a Dirichlet return
$q\omega=p+h$ with $|h|=O(k/N)$ makes the labels
$j,j+q,\ldots,j+(k-1)q$ follow $f$ over a short phase interval.
One line fits both the first-order change in $f$ and the
accumulated horizontal spacings. The residual is controlled by
the moduli of $f'$ and $g$. At bounded type, choose a starting
phase near a maximum of $f'$, where $f''=0$; cancellation in
the derivative of the spacing sum then gives the cubic rate.
In two phase coordinates, the maximum of a directional
derivative makes the corresponding second derivative vanish,
and uniform ergodic averages control the spacing term.

\subsection{Further consequences for finite configurations}
\label{intro:further}

Three distinct features of the point set enter the refinements:
the lines determined by short pairs, the metric on an affine class,
and the order of the rays at a root.

\paragraph{A criterion for a power saving.}
Suppose $P\subset[0,1]^2$ covers a fixed rectangle on the left
within distance $\rho\asymp n^{-1/2}$. On the right take pairs
of length at most $2\rho$ whose lines pass through the rectangle
in a fixed range of slopes. If $J$ of the lines have $\rho$-separated
slope and intercept parameters, then
\[
              w_3(P)\le C\rho^{5/3}J^{-1/3}.
\]
In particular $J\gtrsim n$ gives $O(n^{-7/6})$.
Theorem~\ref{thm:line-packing} specifies the rectangles and parameter
range. Each short pair excludes a tube in the covered rectangle.
Subtracting a smooth translate on each of two tubes gives a summable
bound for their inner product.

\paragraph{Optimizing the metric.}
For $0<s\le2$ every affine class in general position has a unique
inverse metric maximizing $\mathcal F_s$ at unit minimum width.
At most three original width constraints determine this optimum.
For the reciprocal and critical energies, $s=1,2$, the full affine
optimum is a semidefinite program with blocks of order at most three
(Theorem~\ref{thm:affine}). In the corresponding feasibility problem
with a prescribed skew part of rank $2r$, the sharp Helly number for
positive costs is $r(r+1)+1$ (Theorem~\ref{thm:fixed-area}).

\paragraph{The stresses of a hexagon.}
For $n\ge4$ with no collinear triple, prescribe a root and join consecutive neighbours in the projective
order about that root. Their distances, together with all distances
to the root, determine the configuration up to congruence even among
realizations in higher dimensions. The certificate is a positive
semidefinite matrix $\Sigma_r$ with the affine data as its kernel.
Theorem~\ref{thm:polar} expresses it as a sum of $n-3$ positive
rank-one terms for any triangulation of the cyclic list of neighbours.
\begin{maintheorem}[Conic criterion]\label{intro:conic}
The six matrices of a strictly convex hexagon span a space of
dimension five if the vertices lie on a conic and dimension six
otherwise. Separating the signs in \eqref{eq:hex-lambda} gives two positive
sums of alternating root stresses. They are equal in the conic
case. Otherwise their difference is definite on the affine quotient. In strictly convex position
the $n$ matrices are linearly independent for every $n\ge7$.
\end{maintheorem}
The criterion is proved in Theorem~\ref{thm:conic} and the
factorization following it. The matrix $B$ of Theorem~\ref{intro:covariance-main} samples
all triangles by area. Sampling only the triangles of consecutive
directions, by angle, gives a second covariance. Theorem~\ref{thm:angular-covariance}
compares it to $\sum_r\Sigma_r$ with constants depending only on
$nw_3(P)/D$.

\subsection{From four points to arbitrary finite occupancy}
\label{intro:clusters}
Call an $r$-point set narrow if it fits in a strip of width
$\delta/8$. Write $d_S$ for its diameter.
\begin{maintheorem}[Narrow clusters]\label{intro:cluster}
Suppose $n\ge q+1$, $0<\delta\le w_{q+1}(P)$ and $q/2<r\le q$
for integers $q\ge2$ and $r$. Put $T=D/\delta$. There is a set $J$
of at most $q-1$ labels such that for every $s>1$,
\[
 \sum_{\substack{|S|=r,\ S\not\subseteq J\\w(S)\le\delta/8}}
       (\delta/d_S)^s
 =O_{q,s}(T\log\log T/\log T)
 \qquad(T\to\infty).
\]
For $r=q$ the sum includes every narrow $q$-set.
\end{maintheorem}
For $q=3$, $r=2$, all pairs are narrow and at most one pair is lost.
For general $q$, Theorem~\ref{thm:clusters} identifies $J$ as
the union of all $r$-sets of diameter less than $\delta/2$. The
inequality $2r>q$ does two jobs. Small clusters must intersect,
and two disjoint narrow groups of projected points cannot pass
through each other while they remain narrow.

\paragraph{What a thinning determines.}
At every finite depth, independent thinning at a positive rate of
a stationary shear-invariant process with bounded velocities preserves its maximum occupancy almost surely.
Given the retained process, the velocities of all deleted points
belong to one countable set determined by that process.
Theorem~\ref{thm:thin} needs no variance hypothesis. It concerns the
conditional law after thinning. Theorem~\ref{atoms:theorem} concerns
the intensity of a stationary component before thinning.

\paragraph{Arithmetic triples in higher dimensions.}
For a dense rotation on any finite-dimensional torus, a nonconstant
$C^1$ profile and positive continuous spacings, one fixed index
step produces triples of width $o(1/N)$ with vertical span bounded
away from zero. The width conclusion survives deletion of $o(N)$
labels and simultaneous perturbations of size $o(1/N)$ horizontally
and $o(1)$ vertically (Theorem~\ref{thm:fixed-step} and
Corollary~\ref{cor:anisotropic}).

\clearpage
\tableofcontents
\medskip
\phantomsection\label{sec:results}\noindent\textbf{Results and proofs.}
The parameter $k$ is the rank of a third-point width or the number
of additional witnesses in the pairwise statements; in Section~\ref{hist:quasiperiodic-section}
it denotes the total number of points in a strip.
\begingroup\small
\renewcommand{\arraystretch}{1.25}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.27\textwidth}>{\raggedright\arraybackslash}p{.51\textwidth}>{\raggedright\arraybackslash}p{.17\textwidth}@{}}
\toprule
\textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Proof}\\
\midrule\endfirsthead
\toprule
\textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Proof}\\
\midrule\endhead
Arbitrary distinct planar points; $1\le k\le n-2$
& Sharp pointwise bounds $\sum_q\Omega(\delta_{pq,k}/d_{pq})\le2k$ and $\sum_q(\delta_{pq,k}/d_{pq})^2\le3k/2$.
& \hyperref[finite:pointwise]{Theorems~\ref*{finite:pointwise}} and \hyperref[finite:quadratic-row]{\ref*{finite:quadratic-row}}\\
\addlinespace[3pt]
Reciprocal potentials after $k$ omissions; $n/k\to\infty$
& Sharp weighted bound $\mathcal E_k\le(1/2+o(1))k\mathcal P/\log(n/k)$; local finite inequality; quadratic lower coefficient $9/32$.
& \hyperref[sharp:local]{Theorem~\ref*{sharp:local}}; \hyperref[sharp:asymptotic-section]{Section~\ref*{sharp:asymptotic-section}}\\
\addlinespace[3pt]
Prescribed pair and $k$ witnesses in one strip
& Exceptional degree at most $2k-1$; uncapped energy of order $k^2\mathcal P$ and width $O(kD/n)$ for most pairs.
& \hyperref[common:uncapped]{Theorem~\ref*{common:uncapped}}\\
\addlinespace[3pt]
General position, $n\ge4$, prescribed root
& The $2n-2$ wheel lengths determine the points in any dimension. Every triangulation gives a positive circuit expansion.
& \hyperref[thm:polar]{Theorem~\ref*{thm:polar}}, \hyperref[cor:rigid]{Corollary~\ref*{cor:rigid}}\\
\addlinespace[3pt]
Strictly convex $n$-gon
& At $n=6$ the stresses are dependent exactly on the conic locus, with an explicit signed matrix identity. For $n\ge7$ they are independent.
& \hyperref[thm:conic]{Theorem~\ref*{thm:conic}}\\
\addlinespace[3pt]
$\rho$-net on a rectangle and $J$ separated short-pair lines
& $w_3\le C\rho^{5/3}J^{-1/3}$. At $\rho\asymp n^{-1/2}$ and $J\gtrsim n$ this gives $O(n^{-7/6})$.
& \hyperref[thm:line-packing]{Theorem~\ref*{thm:line-packing}}\\
\addlinespace[3pt]
$q/2<r\le q$, $\delta\le w_{q+1}$, $T=D/\delta$
& For narrow $r$-sets the scaled inverse diameter sum of every order $s>1$ is $O_{q,s}(T\log\log T/\log T)$ outside at most $q-1$ exceptional labels.
& \hyperref[thm:clusters]{Theorem~\ref*{thm:clusters}}, \hyperref[cor:cluster-removal]{Corollary~\ref*{cor:cluster-removal}}\\
\addlinespace[3pt]
Balanced scalar or vector charges
& Distance-energy inequality and a positive occupation-measure decomposition, valid for every nonnegative test function.
& \hyperref[prop:charge]{Proposition~\ref*{prop:charge}}; \hyperref[thm:vector-occupation]{Theorem~\ref*{thm:vector-occupation}}\\
\addlinespace[3pt]
Martingale currents on crossings
& Pairwise clearance and optimal occupation by a linear program with at most $4\binom n2$ variables. The return factor is explicit.
& \hyperref[thm:occupation]{Theorem~\ref*{thm:occupation}}, \hyperref[thm:visits]{Theorem~\ref*{thm:visits}}\\
\addlinespace[3pt]
Projectively consecutive pairs
& Whole-configuration chord bound and ordered-path recursion with an imbalance term.
& \hyperref[prop:chords]{Proposition~\ref*{prop:chords}}, \hyperref[prop:paths]{Proposition~\ref*{prop:paths}}\\
\addlinespace[3pt]
$0<t\le w_3(P)$
& Critical Riesz energy $t^2\sum_{p\ne q}d_{pq}^{-2}\le(\pi^2/2+o(1))(D/t)/\log(D/t)$ as $D/t\to\infty$.
& \hyperref[thm:riesz]{Theorem~\ref*{thm:riesz}}\\
\addlinespace[3pt]
$\sum_{r\ne p}d_{pr}^{-1}\le Cn/D$ at every $p$
& At most $O(Ckn/(\lambda^2\log(n/k)))$ ordered pairs have $\delta_{pq,k}\ge\lambda d_{pq}$ for $0<\lambda\le1$ as $n/k\to\infty$.
& \hyperref[cor:regular]{Corollary~\ref*{cor:regular}}\\
\addlinespace[3pt]
$t=w_3(P)>0$, $n\ge4$
& Every triple obeys $n\le6+(4D/t)(d/t-2)$; for $n\ge5$, minimal triangles have quantitatively obtuse apices.
& \hyperref[geo:pin:thm:diameter]{Theorem~\ref*{geo:pin:thm:diameter}}\\
\addlinespace[3pt]
Minimal triangles, $n\ge5$
& Sharp apex-side isolation, pair incidence at most two, convex chains and at most one cycle; total triangle excess at most $\mathcal P$.
& \hyperref[geo:core:thm:isolation]{Theorems~\ref*{geo:core:thm:isolation}}, \hyperref[geo:core:thm:chains]{\ref*{geo:core:thm:chains}}, \hyperref[geo:core:thm:excess]{\ref*{geo:core:thm:excess}}\\
\addlinespace[3pt]
Positive local maximum of $\mathcal F_s$; $s>0$, $n\ge5$
& Coverage by minimal triangles; connected active constraints; $nt/D\le\pi^2(\kappa+1)^2/n$.
& \hyperref[geo:maximizers]{Theorem~\ref*{geo:maximizers}}\\
\addlinespace[3pt]
Affine images at width one
& Unique optimal inverse metric for $0<s\le2$. For $s=1,2$ the optimum uses semidefinite blocks of order at most three.
& \hyperref[thm:affine]{Theorem~\ref*{thm:affine}}\\
\addlinespace[3pt]
Prescribed skew part of rank $2r$
& Sharp Helly number $r(r+1)+1$ for positive cost constraints. Two rows determine convex-cost minima on a signed two-parameter deformation.
& \hyperref[thm:fixed-area]{Theorem~\ref*{thm:fixed-area}}, \hyperref[prop:two-rows]{Proposition~\ref*{prop:two-rows}}\\
\addlinespace[3pt]
No collinear triple
& Isotropic squared-area frame, comparison by four-point circuits and two-sided bounds after uniform deletion.
& \hyperref[thm:frames]{Theorem~\ref*{thm:frames}}, \hyperref[thm:exchange]{Theorem~\ref*{thm:exchange}}, \hyperref[cor:many-deletions]{Corollary~\ref*{cor:many-deletions}}\\
\addlinespace[3pt]
No collinear triple; remove $r=o(n)$ spectral modes
& Covariance tail $\ge(1/\pi-o(1))n^3\log n$; a linear number of eigenvalues are $\gtrsim n^2\log n$; corresponding Fisher bounds.
& \hyperref[spectral:tail]{Theorem~\ref*{spectral:tail}}; \hyperref[spectral:fisher]{Corollary~\ref*{spectral:fisher}}\\
\addlinespace[3pt]
Projective order at each root
& Cyclic inverse of the doubled-area matrix, entropy Hessian, and a reciprocal-area identity determined by order type.
& \hyperref[thm:twoforms]{Theorem~\ref*{thm:twoforms}}, \hyperref[prop:cubic]{Proposition~\ref*{prop:cubic}}\\
\addlinespace[3pt]
$c=nw_3(P)/D>0$
& The optimal local Fourier constant is $4/5$. Angular covariance lies between the sum of stresses and $(5/4+24/c^2)$ times that sum.
& \hyperref[thm:angular-covariance]{Theorem~\ref*{thm:angular-covariance}}, \hyperref[prop:mode-contrast]{Proposition~\ref*{prop:mode-contrast}}\\
\addlinespace[3pt]
$0<\delta\le w_4(P)$; $T=D/\delta$
& After omitting one shortest pair, $\delta^2E_2^*=O(T\log\log T/\log T)$; for $\delta=cD/n$, separation after a quantified vanishing loss of points.
& \hyperref[traj:four-point-energy]{Theorem~\ref*{traj:four-point-energy}}; \hyperref[cor:four-point-thinning]{Corollary~\ref*{cor:four-point-thinning}}\\
\addlinespace[3pt]
Compact velocity support; stationary, shear-invariant depth-two law; centred count-variance bound
& Almost-sure atomic component velocity intensity and quantitative small-atom bounds.
& \hyperref[atoms:theorem]{Theorem~\ref*{atoms:theorem}}\\
\addlinespace[3pt]
Finite depth, stationary shear-invariant law, compact velocities
& Thinning preserves capacity and determines a countable set containing all deleted velocities. With atomless velocity intensity, a uniformly chosen deletion in a nonempty deletion window has infinite mutual information with the retained process. Diffuse insertion is singular.
& \hyperref[thm:thin]{Theorem~\ref*{thm:thin}}, \hyperref[thm:insertion]{Theorem~\ref*{thm:insertion}}\\
\addlinespace[3pt]
One frequency, $f\in C^1$, $g>0$ continuous
& Every point belongs to a fixed-size tuple of width $o(1/N)$; disjoint tuples cover all but $o(N)$ points, uniformly in frequency.
& \hyperref[rotation:prescribed-point]{Corollaries~\ref*{rotation:prescribed-point}} and \hyperref[rotation:near-partition]{\ref*{rotation:near-partition}}\\
\addlinespace[3pt]
One frequency; $f',g$ Lipschitz
& Anchored width $2A_{f,g}k^2(k-1)^2/N^2$; anchored occupancy $\gtrsim N^{1/4}$; growing disjoint tuples for $k=o(N^{1/4})$.
& \hyperref[rotation:prescribed-point]{Corollaries~\ref*{rotation:prescribed-point}} and \hyperref[rotation:near-partition]{\ref*{rotation:near-partition}}\\
\addlinespace[3pt]
One frequency, $f',g$ Lipschitz, arbitrary $m$-point subset $S$
& $w_k(S)\le32A_{f,g} k^4N^2/m^4$. If $k^4N^2=o(m^3)$, disjoint $k$-tuples of width $o(1/m)$ cover all but $o(m)$ points of $S$.
& \hyperref[rotation:subsets]{Corollary~\ref*{rotation:subsets}}\\
\addlinespace[3pt]
Bounded-type frequency; $f\in C^{2,1}$, $g\in C^{1,1}$
& Common-strip width $O(k^6/N^3)$; under $f\in C^{1,1}$ alone, horizontal occupancy $\gtrsim\sqrt N$.
& \hyperref[hist:cubic-code]{Theorem~\ref*{hist:cubic-code}}; \hyperref[hist:horizontal-occupancy]{Proposition~\ref*{hist:horizontal-occupancy}}\\
\addlinespace[3pt]
Fixed dense rotation on $\mathbb T^2$; $f\in C^2$, $g\in C^1$
& $\sup_\theta Nw_k(P_N)\to0$ for every fixed $k$.
& \hyperref[hist:two-frequency]{Theorem~\ref*{hist:two-frequency}}\\
\addlinespace[3pt]
Dense rotation on $\mathbb T^d$, $f\in C^1$, $g>0$ continuous
& Fixed-step triples of width $o(1/N)$ for nonconstant $f$. Stability under $o(N)$ deletions and anisotropic errors.
& \hyperref[thm:fixed-step]{Theorem~\ref*{thm:fixed-step}}, \hyperref[cor:anisotropic]{Corollary~\ref*{cor:anisotropic}}\\
\addlinespace[3pt]
\bottomrule
\end{longtable}
\endgroup
\bigskip
\section{Perimeter and projection rank}\label{sec:rank}

For a unit normal $u_\theta=(\cos\theta,\sin\theta)$, write $y_p=p\cdot u_\theta$
and let $L_P(\theta)$ be the range of these projections. We use
\begin{equation}\label{eq:per}
 \int_0^\pi L_P(\theta)\dd\theta=\cP,\qquad 2D\le\cP\le\pi D.
\end{equation}
Indeed the sum of the absolute projections of the directed hull edges
is twice the projection range. Integration gives the identity since the
absolute projection of a segment of length $d$ integrates to $2d$.
The bounds follow by comparison with a diameter segment and with the
constant $D$.

\begin{proposition}\label{prop:perimeter}
For unordered pairs $e=\{p,q\}$, write $d_e=d_{pq}$ and $a_e=\delta_{pq,k}$.
Then
\begin{equation}\label{eq:pairbudget}
 \sum_e\frac{a_e^2}{d_e}
 \le \sum_e 2\bigl(d_e-\sqrt{d_e^2-a_e^2}\bigr)
 \le \binom{k+1}{2}\cP.
\end{equation}
The dependence on $k$ is sharp up to an absolute factor.
\end{proposition}

\begin{proof}
Off a finite set of angles the projections are distinct. Mark the open interval
between $y_p$ and $y_q$ when $|y_p-y_q|<a_e$. Any point whose projection
lies between them is a third point giving width strictly below $a_e$.
There are at most $k-1$ such points. The endpoints thus have rank difference
at most $k$. At most $j$ intervals of rank difference $j$ cover any given
gap in the projection order. Summing over $1\le j\le k$ bounds the total
marked length by $\binom{k+1}{2}L_P(\theta)$. The integral for one pair is
\[
 2\int_0^{\as(a_e/d_e)}d_e\sin x\dd x
 =2\bigl(d_e-\sqrt{d_e^2-a_e^2}\bigr)\ge a_e^2/d_e .
\]
This proves \eqref{eq:pairbudget}.

For sharpness in order, put $\lfloor(k+1)/2\rfloor$ points close to each
of two vertices of a unit equilateral triangle and at least two points
close to the third vertex, with at least $k+2$ points in total. A pair
joining the first two groups has at most $k-1$ possible third points in
those groups. All other third points give width bounded below by a positive
absolute constant for sufficiently small neighbourhoods. The perimeter
stays bounded and there are order $k^2$ such pairs.
\end{proof}

There is also an angular bound at each position in the projection order.
For a pair $e$ whose line contains no further point, let $\mu_j(e)$ be the
number of its two open sides containing exactly $j$ points of $P$.
Set $\mu_j(e)=0$ when a third point is on the line, in which case
$\delta_{e,1}=0$.

\begin{proposition}\label{prop:level}
For each $0\le j\le n-2$ we have
\begin{equation}\label{eq:level}
 \sum_e \mu_j(e)\as\frac{\delta_{e,1}}{d_e}\le\pi.
\end{equation}
Equality is possible for $j=0$.
\end{proposition}

\begin{proof}
Work on the full circle of normals. At a tie of the two projections of
$e$ with exactly $j$ projections below them, mark the open arc of radius
$\as(\delta_{e,1}/d_e)$ about the tie. Throughout this arc the two
projections differ by less than $\delta_{e,1}$. No other projection
can meet either one or lie between them, by the definition of the minimum
triangle width. Thus the pair occupies positions $j+1,j+2$ throughout
the arc. For fixed $j$ the arcs have disjoint interiors, since the
pair in these positions is unique away from the finitely many ties,
and opposite arcs of a single pair have radius at most $\pi/2$.
Their total length is at most $2\pi$, giving \eqref{eq:level}.

In a regular $n$-gon every triangle angle is a positive integer multiple of
$\pi/n$. Every altitude is therefore at least the side length of the
polygon times $\sin(\pi/n)$. Three consecutive vertices attain this
value at the middle vertex. For each of the $n$ hull edges the summand
at level zero is consequently $\pi/n$.
\end{proof}

\subsection*{A distance-energy inequality}
The same intervals control signed charges. For real numbers $c_p$ with
$\sum_{p\in P}c_p=0$, put
\[
 G(c)=-\sum_{\{p,q\}\subset P}c_pc_qd_{pq},
 \qquad \omega_e=2\bigl(d_e-\sqrt{d_e^2-a_e^2}\bigr).
\]
For $e=\{p,q\}$ with $a_e>0$, let $B_e$ consist of the third points
giving width strictly less than $a_e$. Orient the line through $e$
arbitrarily and let $\epsilon_r$ be the side sign of $r\notin e\cup B_e$.
Such points cannot lie on the line. Define
\[
 \lambda_e=\tfrac12\sum_{r\notin e\cup B_e}\epsilon_r c_r,\qquad
 b_e=\tfrac12\sum_{r\in B_e}|c_r|,\qquad
 q_e=\tfrac12(c_p-c_q).
\]

\begin{proposition}\label{prop:charge}
With the preceding notation,
\begin{equation}\label{eq:charge}
 \sum_{e:a_e>0}\frac{\omega_e}{2}
 \sum_{\pm}\bigl(|\lambda_e\pm q_e|-b_e\bigr)_+^2
 \le k(k+1)G(c).
\end{equation}
For $k=1$ the left side is $\sum_{e:a_e>0}\omega_e(\lambda_e^2+q_e^2)$.
\end{proposition}

\begin{proof}
For $0\le\theta<2\pi$ put $F(\theta,s)=\sum_{y_p<s}c_p$.
Using the zero sum to write $F^2$ as minus the product of the charges
on the two sides gives
\[
 \int_{0}^{2\pi}\int_{\R}F(\theta,s)^2\dd s\dd\theta
 =-\sum_{\{p,q\}}c_pc_q\int_{0}^{2\pi}|y_p-y_q|\dd\theta=4G(c).
\]
For each pair mark the intervals used in Proposition~\ref{prop:perimeter}.
The resulting region in $(\theta,s)$ has area $2\omega_e$,
and multiplicity over all pairs is at most $\binom{k+1}{2}$.
In one angular component, every point outside $e\cup B_e$ stays on its
original side of the marked interval. Meeting or crossing it would give
width less than $a_e$. Up to an overall sign, twice the prefix charge
equals the charge difference between the two sides of the cut. Thus
$F$ agrees, up to sign and an error of magnitude at most $b_e$,
with $\lambda_e+q_e$ on one side of the tie and $\lambda_e-q_e$
on the other. The two sides have equal area by symmetry. In the
antipodal component the prefix changes sign. Integrating the resulting
lower bounds on $F^2$ and applying the multiplicity bound proves
\eqref{eq:charge}.
\end{proof}

\subsection{Vector occupation measures}
For $k=1$ the same geometry gives a positive-measure identity.
Let $c_p\in\mathbb R^m$ satisfy $\sum_pc_p=0$, define the vectors
$\lambda_e,q_e$ by the same formulas, and put
\[
 \Gamma=\{(\theta,s):0\le\theta<2\pi,
                   \min_py_p(\theta)<s<\max_py_p(\theta)\},
 \qquad F(\theta,s)=\sum_{y_p(\theta)<s}c_p.
\]
\begin{theorem}[Positive occupation-measure decomposition]\label{thm:vector-occupation}
If $\mu=F_*(d\theta\,ds|_\Gamma)$, there is a positive measure $\nu$ such that
\begin{equation}\label{eq:vector-occupation}
 \mu=\nu+
 \sum_{e:a_e>0}\frac{\omega_e}{2}
       \sum_{\epsilon,\eta\in\{-1,1\}}
             \delta_{\epsilon\lambda_e+\eta q_e},
 \qquad \nu\ge0,
 \qquad \nu(\mathbb R^m)=2\left(\cP-\sum_e\omega_e\right).
\end{equation}
Here $\delta_z$ denotes unit point mass at $z$.
Thus \eqref{eq:vector-occupation} holds simultaneously
for every finite collection of balanced charges, and integration
against any nonnegative Borel function gives the corresponding
inequality without a convexity assumption.  In particular, with
\[
 G_C=-\frac12\sum_{\{p,q\}}d_{pq}
           (c_pc_q^{\mathsf T}+c_qc_p^{\mathsf T}),
\]
one has $\int FF^{\mathsf T}\,d\theta\,ds=4G_C$ and hence
\[
 \sum_{e:a_e>0}\omega_e
       (\lambda_e\lambda_e^{\mathsf T}+q_eq_e^{\mathsf T})
 \preceq2G_C.
\]
\end{theorem}

\begin{proof}
The active line-space regions of the pairs have disjoint
interiors.  Splitting each region at its projection ties gives four
parts of equal area $\omega_e/2$, on which the vector prefix has
the four values $\pm\lambda_e\pm q_e$.
The measure $\nu$ is the pushforward of the common geometric
complement.  The matrix conclusion follows by integrating $zz^{\mathsf T}$;
the four signed values contribute
$2\omega_e(\lambda_e\lambda_e^{\mathsf T}+q_eq_e^{\mathsf T})$.
\end{proof}

\subsection{Several witnesses in one strip}\label{sec:common-strips}

For $1\le k\le n-2$, let $\Delta_{pq,k}$ be the least width of a
closed strip containing $p,q$ and at least $k$ further points of $P$.
The $k$ further points and the strip direction are chosen together.
Thus $\delta_{pq,k}\le\Delta_{pq,k}$, whereas $\Delta_{pq,k}$ may
exceed $d_{pq}$.  For an unordered pair $e=\{p,q\}$ write
$\Delta_{e,k}=\Delta_{pq,k}$ and $d_e=d_{pq}$.

\begin{theorem}\label{common:rank}
Choose arbitrary thresholds
$0\le r_e\le\min\{\Delta_{e,k},d_e\}$.  Then
\begin{equation}\label{common:perimeter}
 \sum_e2\bigl(d_e-\sqrt{d_e^2-r_e^2}\bigr)
 \le\binom{k+1}{2}\mathcal P,
 \qquad \mathcal P=\operatorname{per}(\operatorname{conv}P).
\end{equation}
\end{theorem}

\begin{proof}
For a generic normal direction, mark the interval between the
projections of a pair $e$ when its projected length is smaller than
$r_e$.  At most $k-1$ other projections lie inside that interval,
since otherwise the same strip would contain the pair and $k$
further points with width below $\Delta_{e,k}$.
The endpoint ranks therefore differ by at most $k$.
A projection gap is covered by at most $j$ intervals whose endpoint
ranks differ by $j$, so the total marked length is at most
$\binom{k+1}{2}$ times the projection range.
For one pair its marked length integrates over a half-circle to
$2(d_e-\sqrt{d_e^2-r_e^2})$.  Integrate and apply Cauchy's perimeter
formula.
\end{proof}

\begin{theorem}\label{common:uncapped}
The graph $B_1=\{e:\Delta_{e,k}>d_e\}$ has maximum degree at most
$2k-1$, and
\begin{equation}\label{common:uncapped-energy}
 \sum_{e\notin B_1}\frac{\Delta_{e,k}^2}{d_e}
 \le\binom{k+1}{2}\mathcal P.
\end{equation}
Consequently, for every $R>0$,
\begin{equation}\label{common:tail}
 \#\{e:\Delta_{e,k}>R\}
 \le \frac{(2k-1)n}{2}
       +\frac{k(k+1)D\mathcal P}{2R^2},
 \qquad D=\operatorname{diam}P.
\end{equation}
For $k=1$, $B_1$ is empty.
\end{theorem}

\begin{proof}
Fix $p$ and suppose that $2k$ of its partners belong to $B_1$.
Choose a farthest such partner $q$.  The remaining $2k-1$ partners
lie in the disk centred at $p$ of radius $d_{pq}$.  One of the two
closed half-planes bounded by $pq$ contains at least $k$ of them.
That half-disk lies in the strip between $pq$ and the parallel line
at distance $d_{pq}$ on its side.  This strip contains $p,q$ and
$k$ further points, contrary to $\Delta_{pq,k}>d_{pq}$.
Thus the maximum degree of $B_1$ is at most $2k-1$.

For $e\notin B_1$, take $r_e=\Delta_{e,k}$, and take $r_e=0$ on
$B_1$.  These thresholds satisfy Theorem~\ref{common:rank}.  Since
$2(d-\sqrt{d^2-r^2})\ge r^2/d$, it gives
\eqref{common:uncapped-energy}.  There are at most $(2k-1)n/2$ edges
of $B_1$, and each remaining pair with $\Delta_{e,k}>R$ contributes
more than $R^2/D$ to that inequality.  This proves the tail bound.
For $k=1$, the minimum width of a triangle is at most the length of
each of its sides, so $\Delta_{e,1}\le d_e$ for every pair.
\end{proof}

For example, if $0<\varepsilon<1$ and
\[
 R=\sqrt{\frac{\pi k(k+1)}{\varepsilon n(n-1)}}\,D,
\]
then all but at most
$\bigl(\varepsilon+(2k-1)/(n-1)\bigr)\binom n2$ pairs have $k$
further points in a common strip of width at most $R$.
In particular, for fixed $\varepsilon$ and $k=o(n)$, a proportion
at least $1-\varepsilon-o(1)$ of all pairs admit such a strip of
width $O_\varepsilon(kD/n)$.
If the strip initially contains $k+s$ further points, the same strip
retains $k$ witnesses after deletion of any $s$ points other than
its two specified endpoints.

There is a second useful choice of the exceptional graph.  The graph
$B_2=\{e:\Delta_{e,k}>2d_e\}$ has maximum degree at most $k-1$,
and
\[
 \sum_{e\notin B_2}\frac{\Delta_{e,k}^2}{d_e}
 \le4\binom{k+1}{2}\mathcal P.
\]
Indeed, if $p$ had $k$ partners in $B_2$, choose a farthest one $q$
and any additional point $r$, which exists since $n\ge k+2$.
The strip of half-width $d_{pq}$ about $pr$ contains the radius-$d_{pq}$
disk centred at $p$, and hence all $k$ partners, as well as $p,r$.
This contradicts $\Delta_{pq,k}>2d_{pq}$.  The energy bound follows
from Theorem~\ref{common:rank} with $r_e=\Delta_{e,k}/2$ outside
$B_2$.  For four-point strips, where $k=2$, this exceptional graph
is a matching.

The factor of order $k^2$ in the perimeter inequality cannot be
replaced by a smaller order uniformly in $k$.  Indeed, place
$\lfloor(k+1)/2\rfloor$ points very close to each of two vertices
of a fixed equilateral triangle and all remaining points close to
the third vertex, with at least two in the third group.  For each
pair joining the first two groups, any strip containing it and $k$
further points must also contain a point near the third vertex.
The common-strip width and the pair length are bounded above and
below by positive absolute constants.  There are a constant
multiple of $k^2$ such pairs and the hull perimeter stays bounded.
Small generic perturbations preserve these statements.

\subsection{Occupation at projection crossings}\label{sec:flow}

The projection order gives another way to add the pair constraints.
A crossing can be visited many times. To charge each visit, we use
the convexity of the Euclidean length as a function of slope.

Suppose $w_3(P)=t>0$ and rotate coordinates to have
$x_1<\cdots<x_n$. Each pair $e=ij$, $i<j$, gives one crossing
of the lines $y_i-sx_i$ and $y_j-sx_j$. Write
\[
 a_e=x_j-x_i,\quad s_e=(y_j-y_i)/a_e,\quad
 \phi(s)=\sqrt{1+s^2},\quad d_e=a_e\phi(s_e).
\]
Join two distinct crossings if they share a point label. Joined
crossings have different slopes. Crossings of the same slope on
different lines remain distinct.

A nonnegative current $J_{ef}$ on the directed edges is a
martingale current if $\sum_fJ_{ef}(s_f-s_e)=0$ at each $e$.
Write $M_e=\sum_fJ_{ef}$ and $b_e=\sum_fJ_{fe}-M_e$.
The total convexity cost and weighted occupation are
\[
 K=\sum_e b_e\phi(s_e)
   =\sum_{e,f}J_{ef}\bigl[\phi(s_f)-\phi(s_e)
                     -\phi'(s_e)(s_f-s_e)\bigr],
 \qquad S=\sum_e\frac{M_e}{a_e d_e}.
\]

\begin{theorem}[A pairwise occupation inequality]\label{thm:occupation}
Every martingale current satisfies
\[
 \frac{t^2}{2}S\le
 \sum_e M_e\phi(s_e)
 \left[\left(1-\frac{\delta_{e,1}^2}{d_e^2}\right)^{-1/2}-1\right]
 \le K.
\]
For fixed feasible $b$, the largest $S$ is attained. It is the value
of a linear program with at most $4\binom n2$ nonnegative variables.
\end{theorem}
\begin{proof}
Write $\theta_e=\arctan s_e$. The bracket in the definition of
$K$ equals $\phi(s_f)(1-\cos(\theta_f-\theta_e))$.
The altitude to the line of $f$ from the other endpoint of $e$ is
$d_e|\sin(\theta_f-\theta_e)|\ge\delta_{e,1}$. Thus the cost $K_e$
of the row is at least
\[
 \left(1-\sqrt{1-(\delta_{e,1}/d_e)^2}\right)
             \bigl(K_e+M_e\phi(s_e)\bigr).
\]
Here $\delta_{e,1}<d_e$, since the minimum altitude of a
nondegenerate triangle is less than any side. Rearranging proves
the upper bound. For the lower bound use
$(1-u)^{-1/2}-1\ge u/2$ and $\phi(s_e)/d_e^2=1/(a_ed_e)$.

We reduce the optimization to consecutive crossings on each line.
For an increasing path with slopes $s_0<\cdots<s_m$ and an affine
function $F(s)=cs+d$ nonnegative on its interval, put the flows
\[
 J_{i,i+1}=\frac{F(s_i)}{s_{i+1}-s_i},\qquad
 J_{i+1,i}=\frac{F(s_{i+1})}{s_{i+1}-s_i}.
\]
These path indices denote successive crossings. The internal
divergences and first moments vanish. The endpoint divergences
are $c,-c$ and the first moments are $F(s_0),-F(s_m)$.
Consequently a path can be replaced by any increasing path with
the same endpoints and profile without changing these quantities.
Its convexity cost is
$\int_{s_0}^{s_m} F(s)\phi''(s)\,ds$ by integration by parts.

A single forward arrow of mass $a$ has this representation with
$F(s)=a(s_m-s)$, and a reverse arrow with $F(s)=a(s-s_0)$.
Insert all intermediate crossings on its common line. The mass
out of the original source weakly increases, the target still sends
zero, and intermediate outgoing masses are nonnegative. Refining
each arrow separately therefore preserves $b$ and the martingale
property while increasing or preserving $S$.

At any crossing $e$ there are now at most two lower and two upper
neighbours. For a lower neighbour $l$ and an upper one $u$ put
$L=s_e-s_l$, $R=s_u-s_e$. A row of unit mass sends
$R/(L+R)$ to $l$ and $L/(L+R)$ to $u$. Such rows generate the
cone of nonnegative rows of zero drift: match the amounts of
negative and positive first moment, which have the same sum.
Let $A$ have one column
$-\delta_e+(R\delta_l+L\delta_u)/(L+R)$ per choice, and let
$w$ have the corresponding entry $1/(a_ed_e)$. The program is
\[
 \max\{w^{\mathsf T}z:Az=b,\ z\ge0\}.
\]
Each column has strictly positive scalar product with
$(\phi(s_e))_e$ by strict convexity. Their total weighted by $z$
is $K$, so the feasible set is bounded and closed.
\end{proof}

\subsection{The largest number of visits to one crossing}
\label{sec:visits}

Take three labels $i<j<k$. The crossing $o=ik$ lies in slope
between $ij$ and $jk$. Denote these last two crossings by $l,u$
in increasing order and set $L=s_l$, $U=s_u$.
In the graph of consecutive crossings retain the vertices on
increasing paths from $l$ to $u$. This includes $o$, by following
its two lines. Consider walks that at each interior vertex choose
a row on retained neighbours with mean equal to the current slope,
and stop at $l$ or $u$. Choices may depend on past visits.

\begin{theorem}[Return factor]\label{thm:visits}
Fix an interior vertex $g$ of slope $y$. Among its retained
neighbours, let $d_-,d_+$ be the smallest positive slope distances
below and above $y$. Let $H_g(v)$ be the largest probability of
visiting $g$ before absorption from $v$. Including an initial visit,
the largest expected number of visits is
\[
 H_g(v)G_g,\qquad
 G_g=\frac{(y-L)(U-y)}{U-L}\left(\frac1{d_-}+\frac1{d_+}\right).
\]
One stationary choice attains these values for every starting vertex.
If $v$ and $g$ lie on a common increasing path from $l$ to $u$, then
\[
 H_g(v)=\min\left\{\frac{s_v-L}{y-L},\frac{U-s_v}{U-y}\right\}.
\]
In particular, with initial mass $a_o$ at $o$,
\begin{equation}\label{eq:occupation-application}
 a_oH_g(o)G_g\,\phi(y)
 \left[\left(1-\frac{\delta_{g,1}^2}{d_g^2}\right)^{-1/2}-1\right]
 \le d_l+d_u-d_o .
\end{equation}
\end{theorem}
\begin{proof}
Every interior vertex has neighbours on both sides. The conditional
variance of the slope increment is bounded below by the smallest
squared edge gap in this finite graph. The expected decrease of
$(s-L)(U-s)$ equals that variance. All policies therefore have
integrable absorption time. Stopping the slope martingale at
a first visit to $g$ or a terminal proves the displayed upper
bound on $H_g$. Following a common path by nearest-neighbour
martingale steps attains it. This applies in particular to any
neighbour of $g$, by adjoining its edge to a suitable increasing
path.

Starting at $g$, let $b$ be the expectation of the positive part
of the first increment. It also equals the expected negative part
in absolute value. Hence $1\le b(1/d_-+1/d_+)$.
The preceding hitting bound gives escape probability at least
$b(1/(y-L)+1/(U-y))\ge1/G_g$. The nearest bracketing row,
followed by optimal hitting from its two neighbours, attains equality.
For existence of a common stationary hitting rule, iterate the
finite-horizon hitting recursion with $g$ absorbing. Its increasing
limit satisfies the same maximum recursion since there are finitely
many bracketing rows. Choose a maximizing row at each vertex.
Optional stopping at the hit or absorption proves attainment.
Use this rule off $g$ and the nearest bracketing row at $g$.
The successive returns now give the asserted geometric sum.

The expected transition counts of this walk, multiplied by $a_o$,
form a martingale current. Since
$a_l+a_u=a_o$ and $a_ls_l+a_us_u=a_os_o$, the terminal masses are
$a_l,a_u$. The cost is $d_l+d_u-d_o$. Keeping just the term at
$g$ in Theorem~\ref{thm:occupation} proves \eqref{eq:occupation-application}.
\end{proof}

The return factor is intrinsic. Rotate the coordinate axes by
$\gamma$ with $h(s)=\cos\gamma+s\sin\gamma>0$ on $[L,U]$.
The new slope is $(s\cos\gamma-\sin\gamma)/h(s)$ and
$a'_e=h(s_e)a_e$. The order and the consecutive crossings on the
terminal interval are preserved. Weight a transition $e\to f$
by $h(s_f)/h(s_e)$. Affinity of $h$ preserves total probability,
and the new slopes have zero drift. The factors telescope along
a path, so $H'_g(v)=h(y)H_g(v)/h(s_v)$ and $G'_g=G_g$.
In particular the contribution $a_oH_g(o)G_g/(a_gd_g)$ to the
weighted occupation is unchanged.

\section{Angular estimates and lines of short pairs}

Recall the function $\Omega$ from \eqref{intro:energy}. Write
$\sigma_{pq}=\delta_{pq,k}/d_{pq}$ and
$\alpha_{pq}=\arcsin\sigma_{pq}$.  For a unit normal $u_\theta$, put
$y_p=p\cdot u_\theta$ and let $\beta_{pq}\in(-\pi/2,\pi/2]$ be the
signed projective angle from the line perpendicular to $u_\theta$ to
the line $pq$.  In particular,
$|y_p-y_q|/d_{pq}=|\sin\beta_{pq}|$.  Define
\[
 g_{pq}(\theta)
 =\sin\bigl((\alpha_{pq}-|\beta_{pq}|)_+\bigr).
\]
Direct integration gives
\begin{equation}\label{sharp:integral}
 \int_0^\pi g_{pq}(\theta)\,d\theta
 =2\int_0^{\alpha_{pq}}\sin(\alpha_{pq}-v)\,dv
 =\Omega(\sigma_{pq}).
\end{equation}

\begin{lemma}\label{sharp:angular}
For almost every $\theta$ and every $p\in P$, there are a number
$0\le v_p\le1$ and a set $B_p\subset P\setminus\{p\}$ of at most
$2k$ points such that
\begin{align}
 \sum_{q\ne p}g_{pq}(\theta)&\le k v_p,\label{sharp:sum}\\
 |y_p-y_r|&\ge v_p d_{pr}
 \qquad(r\ne p,\ r\notin B_p).\label{sharp:domination}
\end{align}
The choices may be made measurably in $\theta$.
\end{lemma}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
 \begin{scope}
  \node[anchor=west,font=\small\bfseries] at (-.1,2.45) {(a) Two active directions};
  \draw[->,gray] (-.1,.2)--(5.3,.2);
  \draw[dashed,gray] (2.65,-.12)--(2.65,2.05);
  \node[below] at (2.65,.2) {$0$};
  \fill[teal!18] (1.95,1.55) rectangle (4.65,1.82);
  \draw[teal,thick] (1.95,1.69)--(4.65,1.69);
  \fill[teal] (3.3,1.69) circle (1.8pt);
  \node[above] at (3.3,1.83) {$b$};
  \node[left] at (1.95,1.69) {$-A$};
  \node[right] at (4.65,1.69) {$R$};
  \fill[gold!18] (.35,.88) rectangle (3.18,1.15);
  \draw[gold,thick] (.35,1.02)--(3.18,1.02);
  \fill[gold] (1.76,1.02) circle (1.8pt);
  \node[below] at (1.76,.88) {$-c$};
  \node[left] at (.35,1.02) {$-L$};
  \node[right] at (3.18,1.02) {$B$};
  \draw[decorate,decoration={brace,amplitude=3pt},thick]
     (.35,.42)--(4.65,.42);
  \node[below,align=center] at (2.6,-.12)
     {$L+R\le\pi$,\quad $A+B\le\pi/3$};
  \node[align=center] at (2.6,-.75)
     {$\sin A+\sin B\le\sin\min\{L,R\}$};
 \end{scope}
 \begin{scope}[xshift=7.3cm,yshift=.2cm]
  \node[anchor=west,font=\small\bfseries] at (-1.7,2.25) {(b) The larger angular weight};
  \draw[->,gray] (-1.65,0)--(1.8,0) node[right] {$\beta$};
  \draw[->,gray] (0,-.05)--(0,1.95);
  \draw[teal,very thick,samples=101,domain=-90:90,variable=\x]
   plot ({\x/60},{1.8*sin(max(0,71.80512766-abs(\x)))});
  \draw[gray,dashed,thick,samples=101,domain=-90:90,variable=\x]
   plot ({\x/60},{1.8*max(0,.95-abs(sin(\x)))});
  \node[below] at (-1.197,0) {$-\alpha$};
  \node[below] at (1.197,0) {$\alpha$};
  \node[below] at (0,0) {$0$};
  \draw[teal,very thick] (-1.6,-.62)--(-1.2,-.62);
  \node[anchor=west] at (-1.1,-.62) {$\sin((\alpha-|\beta|)_+)$};
  \draw[gray,dashed,thick] (-1.6,-1.05)--(-1.2,-1.05);
  \node[anchor=west] at (-1.1,-1.05) {$(\sin\alpha-|\sin\beta|)_+$};
 \end{scope}
\end{tikzpicture}
\caption{The angular step in the sharp estimate. In (a), the two
forbidden arcs overlap at zero. The third altitude of their triangle
forces their union to have length at most $\pi$, which allows the two
sine weights to be added. In (b), the solid curve has integral
$\Omega(\sin\alpha)=2(1-\cos\alpha)$. Keeping this full weight yields
the sharp coefficient in Theorem~\ref{thm:sharp-intro}.}
\label{fig:angular}
\end{figure}

\begin{proof}
Fix $p$.  Declare partners $q,r$ to be in conflict when
\[
 w(p,q,r)<\max\{\delta_{pq,k},\delta_{pr,k}\}.
\]
Order the partners by increasing threshold, breaking ties by label.
Each partner conflicts with at most $k-1$ earlier partners, because
all of them give triangle widths strictly smaller than its threshold.
Greedy colouring therefore gives $k$ classes with no conflict inside
any class.

We work outside the finitely many directions needed to make signed
angles and ordering choices unambiguous.  Two partners in one class
satisfy
\begin{equation}\label{sharp:separation}
 d_\pi(\beta_{pq},\beta_{pr})
 \ge\max\{\alpha_{pq},\alpha_{pr}\},
\end{equation}
where $d_\pi$ is distance on the circle of length $\pi$.
Indeed, the altitudes of $pqr$ from $q$ and $r$ give
$|\sin(\beta_{pq}-\beta_{pr})|\ge
\max\{\sigma_{pq},\sigma_{pr}\}$.
If two active partners have signed angles of the same sign, the
distance between their angles is smaller than the larger of their
angular radii, contrary to \eqref{sharp:separation}.  Each class
therefore has at most two active partners.

For a fixed class, let $v$ be the sum of its active $g$-weights.
Exclude each active partner $q$ and every $r$ for which
$w(p,q,r)<\delta_{pq,k}$.  This excludes at most $k$ points per
active partner.  If there is just one active partner, a nonexcluded
direction has projective distance at least $\alpha_{pq}$ from its
direction.  The triangle inequality on the projective circle gives
\[
 |\beta_{pr}|\ge\alpha_{pq}-|\beta_{pq}|,
\]
and hence $|\sin\beta_{pr}|\ge v$.  Also $v\le1$.

Suppose there are two active partners.  Write their signed angles as
$b>0$ and $-c<0$, their angular radii as $\alpha,\alpha'$, and put
\[
 A=\alpha-b>0,\qquad B=\alpha'-c>0,\qquad s=b+c.
\]
Equation~\eqref{sharp:separation} implies $A\le c$ and $B\le b$.
The full triangle-width hypothesis gives the additional inequality
\begin{equation}\label{sharp:triangle-angle}
 \alpha+\alpha'\le\pi-s.
\end{equation}
To see this, let $\gamma_q,\gamma_{q'}$ be the angles at the two
partners in their triangle with $p$.  The altitude from $p$ is
$d_{pq}\sin\gamma_q=d_{pq'}\sin\gamma_{q'}$, so
$\alpha\le\gamma_q$ and $\alpha'\le\gamma_{q'}$.
The angle at $p$ is either $s$ or $\pi-s$.  The latter alternative
would imply $\alpha+\alpha'\le s$, although activity gives
$\alpha+\alpha'=s+A+B>s$.  Thus the angle at $p$ is $s$, proving
\eqref{sharp:triangle-angle}.

The two forbidden open arcs have union represented on the projective
circle by
\[
 (-L,R),\qquad
 L=c+\alpha'=2c+B,\qquad R=b+\alpha=2b+A.
\]
Their combined length is
$L+R=s+\alpha+\alpha'\le\pi$.  Every nonexcluded direction is
outside this union, and therefore has distance from zero at least
$C=\min\{L,R\}$.  The preceding inequalities give
\[
 A+B\le s,\qquad 2s+A+B\le\pi,
 \qquad
 A+B+\min\{A,B\}\le C\le\pi/2.
\]
In particular $A+B\le\pi/3$.  If $A\ge B$, then
\[
 \sin(A+2B)-\sin A
 =2\cos(A+B)\sin B\ge\sin B.
\]
The case $B\ge A$ is symmetric.  Consequently
\[
 v=\sin A+\sin B
 \le\sin\bigl(A+B+\min\{A,B\}\bigr)
 \le\sin C\le |\sin\beta_{pr}|,
\]
and $v\le1$.  This proves the required domination for one class,
with at most $2k$ exclusions.

Take $v_p$ to be the largest class sum, with $B_p$ the corresponding
exclusion set.  Empty classes have sum zero.  Summing the class sums
proves \eqref{sharp:sum}, and the preceding argument proves
\eqref{sharp:domination}.  All choices involve finitely many comparisons,
so fixed label rules give measurable choices.
\end{proof}

\subsection{Sharp bounds at each point}

\begin{theorem}[The angular bound at one point]\label{finite:pointwise}
Let $P$ be any set of $n\ge3$ distinct planar points and let
$1\le k\le n-2$.  For every $p\in P$,
\begin{equation}\label{finite:row-bound}
 \boxed{\displaystyle
 \sum_{q\ne p}\Omega\!\left(\frac{\delta_{pq,k}}{d_{pq}}\right)
 \le2k.}
\end{equation}
The coefficient $2$ is optimal.  In particular,
\begin{equation}\label{finite:global-bound}
 \sum_{p\ne q}\Omega\!\left(\frac{\delta_{pq,k}}{d_{pq}}\right)
 \le2kn,
\end{equation}
and, whenever $n$ is a multiple of $k+1$, configurations in general
position approach the right side arbitrarily closely.

More precisely, partition the partners at $p$ into the $k$
conflict-free classes used in Lemma~\ref{sharp:angular}.
Each nonempty class $C$ admits a line direction $\phi_C$,
independent of the projection direction, for which
\begin{align}
 \dist(q,\,p+\mathbb R u_{\phi_C})
   &\ge\delta_{pq,k} \qquad(q\in C),\label{finite:clearance}\\
 \sum_{q\in C}g_{pq}(\theta)
   &\le|u_\theta\cdot u_{\phi_C}|.
   \label{finite:directional-domination}
\end{align}
Here $u_\theta$ is the projection normal, as before.
\end{theorem}

\begin{proof}
Fix $p$ and one conflict-free class $C$, and abbreviate
$a_q=\delta_{pq,k}$, $d_q=d_{pq}$,
$\alpha_q=\arcsin(a_q/d_q)$.
Terms with $a_q=0$ may be omitted.  For $q,r\in C$,
\[
 w(p,q,r)\ge\max(a_q,a_r).
\]
Let $\vartheta_{qr}\in[0,\pi]$ be the angle between the actual
oriented rays $pq,pr$, and let $\gamma_q,\gamma_r$ be the other
two angles of the triangle.  Its altitude from $p$ equals both
$d_q\sin\gamma_q$ and $d_r\sin\gamma_r$.  Therefore
\begin{equation}\label{finite:opposite-arcs}
 \alpha_q+\alpha_r
 \le\gamma_q+\gamma_r=\pi-\vartheta_{qr}.
\end{equation}

On the oriented circle of length $2\pi$, let $I_q$ be the open
arc of radius $\alpha_q$ about the ray $pq$, and let
$A=\bigcup_{q\in C}I_q$.  The distance between the centres of
$I_q$ and $-I_r$ is $\pi-\vartheta_{qr}$, so
\eqref{finite:opposite-arcs} gives $A\cap(-A)=\varnothing$.
The two disjoint open sets $A,-A$ cannot cover the connected circle.
Choose a direction $\phi_C$ outside their union.
Its projective distance from every ray $pq$ is at least
$\alpha_q$, which proves \eqref{finite:clearance}.

We next use the same angular addition inequality as in
Lemma~\ref{sharp:angular}, with $\phi_C$ as a fixed comparison
direction.  There are at most two active partners in $C$ at any
generic angle.  With one active partner, the triangle inequality
for projective angles gives
$g_{pq}(\theta)\le|u_\theta\cdot u_{\phi_C}|$.
With two, write their signed angles relative to $\theta$ as
$b,-c$ relative to the line perpendicular to $u_\theta$, and their positive margins as
$A_0=\alpha_q-b$, $B_0=\alpha_r-c$.
The full-triangle argument in Lemma~\ref{sharp:angular} gives
\[
 A_0+B_0\le\pi/3,
 \qquad
 A_0+B_0+\min(A_0,B_0)
 \le\min(2b+A_0,2c+B_0)\le\pi/2.
\]
The direction $\phi_C$ is outside both forbidden arcs.  Hence its
distance from that perpendicular line is at least the middle minimum, and
\[
 \sin A_0+\sin B_0
 \le\sin\bigl(A_0+B_0+\min(A_0,B_0)\bigr)
 \le |u_\theta\cdot u_{\phi_C}|.
\]
This proves \eqref{finite:directional-domination}; continuity includes
the exceptional angles.  Integration over the projective circle gives
\[
 \sum_{q\in C}\Omega(a_q/d_q)
 \le\int_0^\pi|u_\theta\cdot u_{\phi_C}|\,d\theta=2.
\]
There are at most $k$ classes, proving \eqref{finite:row-bound} and
\eqref{finite:global-bound}.

For sharpness, take $n=m(k+1)$, $m\ge2$, and put $k+1$ distinct
points in each of $m$ fixed vertical columns, with all heights in
$[0,\varepsilon]$.  For a pair in one column, exactly $k-1$
third points are collinear with it.  Every other third point gives
\[
 \frac{w(p,q,r)}{d_{pq}}
 =\frac{|x_r-x_p|}{\max\{d_{pq},d_{pr},d_{qr}\}}
 \longrightarrow1
 \qquad(\varepsilon\downarrow0),
\]
uniformly over this finite configuration.  Thus each point has
$k$ summands tending to $2$, and the global sum tends to $2kn$.
Sufficiently small generic perturbations preserve the limit.
For a fixed point and any admissible $n,k$, the same construction
with $k+1$ points in its column and the remaining points outside
shows that the constant $2k$ in \eqref{finite:row-bound} is optimal.
\end{proof}

\begin{remark}
The direction $\phi_C$ is fixed for the whole class.  Thus the
proof establishes a pointwise angular comparison, which can also
be integrated against any nonnegative angular weight.
Equivalently, the total angular sum at $p$ is bounded by the width
function of a zonotope generated by at most $k$ unit segments.
Its perimeter is at most $2k$.
\end{remark}

\begin{theorem}[The quadratic bound at one point]\label{finite:quadratic-row}
For every $p\in P$ and every $1\le k\le n-2$,
\begin{equation}\label{finite:quadratic-bound}
 \sum_{q\ne p}\left(\frac{\delta_{pq,k}}{d_{pq}}\right)^2
 \le\frac32 k.
\end{equation}
The coefficient $3/2$ is optimal.  In particular, the ordered global
sum is at most $3kn/2$.
For one nonempty conflict-free class $C$ in the proof of
Theorem~\ref{finite:pointwise}, one has the stronger angular constraint
\begin{equation}\label{finite:radius-budget}
 \sum_{q\in C}\alpha_q+\max_{q\in C}\alpha_q\le\pi,
 \qquad \alpha_q=\arcsin\frac{\delta_{pq,k}}{d_{pq}}.
\end{equation}
\end{theorem}

\begin{proof}
Use the oriented arcs $I_q$ and their union $A$ from the proof of
Theorem~\ref{finite:pointwise}.  Since $A\cap(-A)=\varnothing$,
their total union length is at most $\pi$.
In any connected component of $A$, order the arc centres as
$\vartheta_1<\cdots<\vartheta_s$, with radii
$\alpha_1,\ldots,\alpha_s$.  This component has length at most
$\pi$.  The projective separation inequality gives
\[
 \vartheta_{i+1}-\vartheta_i
 \ge\max(\alpha_i,\alpha_{i+1}).
\]
It also ensures that the first and last arc supply the two endpoints
of the component.  Its length is consequently at least
\begin{align*}
 \alpha_1+\alpha_s+
       \sum_{i=1}^{s-1}\max(\alpha_i,\alpha_{i+1})
 &=\sum_{i=1}^s\alpha_i+
   \frac12\left(\alpha_1+\alpha_s+
                    \sum_{i=1}^{s-1}|\alpha_{i+1}-\alpha_i|\right)\\
 &\ge\sum_{i=1}^s\alpha_i+\max_i\alpha_i.
\end{align*}
Summing over components proves \eqref{finite:radius-budget}.

We claim that every finite list $0\le\alpha_i\le\pi/2$ satisfying
\[
 \sum_i\alpha_i+\max_i\alpha_i\le\pi
\]
has $\sum_i\sin^2\alpha_i\le3/2$.
Put $M=\max_i\alpha_i$.  The case $M=0$ is immediate.
If $0<M\le\pi/4$, the quotient
$\sin^2x/x$ is increasing on $[0,M]$, and hence
\[
 \sum_i\sin^2\alpha_i
 \le\left(\frac\pi M-1\right)\sin^2M\le\frac32.
\]
The last function is increasing on $(0,\pi/4]$: its derivative has
the sign of $2M(\pi-M)\cos M-\pi\sin M$, which is nonnegative
because $\tan M\le4M/\pi\le2M(1-M/\pi)$.
Its value at $\pi/4$ is $3/2$.

Suppose $M\ge\pi/4$ and remove one angle equal to $M$.
The remaining total is at most $\pi-2M\le\pi/2$.
For two angles with fixed sum $s\le\pi/2$,
\[
 \sin^2a+\sin^2(s-a)
 =1-\cos s\cos(2a-s)
\]
increases as their difference increases.  Subject to the bound $M$
on each angle, their total contribution is therefore maximized by
concentrating the remaining mass into as many angles equal to $M$
as possible and at most one smaller angle.
For $\pi/4\le M\le\pi/3$ this gives
\[
 \sum_i\sin^2\alpha_i\le2\sin^2M+\sin^2(3M)\le\frac32.
\]
Indeed, putting $u=\sin^2M\in[1/2,3/4]$, the difference between
the last expression and $3/2$ is
$16(u-1/4)(u-1/2)(u-3/4)\le0$.
For $\pi/3\le M\le\pi/2$, concentration instead gives
\[
 \sum_i\sin^2\alpha_i
 \le\sin^2M+\sin^2(2M)
 =5u-4u^2\le\frac32,
 \qquad u\in[3/4,1].
\]
This proves the claim.  Apply it separately to each of the at most
$k$ conflict-free classes.

For sharpness, fix one vertex $p$ of an equilateral triangle and
put $k$ points close to each of its other two vertices.  For a partner
in either group, the $k-1$ other points of that group give widths
tending to zero, whereas all $k$ points of the opposite group give
width-to-length ratio tending to $\sqrt3/2$.  Thus the left side
of \eqref{finite:quadratic-bound} tends to
$2k\cdot3/4=3k/2$.  The points may be perturbed into general position.
\end{proof}

\subsection{A local finite inequality}

\begin{theorem}\label{sharp:local}
Let $S\subseteq P$ have at least two points, and write
$\mathcal P_S=\operatorname{per}(\operatorname{conv}S)$.
For each $p\in S$, omit an arbitrary set
$J_p\subseteq S\setminus\{p\}$ of size at most $j$.  Suppose that
positive numbers $h_p$ satisfy
\[
 h_p\sum_{r\in S\setminus(\{p\}\cup J_p)}d_{pr}^{-1}\le1,
 \qquad H=\max_{p\in S}h_p.
\]
The thresholds $\delta_{pq,k}$ continue to use all of $P$.
For every $s>0$,
\begin{equation}\label{sharp:finite}
 \sum_{p\in S}h_p\sum_{q\in P\setminus\{p\}}
       \Omega\!\left(\frac{\delta_{pq,k}}{d_{pq}}\right)
 \le
 \frac{k\mathcal P_S}{2\log(1+\mathcal P_S/(\pi s))}
 \left(1+\frac{(8k+4j+2)H}{s}\right).
\end{equation}
\end{theorem}

\begin{proof}
For a generic direction, use Lemma~\ref{sharp:angular} and put
$m_p=h_pv_p$, $W=\sum_{p\in S}m_p$, and
$L=\max_{p\in S}y_p-\min_{p\in S}y_p$.
Call distinct $p,r$ compatible when neither excludes the other through
$B_p\cup J_p$ or $B_r\cup J_r$.  For a compatible pair,
\[
 \frac{m_pm_r}{|y_p-y_r|}
 \le\frac{h_ph_r\min(v_p,v_r)}{d_{pr}}
 \le\frac{h_p^2v_p+h_r^2v_r}{2d_{pr}}.
\]
Summing over ordered compatible pairs gives
\begin{equation}\label{sharp:energy-upper}
 \mathcal E:=\sum_{\substack{p,r\in S\\p,r\text{ compatible}}}
                \frac{m_pm_r}{|y_p-y_r|}\le W.
\end{equation}

For $a>0$, the function
$F_a(x)=\sum_{p\in S}m_p\mathbf1_{[y_p,y_p+a]}(x)$ has integral
$aW$ and support of length at most $L+a$.  Therefore
\[
 \sum_{p,r\in S}m_pm_r
       \left(1-\frac{|y_p-y_r|}{a}\right)_+
 =\frac1a\int_{\mathbb R}F_a(x)^2\,dx
 \ge\frac{aW^2}{L+a}.
\]
The diagonal contributes at most $HW$.  Directed exclusions have
out-degree at most $2k+j$, so removing both orders of every excluded
pair costs at most $2(2k+j)HW$.  Integrate the resulting compatible-pair
inequality against $2\,da/a^2$ on $[s,\infty)$ and use
\[
 2\int_0^\infty(1-b/a)_+\,\frac{da}{a^2}=\frac1b
 \quad(b>0).
\]
It follows that
\[
 \mathcal E\ge
 \frac{2W^2}{L}\log(1+L/s)
 -\frac{(8k+4j+2)HW}{s}.
\]
Together with \eqref{sharp:energy-upper}, this implies
\[
 W\le\frac12
 \left(1+\frac{(8k+4j+2)H}{s}\right)
 \frac{L}{\log(1+L/s)}.
\]
The quotient is continuous at $L=0$ and concave for $L\ge0$, because
\[
 \frac{L}{\log(1+L/s)}
 =\int_0^1s^{1-u}(s+L)^u\,du.
\]
Finally, integrate \eqref{sharp:sum}, use \eqref{sharp:integral},
apply Jensen's inequality, and use Cauchy's perimeter identity
$\int_0^\pi L\,d\theta=\mathcal P_S$.
\end{proof}

\subsection{The optimal asymptotic constant}\label{sharp:asymptotic-section}

We now prove Theorem~\ref{thm:sharp-intro}.

\begin{proof}[Upper bound in Theorem~\ref{thm:sharp-intro}]
Put $D=\operatorname{diam}P$.  In Theorem~\ref{sharp:local} take
$S=P$, $j=k$, and $h_p=1/U_{p,k}$.  Since
$U_{p,k}\ge(n-1-k)/D$, one has $H\le D/(n-1-k)$.
Choose $s=D(k/n)\log(n/k)$.  Then
\[
 \frac{(12k+2)H}{s}=O\!\left(\frac1{\log(n/k)}\right),
 \qquad
 \log\left(1+\frac{\mathcal P}{\pi s}\right)
 =\log(n/k)-\log\log(n/k)+O(1),
\]
uniformly, because $2D\le\mathcal P\le\pi D$.
Substitution in \eqref{sharp:finite} proves the result.
\end{proof}

\begin{proof}[Optimality of the coefficient]
Set $m=\lceil n/(k+1)\rceil$.  Use columns of abscissae $i/m$,
$1\le i\le m$, with $k+1$ distinct points in each of the first
$m-1$ columns and the remaining points in the last.  All heights lie
in $[0,m^{-2}]$.  For a point $p$ in a full column, its $k$ nearest
neighbours are precisely the other points of that column.  Hence,
with $H_j=\sum_{i=1}^j1/i$,
\[
 U_{p,k}\le2m(k+1)H_{m-1}.
\]
For a pair $p,q$ in that column, exactly $k-1$ third points lie in
the same column.  A point outside the column has horizontal distance
$x\ge1/m$ from it.  The doubled triangle area is $xd_{pq}$ and its
longest side is at most $\sqrt{x^2+m^{-4}}$.  Thus
\[
 \frac{\delta_{pq,k}}{d_{pq}}\ge(1+m^{-2})^{-1/2},
 \qquad
 \Omega\!\left(\frac{\delta_{pq,k}}{d_{pq}}\right)
 \ge2\left(1-\frac1{\sqrt{m^2+1}}\right).
\]
Summing the $k$ partners in each of the first $(m-1)(k+1)$ points gives
\[
 \sum_p\frac1{U_{p,k}}\sum_{q\ne p}\Omega(\sigma_{pq})
 \ge
 \frac{k(1-1/m)}{H_{m-1}}
      \left(1-\frac1{\sqrt{m^2+1}}\right).
\]
The perimeter is $2+O(1/m)$, while
$\log(n/k)=\log m+O(1)$ uniformly in $k$.
This is the asserted matching lower bound.  Distances, finite order
statistics, trimmed reciprocal sums, and $\Omega$ are continuous at
these distinct-point configurations.  A sufficiently small perturbation
therefore puts the configuration in general position with an arbitrarily
small relative loss.
\end{proof}

\begin{remark}
The sharp constant above concerns the nonlinear quantity $\Omega$.
Replacing $\Omega(x)$ by $x^2$ gives an upper coefficient $1/2$ and
the column construction gives a lower coefficient $1/4$.
The optimal coefficient for that quadratic variant is not determined
by the present argument.
\end{remark}

\paragraph{The quadratic coefficient.}
For the quadratic variant of \eqref{intro:energy}, the best universal
leading coefficient lies between $9/32$ and $1/2$.
The upper bound follows from $x^2\le\Omega(x)$.
The lower bound already holds for $k=1$ and follows from a different
configuration at two length scales.

Let $n=4m$, put
$\varepsilon_m=(m\sqrt{\log m})^{-1}$, and place a translate of
\[
 \varepsilon_m\{(1,0),(0,1),(-1,0),(0,-1)\}
\]
at each of the centres $(i/m,0)$, $1\le i\le m$.
Within one diamond, the four sides have length
$\sqrt2\varepsilon_m$ and minimum triangle width
$(1-o(1))\varepsilon_m$.  The vertical diagonal has length
$2\varepsilon_m$ and minimum width $\varepsilon_m$.
Thus the ordered quadratic sum contributed inside each diamond
is at least
\[
 2\left(4\cdot\frac12+\frac14\right)-o(1)
 =\frac92-o(1).
\]
For the side estimate, every point outside the diamond has horizontal
separation at least $1/m-O(\varepsilon_m)$.  Its triangle with that
side has doubled area
$\varepsilon_m|\Delta x|(1+O(m\varepsilon_m))$ and longest side
$|\Delta x|(1+O(m\varepsilon_m))$, uniformly.  Its width is therefore
$(1+O(m\varepsilon_m))\varepsilon_m$.  Triangles on the vertical
diagonal and an outside point have width
$(2+o(1))\varepsilon_m$, so the internal third points give its
minimum $\varepsilon_m$.

The reciprocal distances to the other diamonds satisfy, uniformly
over $p$,
\[
 \sum_{q\text{ outside the diamond of }p}d_{pq}^{-1}
 \le 8mH_{m-1}+O(m^2\varepsilon_m).
\]
The remaining distances inside the diamond contribute
$O(\varepsilon_m^{-1})=O(m\sqrt{\log m})$ even before one nearest
neighbour is omitted.  Hence
\[
 U_{p,1}\le(8+o(1))m\log m
 \qquad\text{uniformly in }p.
\]
The hull perimeter is $2+o(1)$, so
\[
 \sum_p\frac1{U_{p,1}}
       \sum_{q\ne p}\left(\frac{\delta_{pq,1}}{d_{pq}}\right)^2
 \ge\frac{9-o(1)}{16\log m}
 =\left(\frac9{32}-o(1)\right)\frac{\cP}{\log n}.
\]
A generic perturbation of size $o(\varepsilon_m)$, chosen sufficiently
small for each $m$, preserves the estimate.  The separation of scales is essential: the internal
reciprocal-distance contribution is negligible compared with
$m\log m$, while the diamond still occupies a vanishing fraction
of the separation between consecutive centres.

\subsection{Critical energy and well-spaced configurations}
\begin{proof}[Proof of Theorem~\ref{thm:riesz}]
Fix $p$. The projective directions of $pq$ and $pr$ have distance
at least $\max\{\arcsin(t/d_{pq}),\arcsin(t/d_{pr})\}$, by the
altitudes from $q$ and $r$. Arcs of radii
$\tfrac12\arcsin(t/d_{pq})$ therefore have disjoint interiors on
a circle of length $\pi$. Consequently
\[
 t\sum_{q\ne p}d_{pq}^{-1}
 \le\sum_{q\ne p}\arcsin(t/d_{pq})\le\pi.
\]
Apply Theorem~\ref{sharp:local} with $S=P$, $k=1$, $j=0$ and
$h_p=t/\pi$. Since $\Omega(x)\ge x^2$, this proves
\eqref{eq:finite-riesz}. The choice $s=t\log(D/t)$ gives the
asymptotic statement, using $2D\le\cP\le\pi D$.
\end{proof}

\begin{corollary}\label{cor:regular}
Suppose $\sum_{r\ne p}d_{pr}^{-1}\le Cn/D$ for every $p\in P$.
For $0<\lambda\le1$, the number of ordered pairs satisfying
$\delta_{pq,k}\ge\lambda d_{pq}$ is
\[
 O\!\left(\frac{Ckn}{\lambda^2\log(n/k)}\right)
 \qquad(n/k\to\infty).
\]
\end{corollary}
\begin{proof}
Every such ordered pair contributes at least $\lambda^2D/(Cn)$ to
$\mathcal E_k(P)$. Apply Theorem~\ref{thm:sharp-intro} and
$\cP\le\pi D$.
\end{proof}

A separation bound $d_{pq}\ge\gamma D/\sqrt n$, with fixed
$\gamma>0$, implies this potential hypothesis. Disjoint discs of
radius $\gamma D/(2\sqrt n)$ show that the $j$th nearest neighbour
of any point is at distance at least a constant multiple, depending
only on $\gamma$, of $D\sqrt{j/n}$. Summing reciprocals gives the claim.

\subsection{Lengths of successive chords}\label{sec:chords}
Write $t=w_3(P)>0$. At a point $p$, order the other $n-1$ points
by their projective directions and label them $q_i$ in this order.
Choose unit representatives $v_i$ in one half-turn and write
$q_i-p=\epsilon_i r_i v_i$ with $\epsilon_i=\pm1$. Close the list
with $v_n=-v_1$, $\epsilon_n=-\epsilon_1$, $r_n=r_1$ and $q_n=q_1$.
Write $\alpha_i$ for the positive gaps and put
\[
 w_i=\arcsin(t/r_i),\quad
 V_p=\sum_i|w_{i+1}-w_i|,\quad
 s_p=\pi-\sum_iw_i-\tfrac12 V_p .
\]
The two altitudes at $q_i,q_{i+1}$ give
$\alpha_i\ge\max(w_i,w_{i+1})$. Thus $s_p$ is the sum of the
nonnegative remainders $e_i=\alpha_i-\max(w_i,w_{i+1})$.

\begin{proposition}[Projective chord lengths]\label{prop:chords}
Set $S=\sum_p s_p$, $V_*=\sum_p V_p$.
The sum of all chord lengths in the $n$ cyclic lists satisfies
\[
 \sum_p\sum_i |q_{i+1}-q_i|
 \le \frac{\pi}2 t n(n-1)+DS+\frac{D^2}{t}V_*
       +\frac{D}{\arcsin(t/D)}(S+V_*).
\]
\end{proposition}

\begin{proof}
Write $r\le s$ for two consecutive radii and
$w_r=\arcsin(t/r)$, $w_s=\arcsin(t/s)$.
Then $s-r\le(rs/t)(w_r-w_s)$. For equal signs the chord is
at most $s-r+r\alpha_i$, by going first to the smaller radius.
Use $rw_r\le\pi t/2$ and $re_i\le De_i$.
For opposite signs the chord is at least
$(r+s)\cos(\alpha_i/2)$, by squaring. The altitude from $p$ gives
\[
 rs\sin\alpha_i\ge t(r+s)\cos(\alpha_i/2),\qquad
 \alpha_i\ge2\arcsin\frac{t/r+t/s}{2}\ge2w_s.
\]
Hence $e_i+|w_r-w_s|\ge w_s\ge\arcsin(t/D)$.
The number of opposite signs at $p$ is at most
$(s_p+V_p)/\arcsin(t/D)$. Bound their chords by $D$ and sum.
\end{proof}

The local argument controls a path which can change its root after
every chord. Cut the projective circle at a direction not used by a
pair, and process the pairs in increasing angle. Start with $b_i=0$.
At $e=\{i,j\}$ put $b_i=b_j=\max(b_i,b_j)+1/d_e$, using the two
old values on the right. Denote their absolute difference before this
update by $a_e$. Tied pairs are disjoint, so their updates commute.

\begin{proposition}[Ordered paths]\label{prop:paths}
The largest final value is the maximum of $\sum_{e\in\gamma}1/d_e$
over strictly increasing paths $\gamma$ of pairs with consecutive
pairs sharing a point. Moreover
\[
 2\sum_e d_e^{-1}+\sum_e a_e=\sum_i b_i<(\pi+1)n/t .
\]
\end{proposition}
\begin{proof}
After each step $b_i$ is the greatest weight of a processed path
ending at a pair containing $i$, or zero if there is none. The update
increases the total by $2/d_e+a_e$. For consecutive pairs $e,f$
on a path with angular gap $\alpha$, both
$d_e\sin\alpha$ and $d_f\sin\alpha$ are at least $t$. The gaps sum
to less than $\pi$, so all terms except the first contribute less
than $\pi/t$. The first contributes at most $1/t$.
\end{proof}

\subsection{An incidence estimate for the lines of short pairs}
\label{sec:short-lines}

A short pair excludes a wide tube far from the pair. This gives a
power saving when enough of the excluded tubes have distinct
positions and slopes. The separation is needed at only one scale.
We use the high--low method for tubes
\cite{GSW,CPZi}. Two translations of the longitudinal cutoff
will give a summable estimate over the larger angles.

\begin{theorem}[Separated lines of short pairs]\label{thm:line-packing}
Let $P\subset[0,1]^2$ have $n\ge3$ points and $0<\rho\le1/64$. Suppose every point of
\[
 U=[1/16,3/16]\times[1/4,3/4]
\]
is within $\rho$ of a point of $P$. Consider pairs of points of $P$
of distance at most $2\rho$, both with first coordinate at least
$3/4$. Keep lines $y=ax+b$ through such pairs with $|a|\le1/8$
and $5/16\le ax+b\le11/16$ on $[0,1]$.
If $J\ge1$ of their parameters $(a,b)$ are mutually at distance
at least $\rho$, then
\begin{equation}\label{eq:line-packing}
 w_3(P)\le C\rho^{5/3}J^{-1/3}.
\end{equation}
At $\rho\asymp n^{-1/2}$, the condition
$J\gtrsim n^{1/2+\epsilon}$ gives $w_3(P)=O(n^{-1-\epsilon/3})$.
In particular $J\gtrsim n$ gives $w_3(P)=O(n^{-7/6})$.
\end{theorem}

\begin{proof}
Write $t=w_3(P)>0$, the case $t=0$ being immediate.
Choose a maximal $\rho$-separated subset $A$ of the points of $P$
within $\rho$ of $U$. It is a $2\rho$-net of $U$, and packing and
covering give $|A|\asymp\rho^{-2}$. Projecting onto a coordinate
axis and summing consecutive two-gap spans gives $t\le C_0\rho^2$
for an absolute $C_0$. For the finitely bounded range of $\rho$
where the covering estimate alone gives fewer than three points,
increase $C_0$ using $t\le\sqrt2$.

For any of the chosen pairs $p,q$ and $x\in A$, twice the area
of $pqx$ is at least $t|x-p|$. Consequently
\[
 \dist(x,\ell_{pq})\ge\frac{t|x-p|}{|p-q|}\ge\frac{t}{4\rho}.
\]
Put $\delta=t/(C_1\rho)$ with $C_1$ a fixed constant sufficiently
large that $\delta\le\rho/8$ and this distance is at least
$4\delta$. Let $F$ be the sum of the uniform probability densities
on the $\delta$-disks about $A$. They are disjoint, so
$\|F\|_2^2\lesssim\rho^{-2}\delta^{-2}$.

Choose a smooth nonnegative even probability density $\psi$ supported
in the disk of radius $4$ and bounded below by a positive constant
on the disk of radius $3$. Write
$\psi_\rho(x)=\rho^{-2}\psi(x/\rho)$. Then
$F*\psi_\rho\gtrsim\rho^{-2}$ on $U$.
Fix smooth nonnegative nonzero functions $\chi,\omega$ supported
in $(1/16,3/16)$ and $(-1,1)$ respectively. For a chosen line
$\ell$ put
\[
 g_\ell(x,y)=\chi(x)\omega((y-ax-b)/\delta),\qquad
 h_\ell=g_\ell-g_\ell*\psi_\rho .
\]
Each $g_\ell$ is supported in $U$, has integral comparable to $\delta$,
and vanishes on the support of $F$. Thus
\begin{equation}\label{eq:line-duality}
 J\delta\rho^{-2}\lesssim
 \left|\left\langle F,\sum_\ell h_\ell\right\rangle\right|
 \le \|F\|_2\left\|\sum_\ell h_\ell\right\|_2 .
\end{equation}

We show $\sum_{\ell'}|\langle h_\ell,h_{\ell'}\rangle|\lesssim\delta$
for each $\ell$. Put $\theta=|a-a'|$. Intersection of the thickened
supports requires $|b-b'|\lesssim\theta+\rho$. For $\theta\le\rho$
there are therefore only $O(1)$ terms by separation and each is
$O(\delta)$ by Cauchy--Schwarz.

For $\theta>\rho$ let $\tau_u g(x)=g(x-u)$ denote translation in the
plane. Consider
\[
 K(u,v)=\langle\tau_u g_\ell,\tau_v g_{\ell'}\rangle .
\]
Change variables to
$z=(y-ax-b-u_2+au_1)/\delta$ and
$z'=(y-a'x-b'-v_2+a'v_1)/\delta$. The Jacobian factor is
$\delta^2/\theta$. The integrand is
$\omega(z)\omega(z')\chi(x-u_1)\chi(x-v_1)$, where $x$ is now
affine in $u,v,z,z'$ and its translation derivatives are
$O(1/\theta)$. Hence
$\|\nabla_u\nabla_v K\|\lesssim\delta^2/\theta^3$.
The inner product of the two differences is the average of
\[
 K(0,0)-K(u,0)-K(0,v)+K(u,v)
\]
against $\psi_\rho(u)\psi_\rho(v)$. Its absolute value is at most
$C\rho^2\delta^2/\theta^3$.
On $h<\theta\le2h$, $h\ge\rho$, at most $O((h/\rho)^2)$ parameters
contribute. Summing $O(\delta^2/h)$ over dyadic $h$ gives
$O(\delta^2/\rho)=O(\delta)$.

Thus $\|\sum_\ell h_\ell\|_2^2\lesssim J\delta$.
Equation~\eqref{eq:line-duality} gives $J\delta^3\lesssim\rho^2$,
as asserted.
\end{proof}

The conclusion can also be stated without selecting lines. For any
list of $m$ admissible pairs, let $B$ be the mean number of list
entries at parameter distance less than $\rho$ from an entry,
counting the entry itself. A random ordering retains a separated
sublist by keeping each entry earlier than all its neighbours.
The expected size is at least $m/B$ by Cauchy--Schwarz. Hence
$w_3(P)\lesssim\rho^{5/3}(B/m)^{1/3}$. For a net at scale
$n^{-1/2}$ with $m\gtrsim n$ this bounds the loss from coincident lines
and lines with nearby parameters by $B^{1/3}$.

\section{Extremal triangles and finite maximizers}
\label{geo:section}

Write $t=w_3(P)>0$ and $D=\operatorname{diam}P$, and let $\ell_{pq}$ denote the line through distinct points $p,q$.  Thus every altitude
of every triangle of $P$ is at least $t$.  A triangle is
\emph{minimal} when its smallest altitude is $t$.  The geometry of
these active constraints is useful both for strip estimates and for
optimization: a minimal triangle isolates its apex in projection,
and minimal triangles with different apices that share legs form convex chains.  We first
quantify the restriction imposed by an arbitrary triple.

\subsection{The diameter of every triple}

\begin{theorem}\label{geo:pin:thm:diameter}
Let $n\ge4$.  Every three-point subset $S\subset P$, of diameter $d$,
satisfies
\begin{equation}\label{geo:pin:eq:maincount}
 d\ge2t,\qquad
 n\le6+\frac{4D}{t}\left(\frac dt-2\right).
\end{equation}
In particular, for $n\ge7$,
\begin{equation}\label{geo:pin:eq:maingap}
 \operatorname{diam}S\ge
 2t+\frac{(n-6)t^2}{4D}
 \qquad\text{for every three-point subset }S.
\end{equation}
If a minimal triangle has apex angle $\theta$ opposite its longest
side and $n\ge5$, then
\begin{equation}\label{geo:pin:eq:apex-main}
 -\cos\theta\ge\frac{(n-4)t}{4D}>0.
\end{equation}
\end{theorem}

The first inequality is attained by a three-vertex subset of a square.
The quantitative term in \eqref{geo:pin:eq:maingap} measures how much
larger every triple must be when more points are present.  The proof
covers all remaining points by at most three strips.  Their angular
apertures are determined by the chosen triple, and each aperture
forces its opposite side to be long.

\subsubsection{Separating directions through the three vertices}
Fix $S=\{a,b,r\}\subset P$. At a vertex $v\in S$, let $\theta_v\in(0,\pi)$ be its interior angle, and let $a_v,b_v$ denote the two adjacent side lengths. Define
\begin{equation}\label{geo:pin:eq:apertures}
 \omega_v=\theta_v-\arcsin(t/a_v)-\arcsin(t/b_v).
\end{equation}
For each $v$ with $\omega_v\ge0$, set $\beta_v=\omega_v/2$. Angles of unoriented lines are taken modulo $\pi$.

\begin{lemma}\label{geo:pin:lem:interval}
The lines through $v$ which separate the other two vertices of $S$ and have distance at least $t$ from both form one closed angular interval of length $\omega_v$, when $\omega_v\ge0$. The set is empty when $\omega_v<0$.
\end{lemma}
\begin{proof}
Rotate the adjacent rays to angles $0$ and $\theta=\theta_v$. A separating line has a representative direction $\varphi\in(0,\theta)$. Write
\[
 \alpha=\arcsin(t/a_v),\qquad \gamma=\arcsin(t/b_v).
\]
The two distance inequalities are
\[
 a_v\sin\varphi\ge t,\qquad b_v\sin(\theta-\varphi)\ge t.
\]
The altitudes of $S$ give $a_v\sin\theta\ge t$ and $b_v\sin\theta\ge t$. Hence
\[
 \alpha,\gamma\le\min\{\theta,\pi-\theta\}.
\]
The upper branches of the two sine inequalities therefore give no additional truncation inside $(0,\theta)$. Their intersection is exactly
\[
 [\alpha,\theta-\gamma],
\]
with length $\omega_v$.
\end{proof}

\begin{lemma}\label{geo:pin:lem:separation}
Every $q\in P\setminus S$ lies on one of the lines described in Lemma~\ref{geo:pin:lem:interval}, for at least one $v\in S$.
\end{lemma}
\begin{proof}
Write the barycentric coordinates of $q$ with respect to $S$ as
\[
 q=\lambda_1p_1+\lambda_2p_2+\lambda_3p_3,
 \qquad \lambda_1+\lambda_2+\lambda_3=1.
\]
All three coefficients are nonzero, since no three points are collinear. Two coefficients have the same sign. If they are $\lambda_j,\lambda_k$, the line joining $q$ to the remaining vertex $p_i$ meets the relative interior of $p_jp_k$ at
\[
 \frac{\lambda_jp_j+\lambda_kp_k}{\lambda_j+\lambda_k}.
\]
It separates those two vertices. Their distances from that line are altitudes of the triangles $p_iqp_j$ and $p_iqp_k$, so both are at least $t$.
\end{proof}

The covering strips can be counted using the minimum width.
\begin{lemma}\label{geo:pin:lem:stripcount}
A closed strip of full width $w\ge0$ contains at most $2+2w/t$ points of $P$.
\end{lemma}
\begin{proof}
Order the $m$ points in the strip by projection onto its normal, writing their projected coordinates as $y_1\le\cdots\le y_m$. Every three consecutive points satisfy
\[
 y_{i+2}-y_i\ge t.
\]
Indeed, their triangle is contained in a strip of this width. The minimum width of a triangle is its smallest altitude: between consecutive edge-normal directions its width is a positive sinusoid, whose minimum on the interval occurs at an endpoint. Thus a smaller projected range would contradict the definition of $t$.

The sum of the $m-2$ two-step gaps is
\[
 y_{m-1}+y_m-y_1-y_2\le2w.
\]
For $m\ge3$ this gives $(m-2)t\le2w$; the cases $m\le2$ are immediate.
\end{proof}

Let $V=\{v\in S:\omega_v\ge0\}$ and $k=|V|$. For $v\in V$, let $\ell_v$ be the middle line of the interval in Lemma~\ref{geo:pin:lem:interval}. Every admissible $q$ assigned to $v$ has $|q-v|\le D$ and lies at angle at most $\beta_v$ from $\ell_v$. Consequently it lies in the strip about $\ell_v$ of half-width $D\sin\beta_v$. That strip also contains $v$. Lemmas~\ref{geo:pin:lem:separation} and \ref{geo:pin:lem:stripcount} give
\begin{equation}\label{geo:pin:eq:angularcount}
 \boxed{\qquad
 n\le3+k+\frac{4D}{t}\sum_{v\in V}\sin\beta_v.
 \qquad}
\end{equation}
The term $3-k$ counts the reference vertices not already assigned to their own strips. When $k=0$, Lemma~\ref{geo:pin:lem:separation} says that $S$ has no fourth point at width $t$.

\subsubsection{The aperture forces a long opposite side}
The next inequality converts \eqref{geo:pin:eq:angularcount} into a bound involving only $d/t$.

\begin{lemma}\label{geo:pin:lem:metric}
For $v\in V$, let $d_v$ be the opposite side length and $H_v$ the altitude from $v$ to that side. Then
\begin{equation}\label{geo:pin:eq:metric}
 \boxed{\qquad
 d_v\ge2\bigl(t\sec\beta_v+H_v\tan\beta_v\bigr).
 \qquad}
\end{equation}
In particular, $d_v\ge2t$ and, with $z=d/t\ge2$,
\begin{equation}\label{geo:pin:eq:individual}
 \sin\beta_v\le\frac{z^2-4}{z^2+4}\le\frac{z-2}{2}.
\end{equation}
\end{lemma}
\begin{proof}
Translate $v$ to the origin and take the middle separating line as the vertical axis. Write the other two vertices as
\[
 a=(-A,y_a),\qquad b=(B,y_b),\qquad A,B>0.
\]
Abbreviate $\beta=\beta_v$. The two extreme admissible lines, at angles $\pm\beta$ from this axis, give
\begin{equation}\label{geo:pin:eq:extremes}
 A\cos\beta-|y_a|\sin\beta\ge t,
 \qquad B\cos\beta-|y_b|\sin\beta\ge t.
\end{equation}
The line $ab$ meets the vertical axis away from the origin. Reflect across the horizontal axis so that its intersection is $(0,y_0)$ with $y_0>0$. Let its slope be $\tan\gamma$, with $x=\cos\gamma>0$. Then
\[
 y_a=y_0-A\tan\gamma,\quad
 y_b=y_0+B\tan\gamma,\quad
 y_0=H_v/x,\quad d_v=(A+B)/x.
\]
Using $|y_a|\ge y_a$ and $|y_b|\ge y_b$ in \eqref{geo:pin:eq:extremes} yields
\[
 A(\cos\beta+\tan\gamma\sin\beta)\ge t+y_0\sin\beta,
\]
\[
 B(\cos\beta-\tan\gamma\sin\beta)\ge t+y_0\sin\beta.
\]
Both coefficients on the left are positive. Put $s=\sin\beta$. Their product is $(x^2-s^2)/x^2$, so $x>s$. Adding the two resulting lower bounds gives
\begin{equation}\label{geo:pin:eq:intermediate}
 d_v\ge\frac{2\cos\beta\,(tx+H_vs)}{x^2-s^2}.
\end{equation}
The comparison with $x=1$ follows from the exact identity
\begin{align}\label{geo:pin:eq:positiveidentity}
 &(tx+H_vs)(1-s^2)-(t+H_vs)(x^2-s^2)\notag\\
 &\hspace{22mm}=(1-x)\bigl[t(x+s^2)+H_vs(1+x)\bigr]\ge0.
\end{align}
All denominators are positive, so \eqref{geo:pin:eq:intermediate} implies
\[
 d_v\ge\frac{2(t+H_v\sin\beta)}{\cos\beta},
\]
which is \eqref{geo:pin:eq:metric}.

Since $H_v\ge t$ and $d_v\le d$, we obtain
\[
 \sec\beta+\tan\beta\le z/2.
\]
The identity $(\sec\beta+\tan\beta)^2=(1+\sin\beta)/(1-\sin\beta)$ gives the first inequality in \eqref{geo:pin:eq:individual}. The second follows from
\begin{equation}\label{geo:pin:eq:glinear}
 \frac{z-2}{2}-\frac{z^2-4}{z^2+4}
 =\frac{z(z-2)^2}{2(z^2+4)}\ge0.
\end{equation}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{geo:pin:thm:diameter}]
Since $n\ge4$, Lemma~\ref{geo:pin:lem:separation} gives $k\ge1$. Lemma~\ref{geo:pin:lem:metric} therefore implies $d\ge2t$.

When $k\le2$, \eqref{geo:pin:eq:individual} immediately gives
\begin{equation}\label{geo:pin:eq:sumlinear}
 \sum_{v\in V}\sin\beta_v\le z-2.
\end{equation}
When $k=3$, sum \eqref{geo:pin:eq:apertures} over the three vertices. Each side appears twice, and every side is at most $d$, so
\[
 \sum_{v\in S}\beta_v
 =\frac\pi2-\sum_{\text{sides }e}\arcsin(t/|e|)
 \le\frac\pi2-3\arcsin(1/z).
\]
Concavity of sine on $[0,\pi/2]$ now gives
\begin{align}\label{geo:pin:eq:threebound}
 \sum_{v\in S}\sin\beta_v
 &\le3\sin\bigl(\pi/6-\arcsin(1/z)\bigr)\notag\\
 &=\frac{3}{2z}\bigl(\sqrt{z^2-1}-\sqrt3\bigr)=:f(z).
\end{align}
For $z\ge2$,
\[
 f'(z)=\frac{3}{2z^2}\left(\frac1{\sqrt{z^2-1}}+\sqrt3\right),
\]
\[
 f''(z)=-\frac3{2z(z^2-1)^{3/2}}
 -\frac3{z^3}\left(\frac1{\sqrt{z^2-1}}+\sqrt3\right)<0.
\]
Because $f(2)=0$ and $f'(2)=\sqrt3/2<1$, we have $f(z)\le z-2$. This proves \eqref{geo:pin:eq:sumlinear} also when $k=3$. Substitution into \eqref{geo:pin:eq:angularcount}, using $k\le3$, proves \eqref{geo:pin:eq:maincount}. Rearrangement gives \eqref{geo:pin:eq:maingap}.
\end{proof}

\begin{proof}[Proof of \eqref{geo:pin:eq:apex-main}]
Let $S=\{a,b,r\}$ be minimal, with altitude $t$ from $r$ to a longest side $ab$. The angles at $a,b$ are acute and the perpendicular foot from $r$ is internal, since $ab$ is a longest side. The active-height identities give
\[
 \omega_a=\omega_b=-\arcsin(t/|ab|)<0,
 \qquad \omega_r=2\theta_r-\pi.
\]
If $\omega_r<0$, the triangle has no extension. If $\omega_r=0$, \eqref{geo:pin:eq:angularcount} gives $n\le4$. Thus $\theta_r>\pi/2$. The only interval in \eqref{geo:pin:eq:angularcount} has half-aperture $\beta_r=\theta_r-\pi/2$, so
\[
 n\le4+\frac{4D}{t}\sin\beta_r
 =4+\frac{4D}{t}(-\cos\theta_r).
\]
Rearrangement proves \eqref{geo:pin:eq:apex-main}.
\end{proof}

\subsection{Isolation and incidence of minimal triangles}\label{geo:core:sec:minimal}

In this section $P$ has $n\ge5$ points and $t=w_3(P)>0$. Let $T=\{r,a,b\}\subseteq P$ be minimal, with $ab$ a longest side. The altitude from $r$ to the line through $a,b$ is $t$. The angles of $T$ at $a$ and $b$ do not exceed the angle at $r$, so they are acute, and the foot of the altitude from $r$ lies strictly inside the segment $ab$. After a rigid motion,
\begin{equation}\label{geo:core:eq:coords}
 r=(0,0),\qquad a=(-A,t),\qquad b=(B,t),\qquad A,B>0 .
\end{equation}
We use these coordinates in the next arguments.

\begin{lemma}\label{geo:core:lem:cone}
Every $q=(x,y)\in P\setminus T$ has $y\ne0$ and
\[
 \frac{t^2-A^2}{2At}\le\frac xy\le\frac{B^2-t^2}{2Bt}.
\]
Moreover $AB>t^2$, and the numbers $Ay+tx$ and $By-tx$ are nonzero and have the sign of $y$.
\end{lemma}

\begin{proof}
If $y=0$ and $x>0$, the triangle $rqa$ has doubled area $xt$ and the altitude from $r$ onto $\ell_{qa}$ equals $xt/\sqrt{(x+A)^2+t^2}<t$, which is impossible; for $x<0$ use $b$ instead of $a$. So $y\ne0$. The distances from $a$ and $b$ to the line $\ell_{rq}$ are $|Ay+tx|/|q|$ and $|By-tx|/|q|$, and both are at least $t$. Squaring and dividing by $y^2$,
\[
 A^2-t^2+2At\frac xy\ge0,\qquad B^2-t^2-2Bt\frac xy\ge0,
\]
which is the displayed interval. It is nonempty only if $t^2\le AB$. If $AB=t^2$ it reduces to one value of $x/y$, and two points of $P\setminus T$ (which exist because $n\ge5$) would be collinear with $r$. Hence $AB>t^2$. The lower bound gives $A+t\,x/y\ge(A^2+t^2)/(2A)>0$ and the upper bound gives $B-t\,x/y\ge(B^2+t^2)/(2B)>0$, so $Ay+tx=y(A+t\,x/y)$ and $By-tx=y(B-t\,x/y)$ have the sign of $y$.
\end{proof}

\begin{corollary}\label{geo:core:cor:obtuse}
The angle of $T$ at $r$ is strictly obtuse. Consequently $ab$ is the unique longest side of $T$, and the altitude from $r$ is the unique altitude of $T$ equal to $t$.
\end{corollary}

\begin{proof}
$\langle a-r,b-r\rangle=t^2-AB<0$. The other two altitudes are twice the area divided by $|r-a|$ or $|r-b|$, both shorter than $|a-b|$.
\end{proof}

We call $r$ the \emph{apex}, $ab$ the \emph{base}, and $ra$, $rb$ the \emph{legs} of $T$.

\subsubsection{Height isolation}

\begin{theorem}\label{geo:core:thm:isolation}
Every $q\in P\setminus T$ on the same side of $\ell_{ab}$ as $r$ satisfies
\[
 \dist(q,\ell_{ab})\ge t\Bigl(1+\frac{|r-a|+|r-b|}{|a-b|}\Bigr)>2t .
\]
\end{theorem}

\begin{proof}
Write $q=(x,y)$. Since $q$ lies on the side of $\ell_{ab}$ containing $r$, $y<t$, and the altitude of $abq$ from $q$ gives $|y-t|\ge t$. With $y\ne0$ this forces $y<0$. Put $\delta=-y>0$. By Lemma~\ref{geo:core:lem:cone}, $A\delta-tx=-(Ay+tx)>0$ and $B\delta+tx=-(By-tx)>0$. The distances from $q$ to $\ell_{ra}$ and $\ell_{rb}$ are $(A\delta-tx)/|r-a|$ and $(B\delta+tx)/|r-b|$, and both are at least $t$. Adding,
\[
 (A+B)\delta\ge t\bigl(|r-a|+|r-b|\bigr).
\]
Since $A+B=|a-b|$ and $\dist(q,\ell_{ab})=t+\delta$, the bound follows; it exceeds $2t$ by the triangle inequality.
\end{proof}

\paragraph{Sharpness of height isolation.}
The constant $2$ in Theorem~\ref{geo:core:thm:isolation} cannot be increased. For $L\ge100$ let
\[
 P_L=\{(0,0),\ (-L,1),\ (L,1),\ (0,-1-L^{-1}),\ (2L,6)\}.
\]
Then $w_3(P_L)=1$, the triangle with vertices $(0,0),(\pm L,1)$ is minimal with apex $(0,0)$, and $(0,-1-L^{-1})$ lies at distance $2+L^{-1}$ from its base line. To check $w_3(P_L)=1$, note first that the triangle $(0,0),(\pm L,1)$ has smallest altitude $1$. The triangles containing $(0,0)$ and $(0,-1-L^{-1})$ have doubled areas $L+1$ (third vertex $(\pm L,1)$) or $2L+2$ (third vertex $(2L,6)$), and longest sides of squared length $L^2+(2+L^{-1})^2<(L+1)^2$ or $4L^2+(7+L^{-1})^2<(2L+2)^2$, so their smallest altitudes exceed $1$. Each of the remaining six triangles has horizontal span $H\in\{2L,3L\}$ and doubled area in $\{8L,4L,4L+2,10L,11L+3,3L-1\}$, with spans $3L,2L,2L,3L,3L,2L$ respectively. In each case the doubled area is at least $4H/3$, while all vertical spans are below $8$, so the longest side is at most $\sqrt{H^2+64}<4H/3$ and the smallest altitude exceeds $1$.

\subsubsection{Adjacency at all three vertices}

Define the affine functions
\[
 \ell_1(x,y)=y-t,\qquad \ell_2(x,y)=tx+Ay,\qquad \ell_3(x,y)=-tx+By .
\]
They vanish on $\ell_{ab}$, $\ell_{ra}$ and $\ell_{rb}$ respectively, and $\ell_1(r)=-t<0$, $\ell_2(b)=\ell_3(a)=t(A+B)>0$. Since $r,a,b$ are affinely independent, the map $f\mapsto(f(r),f(a),f(b))$ is a linear isomorphism from affine functions to $\R^3$, so an affine function $f$ satisfies $f(r)<0<\min(f(a),f(b))$ exactly when $f=\lambda_1\ell_1+\lambda_2\ell_2+\lambda_3\ell_3$ with all $\lambda_i>0$.

\begin{lemma}\label{geo:core:lem:signs}
For every $q\in P\setminus T$ the numbers $\ell_1(q),\ell_2(q),\ell_3(q)$ are nonzero and have the same sign. Consequently no line through a point of $P\setminus T$ strictly separates $r$ from $\{a,b\}$, and every point of $P\setminus T$ lies on the same side of all lines that strictly separate $r$ from $\{a,b\}$: on the side of $r$ exactly when it lies on the side of $\ell_{ab}$ containing $r$.
\end{lemma}

\begin{proof}
By Lemma~\ref{geo:core:lem:cone}, $\ell_2(q)$ and $\ell_3(q)$ have the sign of $y=y(q)\ne0$. If $y<0$ then $\ell_1(q)<0$. If $y>0$, the altitude of $abq$ from $q$ gives $|y-t|\ge t$, so $y\ge2t$ and $\ell_1(q)>0$. A separating line is the zero set of $f=\sum\lambda_i\ell_i$ with $\lambda_i>0$, and $f(q)$ has the common sign of the $\ell_i(q)$, which is the sign of $\ell_1(q)$.
\end{proof}

\begin{theorem}\label{geo:core:thm:adjacent}
For each vertex $v$ of the minimal triangle $T$, the directions from $v$ to the other two vertices of $T$ are adjacent in the cyclic order, modulo $\pi$, of the directions from $v$ to the points of $P\setminus\{v\}$. Consequently every pair of points of $P$ lies in at most two minimal triangles, and $P$ has at most $n(n-1)/3$ minimal triangles.
\end{theorem}

\begin{proof}
Take $v=a$. The affine functions vanishing at $a$ form a two-dimensional space spanned by $\ell_1$ and $\ell_2$. As $(\lambda_1,\lambda_2)$ runs over the nonzero pairs with $\lambda_1,\lambda_2\ge0$, the line $\{\lambda_1\ell_1+\lambda_2\ell_2=0\}$ sweeps one of the two closed arcs of the pencil of lines through $a$ between $\ell_{ab}$ and $\ell_{ar}$. If the direction from $a$ to some $q\in P\setminus T$ lay in this arc, then $\lambda_1\ell_1(q)+\lambda_2\ell_2(q)=0$ for such a pair, which is impossible by Lemma~\ref{geo:core:lem:signs}. Hence the directions to $b$ and $r$ are adjacent at $a$. At $b$ use $\ell_1,\ell_3$, and at $r$ use $\ell_2,\ell_3$.

If $\{p,q,s\}$ is minimal, the direction of $s$ from $p$ is adjacent to the direction of $q$; there are two such directions, and each belongs to a single point because no three points are collinear. So the pair $\{p,q\}$ lies in at most two minimal triangles. If $P$ has $m_0$ minimal triangles, counting incidences between minimal triangles and their sides gives $3m_0\le2\binom n2$.
\end{proof}

\subsubsection{Hull neighbours and the roles of pairs}

\begin{lemma}\label{geo:core:lem:hull}
Let $W\subseteq P$ contain the minimal triangle $T$ with apex $r$ and base $ab$. If $r$ is a vertex of $\conv W$, then $a$ and $b$ are the two neighbours of $r$ on the boundary of $\conv W$.
\end{lemma}

\begin{proof}
Let $q=(x,y)\in W\setminus T$. If $y<0$, put $s=-y/t>0$, $\mu=(sA-x)/(A+B)$ and $\lambda=(sB+x)/(A+B)$. Then $\lambda a+\mu b=-q$, and $\mu=-(Ay+tx)/(t(A+B))>0$, $\lambda=-(By-tx)/(t(A+B))>0$ by Lemma~\ref{geo:core:lem:cone}. Thus $r=0$ is a convex combination of $q,a,b$ with positive coefficients, so $r$ is not a vertex of $\conv W$. Hence every $q\in W\setminus T$ has $y>0$, and then $q=\lambda a+\mu b$ with $\lambda=(By-tx)/(t(A+B))>0$ and $\mu=(Ay+tx)/(t(A+B))>0$. All points of $W\setminus\{r\}$ therefore lie in the closed cone spanned by the rays $ra$ and $rb$, and only $a,b$ lie on its boundary rays. The edges of $\conv W$ at $r$ are $ra$ and $rb$.
\end{proof}

\begin{proposition}\label{geo:core:prop:roles}
No pair of points of $P$ is the base of one minimal triangle and a leg of another.
\end{proposition}

\begin{proof}
Suppose $ab$ is the base of a minimal triangle with apex $c$ and a leg of another minimal triangle $T'$. Relabel $a,b$ so that $T'$ has apex $a$ and base $bd$. Then $d\notin\{a,b,c\}$, since by Corollary~\ref{geo:core:cor:obtuse} a triangle has only one apex. Let $W=\{a,b,c,d\}$. If $W$ is in convex position, Lemma~\ref{geo:core:lem:hull} applied to $c$ makes $a,b$ the neighbours of $c$, so $ab$ is a diagonal of the quadrilateral; applied to $a$ it makes $b,d$ the neighbours of $a$, so $ab$ is an edge. This is a contradiction. Otherwise one point of $W$ lies inside the triangle formed by the other three. If $c$ lies inside $abd$, its distance to $\ell_{bd}$ is smaller than that of $a$, which is $t$, so the triangle $bcd$ has an altitude below $t$. If $d$ lies inside $abc$, its distance to $\ell_{ab}$ is below $t$ in the same way. If $a$ or $b$ is the interior point, then $c$ is a vertex of $\conv W$ and Lemma~\ref{geo:core:lem:hull} makes both $a$ and $b$ vertices of $\conv W$. Each case is impossible.
\end{proof}

\subsubsection{Chains of minimal triangles}\label{geo:core:sec:chains}

For a convex polygon, the \emph{ear} at a vertex is the triangle formed by that vertex and its two neighbours. Let $\mathcal T$ be the set of minimal triangles of $P$, and join $T,T'\in\mathcal T$ if they share a leg. Each triangle has two legs, and each pair of points lies in at most two minimal triangles (Theorem~\ref{geo:core:thm:adjacent}), so this graph has maximum degree two; two distinct triangles cannot share both legs, since the two legs of a triangle determine its vertices. A shared leg contains the apex of each of the two triangles. We call the link \emph{equal-apex} if the two apices coincide and \emph{different-apex} otherwise, and we let $\mathcal G$ be the graph on $\mathcal T$ formed by the different-apex links. Its components are paths, including isolated vertices, and cycles. Let $\kappa$ be the number of path components and $\eta$ the number of cycle components. For a subgraph $\mathcal C$ of $\mathcal G$, let $V(\mathcal C)\subseteq P$ be the set of vertices of its triangles.

\begin{lemma}\label{geo:core:lem:propagate}
Let $\mathcal C$ be a connected subgraph of $\mathcal G$ and let $V(\mathcal C)\subseteq W\subseteq P$. If the apex of one triangle of $\mathcal C$ is a vertex of $\conv W$, then every point of $V(\mathcal C)$ is a vertex of $\conv W$, and every triangle of $\mathcal C$ consists of its apex and the two neighbours of the apex on the boundary of $\conv W$.
\end{lemma}

\begin{proof}
By Lemma~\ref{geo:core:lem:hull}, if the apex $r$ of $T\in\mathcal C$ is a vertex of $\conv W$, its base vertices are the two neighbours of $r$, so all three vertices of $T$ are vertices of $\conv W$. A triangle joined to $T$ shares a leg with it, and its apex is an endpoint of that leg, hence a vertex of $\conv W$. Since $\mathcal C$ is connected, the statement propagates to all its triangles.
\end{proof}

\begin{theorem}\label{geo:core:thm:chains}
Let $\mathcal C$ be a component of $\mathcal G$. The points of $V(\mathcal C)$ are in convex position, each triangle of $\mathcal C$ is the ear of the polygon $\conv V(\mathcal C)$ at its apex, and distinct triangles of $\mathcal C$ have distinct apices. If $\mathcal C$ is a path $T_1,\ldots,T_m$, the apices of $T_1,\ldots,T_m$ are consecutive vertices of this polygon. If $\mathcal C$ is a cycle, it consists of all ears of $\conv P$; consequently $\eta\le1$. Moreover $\kappa=s+u/2$, where $u$ is the number of legs contained in exactly one minimal triangle and $s$ is the number of legs shared by two minimal triangles with the same apex.
\end{theorem}

\begin{proof}
Let $\mathcal C$ be a path component with triangles $T_1,\ldots,T_m$ in order, and let $r_\iota$ be the apex of $T_\iota$. Consecutive triangles $T_\iota,T_{\iota+1}$ share a leg, which contains both apices, so the shared leg is $\{r_\iota,r_{\iota+1}\}$. For $1<\iota<m$ the two shared legs of $T_\iota$ are distinct, since no pair lies in three minimal triangles; hence $T_\iota=\{r_{\iota-1},r_\iota,r_{\iota+1}\}$. Let $r_0$ be the vertex of $T_1$ other than $r_1,r_2$, and $r_{m+1}$ the vertex of $T_m$ other than $r_{m-1},r_m$ (for $m=1$, let $r_0,r_2$ be the base vertices of $T_1$). Every point of $V(\mathcal C)$ except possibly $r_0$ and $r_{m+1}$ is an apex, and $\conv V(\mathcal C)$ has at least three vertices, so some apex is a vertex of $\conv V(\mathcal C)$. Lemma~\ref{geo:core:lem:propagate} with $W=V(\mathcal C)$ shows that all points of $V(\mathcal C)$ are vertices of $\conv V(\mathcal C)$ and that each $T_\iota$ is the ear at $r_\iota$. Two triangles with the same apex would then be the same ear, so the apices are distinct, and since the neighbours of $r_\iota$ on the polygon are $r_{\iota-1}$ and $r_{\iota+1}$, the points $r_0,\ldots,r_{m+1}$ are consecutive vertices. In a cycle component every point of $V(\mathcal C)$ is an apex and the same argument applies, with all ears present.

For a cycle component $\mathcal C$, suppose some $q\in P$ lies outside the polygon $\conv V(\mathcal C)$. Then some vertex $v$ of that polygon is adjacent to $q$ on the boundary of $\conv(V(\mathcal C)\cup\{q\})$. The ear at $v$ is minimal with apex $v$ and is contained in $W=V(\mathcal C)\cup\{q\}$, and Lemma~\ref{geo:core:lem:hull} makes its base vertices the two neighbours of $v$ on the boundary of $\conv W$; one of them is $q$, which is not a vertex of the ear. Hence $V(\mathcal C)$ is the vertex set of $\conv P$, and a second cycle would consist of the same ears, so it would be the same component.

Finally, a leg of a triangle $T$ lies in at most one other minimal triangle $T'$ by Theorem~\ref{geo:core:thm:adjacent}, and it is then a leg of $T'$ by Proposition~\ref{geo:core:prop:roles}. So the degree of $T$ in $\mathcal G$ is two minus the number of its legs that lie in no other minimal triangle or are shared through an equal-apex link. Summing these deficits over all triangles gives $u+2s$, and in a graph whose components are paths and cycles the sum of $2-\deg$ over all vertices is twice the number of path components.
\end{proof}

\subsection{Convex turning and the number of chains}\label{geo:core:sec:convex}

In this section $P$ has $n\ge3$ points and $t=w_3(P)>0$. For a triangle $arb$ we call the angles at $a$ and $b$ its \emph{base angles with respect to $r$}.

\begin{lemma}\label{geo:core:lem:baseangles}
Let $a,r,b\in P$ be distinct, and let $\alpha$ and $\beta$ be the angles of the triangle $arb$ at $a$ and at $b$. Then
\[
 \alpha\ge\arcsin\frac t{|r-a|},\qquad \beta\ge\arcsin\frac t{|r-b|}.
\]
Both inequalities are equalities if and only if the altitude from $r$ is $t$ and $\alpha,\beta<\pi/2$.
\end{lemma}

\begin{proof}
The altitude from $r$ to $ab$ is $h=|r-a|\sin\alpha=|r-b|\sin\beta$, and it is at least $t$ by the definition of $t$. Since the triangle is nondegenerate, $t<|r-a|$. If $\alpha\le\pi/2$, then $\sin\alpha\ge t/|r-a|$ gives $\alpha\ge\arcsin(t/|r-a|)$, with equality exactly when the altitude from $r$ is $t$; if $\alpha>\pi/2$, the inequality is strict because the arcsine is less than $\pi/2$. The same applies to $\beta$.
\end{proof}

\begin{theorem}\label{geo:core:thm:convex}
Let $S\subseteq P$ consist of $k\ge3$ points in convex position, let $s_1,\dots,s_k$ be the vertices of $\conv S$ in cyclic order (indices modulo $k$), let $\ell_i=|s_{i+1}-s_i|$, and let $\theta_i$ be the exterior angle of $\conv S$ at $s_i$. Then:
\begin{enumerate}[label=(\alph*)]
 \item $\theta_i\ge\arcsin(t/\ell_{i-1})+\arcsin(t/\ell_i)$ for every $i$;
 \item $\displaystyle\sum_{i=1}^k\arcsin\frac t{\ell_i}\le\pi$;
 \item $\displaystyle\sum_{i=1}^k\frac1{\ell_i}\le\frac\pi t$ and $k^2\le\dfrac{\pi\per(\conv S)}{t}\le\dfrac{\pi^2\diam S}{t}$.
\end{enumerate}
If $n\ge5$, equality holds in (a) at $s_i$ if and only if the triangle $s_{i-1}s_is_{i+1}$ is minimal with apex $s_i$; consequently equality holds in (b) if and only if all $k$ ears of $\conv S$ are minimal triangles with apices at their middle vertices. For the regular $k$-gon, $k\ge3$, taken as $S=P$, equality holds in (b).
\end{theorem}

\begin{proof}
(a) The interior angle of $\conv S$ at $s_i$ is the angle at $s_i$ of the triangle $s_{i-1}s_is_{i+1}$, so $\theta_i$ is the sum of the base angles of this triangle with respect to $s_i$. Apply Lemma~\ref{geo:core:lem:baseangles} with $r=s_i$, $a=s_{i-1}$, $b=s_{i+1}$.

(b) Sum (a) over $i$. Each $\ell_i$ occurs in the bounds for $\theta_i$ and for $\theta_{i+1}$, and $\sum_i\theta_i=2\pi$.

(c) The first inequality follows from (b) and $\arcsin x\ge x$. By the Cauchy--Schwarz inequality, $k^2\le\bigl(\sum_i\ell_i\bigr)\bigl(\sum_i\ell_i^{-1}\bigr)\le\per(\conv S)\,\pi/t$, and a planar convex set of diameter $d$ has perimeter at most $\pi d$.

For the equality statements let $n\ge5$. If $s_{i-1}s_is_{i+1}$ is minimal with apex $s_i$, then the altitude from $s_i$ is $t$ and both base angles are acute by Corollary~\ref{geo:core:cor:obtuse}, so Lemma~\ref{geo:core:lem:baseangles} gives equality. Conversely, equality in (a) forces the altitude from $s_i$ to be $t$ and both base angles to be acute; the triangle is then minimal, and by Corollary~\ref{geo:core:cor:obtuse} the side $s_{i-1}s_{i+1}$, onto which the altitude equal to $t$ falls, is its base. Equality in (b) holds if and only if it holds in (a) for every $i$. For the regular $k$-gon inscribed in a circle of radius $\rho$, every triangle of vertices has smallest altitude at least $2\rho\sin^2(\pi/k)$, with equality for consecutive vertices (every triangle angle is an integer multiple of $\pi/k$, and every side is at least $2\rho\sin(\pi/k)$). Hence $t=2\rho\sin^2(\pi/k)$, $\ell_i=2\rho\sin(\pi/k)$ and $\arcsin(t/\ell_i)=\pi/k$ for every $i$.
\end{proof}

For a regular $k$-gon, $k^2\,t/(\pi\per(\conv S))=k\sin(\pi/k)/\pi\to1$, so (c) is asymptotically sharp as well.

\begin{corollary}\label{geo:core:cor:onion}
If $P$ is the union of $K$ sets in convex position, sets with at most two points included, then
\[
 n^2\le\frac{\pi^2K^2\diam P}{w_3(P)},\qquad\text{that is,}\qquad nt/D\le\frac{\pi^2K^2}{n}.
\]
In particular this holds with $K$ the number of convex layers of $P$.
\end{corollary}

\begin{proof}
A part with $k\ge3$ points has $k\le\pi\sqrt{\diam P/w_3(P)}$ by Theorem~\ref{geo:core:thm:convex}(c). A part with at most two points also satisfies this bound: every nondegenerate triangle has minimum altitude less than each of its sides, so $\diam P>w_3(P)$, and $\pi>2$. Summing over the $K$ parts gives $n\le K\pi\sqrt{\diam P/w_3(P)}$.
\end{proof}

\begin{corollary}\label{geo:core:cor:cycleequality}
Let $n\ge5$, and suppose $\conv P$ has $k$ vertices and edge lengths $\ell_1,\dots,\ell_k$. The graph $\mathcal G$ of Section~\ref{geo:core:sec:chains} has a cycle component if and only if $\sum_{i=1}^k\arcsin(t/\ell_i)=\pi$.
\end{corollary}

\begin{proof}
By Theorem~\ref{geo:core:thm:chains}, a cycle component consists of all ears of $\conv P$, each minimal with apex at its middle vertex; by Theorem~\ref{geo:core:thm:convex} this is equivalent to equality in (b) for the vertex set of $\conv P$. Indeed, if all ears are minimal with apices at their middle vertices, consecutive ears share a leg and have different apices, so they form a cycle in $\mathcal G$.
\end{proof}

The equality case also fixes the shape of every chain of minimal triangles.

\begin{corollary}\label{geo:core:cor:chainshape}
Let $n\ge5$ and let $\mathcal C$ be a path component of $\mathcal G$ with triangles $T_1,\ldots,T_m$, and let $r_0,r_1,\dots,r_{m+1}$ be the consecutive vertices of $\conv V(\mathcal C)$ described in Theorem~\ref{geo:core:thm:chains} and its proof. Then, for $1\le\iota\le m$, the exterior angle of $\conv V(\mathcal C)$ at $r_\iota$ equals
\[
 \arcsin\frac t{|r_\iota-r_{\iota-1}|}+\arcsin\frac t{|r_{\iota+1}-r_\iota|} .
\]
Consequently the polygonal path $r_0r_1\cdots r_{m+1}$ is determined up to congruence by $t$ and its edge lengths.
\end{corollary}

\begin{proof}
$T_\iota$ is the ear of $\conv V(\mathcal C)$ at $r_\iota$ and is minimal with apex $r_\iota$; apply the equality case of Theorem~\ref{geo:core:thm:convex}(a) to $S=V(\mathcal C)$.
\end{proof}

\subsection{The excess-perimeter inequality}

\begin{theorem}\label{geo:core:thm:excess}
If $n\ge5$, then
\[
 \sum_{T\ \mathrm{minimal}}\bigl(|r_T-a_T|+|r_T-b_T|-|a_T-b_T|\bigr)\le\per(\conv P),
\]
where $r_T$ is the apex and $a_Tb_T$ the base of $T$.
\end{theorem}

For a unit normal $u_\theta$, write $s_p(\theta)=p\cdot u_\theta$ and let $L_P(\theta)$ be the projection range.  For a minimal triangle $T$ with apex $r$ and base $ab$ put
\[
 f_T(\theta)=\dist\bigl(s_r(\theta),\,[\min(s_a(\theta),s_b(\theta)),\max(s_a(\theta),s_b(\theta))]\bigr).
\]
Since $\dist(x,[y,z])=\frac12(|x-y|+|x-z|-|y-z|)$ for $y\le z$, we have
\begin{equation}\label{geo:core:eq:fT}
 \int_0^\pi f_T(\theta)\,d\theta=|r-a|+|r-b|-|a-b| .
\end{equation}
Fix $\theta$ such that the values $s_i(\theta)$ are distinct. If $f_T(\theta)>0$, let $a'\in\{a,b\}$ be the base vertex with $s_{a'}(\theta)$ nearest to $s_r(\theta)$. We say that $T$ \emph{occupies} the pair $\{r,a'\}$ at $\theta$.

\begin{lemma}\label{geo:core:lem:distinctgaps}
Fix $\theta$ such that the values $s_i(\theta)$ are distinct.
\begin{enumerate}[label=(\alph*)]
 \item If $f_T(\theta)>0$ and $T$ occupies $\{r,a'\}$, then $s_r(\theta)$ and $s_{a'}(\theta)$ are consecutive in the order of the values $s_i(\theta)$, and $f_T(\theta)=|s_r(\theta)-s_{a'}(\theta)|$.
 \item If $T\ne T'$ are minimal and $f_T(\theta),f_{T'}(\theta)>0$, then $T$ and $T'$ occupy different pairs.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Every line $\{\langle z,u_\theta\rangle=s\}$ with $s$ strictly between $s_r(\theta)$ and $s_{a'}(\theta)$ strictly separates $r$ from $\{a,b\}$, so by Lemma~\ref{geo:core:lem:signs} no point of $P\setminus T$ has its value in that interval, and neither has the other base vertex.

(b) Suppose both occupy the pair $\{x,y\}$, and let $\Lambda$ be a line $\{\langle z,u_\theta\rangle=s\}$ with $s$ strictly between $s_x(\theta)$ and $s_y(\theta)$. It strictly separates the apex of $T$ from its base, and the apex of $T'$ from its base. By Lemma~\ref{geo:core:lem:signs}, the side of $\Lambda$ containing the apex $r$ of $T$ consists of $r$ and the points of $P\setminus T$ on the side of $\ell_{ab}$ containing $r$; the analogous statement holds for $T'$. We use the coordinates \eqref{geo:core:eq:coords} of $T$.

\emph{Case 1: $T$ and $T'$ have the same apex $r$.} The second point of the occupied pair is the nearer base vertex of both triangles; call it $a$, so $T'=\{r,a,b''\}$ with $b''\ne b$. The point $b''$ is on the side of $\Lambda$ opposite to $r$, hence on the far side of $\ell_{ab}$ from $r$. By Lemma~\ref{geo:core:lem:signs} and the second part of the proof of Lemma~\ref{geo:core:lem:hull}, $b''=\lambda_0a+\mu_0b$ with $\lambda_0,\mu_0>0$ and $(\lambda_0+\mu_0)t=y(b'')\ge2t$. With $g(z)=\det(b''-a,z-a)$ one computes $g(r)=\mu_0\det(a,b)$ and $g(b)=(\lambda_0+\mu_0-1)\det(a,b)$, which have the same sign. So $b$ lies on the side of $\ell_{ab''}$ containing $r$, and therefore, by Lemma~\ref{geo:core:lem:signs} applied to $T'$, on the side of $\Lambda$ containing $r$. This contradicts the fact that $\Lambda$ separates $r$ from the base vertex $b$ of $T$.

\emph{Case 2: the apices differ.} Let $r'$ be the apex of $T'$. Then $r'$ is the nearer base vertex of $T$ and $r$ is the nearer base vertex of $T'$. By symmetry we may take $r'=a$, so $T'$ has apex $a$ and base $rb''$, with $b''\ne b$ because $T$ has only one apex. The point $b''$ lies with $r$ on one side of $\Lambda$, hence on the side of $\ell_{ab}$ containing $r$, and so $y(b'')<0$ by Lemma~\ref{geo:core:lem:signs}. Write $b''=(x'',y'')$ and $Y=-y''>0$. Minimality of $T'$ gives $\dist(a,\ell_{rb''})=t$, which is equality in the first inequality in the proof of Lemma~\ref{geo:core:lem:cone}, so $x''/y''=(t^2-A^2)/(2At)$. Then
\[
 \langle r-a,b''-a\rangle=Ax''+A^2-ty''+t^2=Y\,\frac{t^2+A^2}{2t}+A^2+t^2>0,
\]
so the angle of $T'$ at its apex $a$ is acute, contradicting Corollary~\ref{geo:core:cor:obtuse}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{geo:core:thm:excess}]
For all but finitely many $\theta$ the values $s_i(\theta)$ are distinct. For such $\theta$, Lemma~\ref{geo:core:lem:distinctgaps} shows that $\sum_Tf_T(\theta)$ is a sum of distinct gaps between consecutive values $s_i(\theta)$, so $\sum_Tf_T(\theta)\le L_P(\theta)$. Integrate over $[0,\pi)$ and use \eqref{geo:core:eq:fT} and \eqref{eq:per}.
\end{proof}

\subsection{Riesz-energy maximizers}

For $s>0$ put
\[
 I_s(P)=\sum_{\{p,q\}\subset P}|p-q|^{-s},
 \qquad
 \mathcal F_s(P)=\frac{2w_3(P)^{s+1}}{\operatorname{diam}P}\,I_s(P).
\]
Each objective is invariant under similarities, and its formula has
no cardinality factor.  For $s=1$, write $\mathcal F=\mathcal F_1$.
With $c(P)=nw_3(P)/D$, one has
\begin{equation}\label{geo:score-bounds}
 (1-1/n)c(P)^2\le\mathcal F(P)\le\pi c(P).
\end{equation}
The lower bound follows from $d_{pq}\le D$.  For the upper bound,
the incident projective directions at a point $p$ have disjoint arcs
of radii $\frac12\arcsin(t/d_{pq})$.  Thus
$t\sum_{q\ne p}d_{pq}^{-1}\le\pi$, and summing gives the result.

For every fixed $n\ge3$ and $s>0$, a positive maximum of
$\mathcal F_s$ is attained.  Indeed, normalize $p_1=0$ and $D=1$.
The domain of labelled configurations becomes compact after
coincident points are allowed.  Since every pair distance is at
least $t=w_3(P)$,
\[
 0\le\mathcal F_s(P)\le n(n-1)t.
\]
At a collision or a collinear triple, $t\to0$; extension by zero to
the degenerate configurations is therefore continuous.  A regular
polygon has positive objective, so a maximum occurs at a
configuration with no collinear triple.

\begin{theorem}[Active constraints of Riesz-energy maximizers]
\label{geo:maximizers}
Let $s>0$ and $n\ge5$, and let $P$ be a local maximum of
$\mathcal F_s$ with $\mathcal F_s(P)>0$.
\begin{enumerate}[label=(\roman*)]
 \item Every point of $P$ belongs to a minimal triangle.
 \item The hypergraph whose edges are all minimal triangles and all
       pairs at distance $D$ is connected.
 \item If $\kappa$ and $\eta$ are the numbers of path and cycle
       components of the different-apex graph $\mathcal G$ from
       Theorem~\ref{geo:core:thm:chains}, then $\eta\le1$ and
       \begin{equation}\label{geo:chain-bound}
        c(P)\le\frac{\pi^2(\kappa+\eta)^2}{n}
        \le\frac{\pi^2(\kappa+1)^2}{n}.
       \end{equation}
\end{enumerate}
\end{theorem}

The proof uses motions of the points themselves.  Translating a
component preserves every active constraint internal to it, while
its Riesz interaction with the other components is strictly
subharmonic.  A point incident only to diameter constraints can
then move inward while increasing the energy.

\begin{proof}
Suppose the hypergraph has a proper component $C$.  Translate all
points of $C$ by a common vector $z$.  Every active triangle and
diameter pair is internal to a component, so it keeps its width or
length.  The remaining constraints have positive slack and retain
it for sufficiently small $z$.  Thus $t$ and $D$ stay fixed.
The varying part of $I_s$ satisfies
\[
 \Delta_z\sum_{\substack{i\in C\\j\notin C}}
       |p_i+z-p_j|^{-s}
 =s^2\sum_{\substack{i\in C\\j\notin C}}
       |p_i+z-p_j|^{-s-2}>0.
\]
A strictly subharmonic function has no local maximum, which proves
connectivity.

If $p_i$ belongs to no minimal triangle, connectivity implies that
it has a diameter partner.  Move $p_i$ in the direction
\[
 v_i=\nabla_{p_i}I_s(P)
     =s\sum_{j\ne i}\frac{p_j-p_i}{|p_i-p_j|^{s+2}}.
\]
For each diameter partner $p_k$ and every $j\ne i$,
\[
 (p_i-p_k)\cdot(p_i-p_j)
 =\frac{D^2+d_{ij}^2-d_{jk}^2}{2}>0.
\]
Consequently $(p_i-p_k)\cdot v_i<0$.  All incident diameter
pairs strictly shorten, and $v_i\ne0$.  The minimum width stays
fixed because none of its active constraints contains $p_i$;
all other triangle constraints retain their positive slack.
The diameter cannot increase, whereas the directional derivative
of $I_s$ is $|v_i|^2>0$.  This contradicts local maximality and
proves (i).

Every point now belongs to a triangle of $\mathcal G$.
The vertex sets of its $\kappa+\eta$ components cover $P$ and
are in convex position by Theorem~\ref{geo:core:thm:chains}.
Corollary~\ref{geo:core:cor:onion} gives
\eqref{geo:chain-bound}.
\end{proof}

Thus, for every $s>0$, a local maximum with $c(P)\ge c_0>0$
has at least $\sqrt{c_0n}/\pi-1$ path components.  This restriction
uses coverage by active triangles and the turning budget of each
convex chain.  It applies in particular to both reciprocal and
critical Riesz energy.

\subsection{Changes of shape and deletion}\label{sec:affine}

We compare two operations on the same objective. Deletion loses
some of the original pair mass. A linear change of coordinates
alters every surviving distance, but preserves the order of
triangle areas on each base.

\begin{proposition}[A retained-distance identity]\label{prop:renyi}
Let $s>0$ and $t=w_3(P)>0$. Retain at least three labels and
move them to form a set $P'$ with positive minimum width.
Set $u=w_3(P')/t$, $v=\diam(P')/D$ and
$\mu_e=d_e^{-s}/I_s(P)$. On retained unordered pairs let
$r_e=d'_e/d_e$ and put
\[
 a=\sum_e\mu_e,\qquad M_2=\sum_e\mu_e r_e^2,\qquad
 p_e=\mu_e/a,\qquad q_e=(d'_e)^{-s}/I_s(P').
\]
Writing $D_\alpha(p\Vert q)=(\alpha-1)^{-1}
\log\sum_e p_e^\alpha q_e^{1-\alpha}$, we have
\[
 \frac{\mathcal F_s(P')}{\mathcal F_s(P)}
 =\frac{u^{s+1}}v\,\frac{a^{1+s/2}}{M_2^{s/2}}
    \exp D_{1+2/s}(p\Vert q).
\]
The exponential factor is at least one. It is one precisely when
all retained distances change in the same ratio.
\end{proposition}

\begin{proof}
Put $L=\sum_e\mu_e r_e^{-s}=I_s(P')/I_s(P)$. Substitution gives
$\sum_e p_e^{1+2/s}q_e^{-2/s}=M_2 L^{2/s}/a^{1+2/s}$.
The inequality and equality condition follow from strict convexity
of $x\mapsto x^{1+2/s}$ applied to $p_e/q_e$ under $q$.
\end{proof}

For the affine problem, write $b_e=p_j-p_i$ for $e=\{i,j\}$,
$i<j$, and let $J$ denote a quarter-turn. Put
\[
 a_e=\min_{\ell\notin e}|\det(b_e,p_\ell-p_i)|,
 \qquad u_e=Jb_e/a_e.
\]
In this subsection $a_e$ is a doubled area. For an invertible map
$L$ use the inverse metric $H=(L^{\mathsf T}L)^{-1}$. The line
through the transformed base has normal $L^{-\mathsf T}Jb_e$,
so the least altitude to that base is $(u_e^{\mathsf T}Hu_e)^{-1/2}$.
It follows that $w_3(LP)\ge1$ is equivalent to the finite list
$u_e^{\mathsf T}Hu_e\le1$. Set
\[
 Q_e(H)=(b_e^{\mathsf T}H^{-1}b_e)^{-1},\qquad z(H)=\min_e Q_e(H).
\]

\begin{theorem}[Optimal affine image]\label{thm:affine}
For $0<s\le2$ every noncollinear planar configuration with
$w_3(P)>0$ has a unique inverse metric maximizing $\mathcal F_s(LP)$
under the normalization $w_3(LP)=1$. The maximum is given by a
concave maximization on the width domain, after an increasing
power transformation of the objective. For $s=1,2$ it can be
computed by semidefinite programs with blocks of order at most three.
\end{theorem}

\begin{proof}
At width one the objective is $2\sqrt{z(H)}\sum_e Q_e(H)^{s/2}$.
Increasing $H$ by a scalar factor increases this expression until
a width constraint is tight. We can therefore maximize it over the
entire width domain. Let $b=s/2$ and put
$W_b(x)=(\sum_e x_e^b)^{1/b}$.
Raising half the objective to the power $2/(1+s)$ gives
\[
 z(H)^{1/(1+s)}
 W_b((Q_e(H))_e)^{s/(1+s)}.
\]
For $0<b\le1$, $W_b$ is concave and increasing on the positive
orthant. Indeed, normalize two vectors to $W_b=1$, use concavity
of $x^b$ coordinatewise, and rescale by homogeneity. Also
\[
 Q_e(H)=\min_{b_e^{\mathsf T}v=1} v^{\mathsf T}Hv
\]
is concave, as is its minimum over $e$. Concavity now follows
from that of the increasing weighted geometric mean.

The constraints for two independent $u_e$ bound $H$ on the
positive semidefinite closure. At a singular limit some $b_e$
has a nonzero projection on the kernel. The variational formula
then gives $z\to0$, while all $Q_e$ stay bounded. Thus a positive
optimum is attained in the positive definite cone.

At the midpoint of two optima, concavity and strict coordinatewise
increase in the $Q_e$ force equality in concavity of every $Q_e$.
The minimizer of the displayed variational problem must then be
the same at both endpoints. For metrics $H_0,H_1$ this means
$H_0^{-1}b_e$ and $H_1^{-1}b_e$ are parallel for every $e$.
The three distinct directions of any triangle are eigenlines
of $H_1 H_0^{-1}$. A real two-dimensional operator with three
eigenlines is scalar. The width normalization fixes this scalar.

For $s=1$ maximize $2\sum_e r_e$ subject to
\[
 H\succeq0,\quad z,r_e\ge0,\quad u_e^{\mathsf T}Hu_e\le1,\quad
 H-z b_eb_e^{\mathsf T}\succeq0,\qquad
 \begin{pmatrix}H&r_e b_e\\r_e b_e^{\mathsf T}&z\end{pmatrix}\succeq0
 \quad\text{for every }e.
\]
A positive value forces $z>0$, hence $H\succ0$ as the $b_e$
span the plane. Schur complements give $z\le Q_e(H)$ and
$r_e^2\le zQ_e(H)$, with simultaneous saturation at
$z=z(H)$ and $r_e=\sqrt{z(H)Q_e(H)}$.

For $s=2$ introduce $x_e\ge0$ and $w=\sum_e x_e$. Maximize $h$
over $h,a,z\ge0$, $H\succeq0$ subject to
\[
 u_e^{\mathsf T}Hu_e\le1,\quad
 H-x_e b_eb_e^{\mathsf T}\succeq0,\quad x_e\ge z,\qquad
 \begin{pmatrix}w&h\\ h&a\end{pmatrix}\succeq0,\quad
 \begin{pmatrix}z&a\\a&h\end{pmatrix}\succeq0.
\]
The last two constraints are feasible in $a$ precisely when
$h^3\le zw^2$: for $h>0$ take $a=h^2/w$, and for $h=0$ take
$a=0$. At a positive optimum use $x_e=Q_e(H)$ and $z=z(H)$.
The maximum of $\mathcal F_2$ in the affine class is $2h^{3/2}$.
\end{proof}

\subsection{How many width constraints determine the optimum?}

For the affine problem at most three inequalities
$u_e^{\mathsf T}Hu_e\le1$ determine the optimum in
Theorem~\ref{thm:affine}. All pair terms in the objective are kept.
Indeed the open strict superlevel above the optimal value is convex
in the three entries of $H$. Its intersection with the width
half-spaces is empty. By Helly's theorem, it and at most three
of those half-spaces already have empty intersection. Uniqueness
for the reduced problem follows from the same midpoint argument.

There is a complementary two-variable statement for moving selected
labels rather than changing the metric. Fix nonconstant real numbers
$v_i$, and let $p_i(z)=p_i+v_i z$, $z\in\R^2$. Take the initial
configuration in general position. For a triple $T$ let $D_T(z)$
be its oriented doubled area in a fixed order, and for a pair $e$
write $d_e(z)$ for its length.

\begin{proposition}[Two-row determination]\label{prop:two-rows}
Fix a width $t>0$ and a sign $\sigma_T\in\{-1,1\}$ for each triple.
The inequalities
\[
 \sigma_T D_T(z)\ge t d_e(z)\qquad(e\subset T)
\]
define a closed convex set. For each fixed continuous, coercive and strictly convex cost,
a nonempty system has the same minimizer as a subsystem of at
most two inequalities. An empty system has an empty subsystem of at
most three. If we also impose $d_e(z)\le D$ for all pairs, every
maximizer of $\sum_e d_e(z)^{-s}$, $s>0$, lies on one of the
nonconstant conics
\[
 D_T(z)^2-t^2 d_e(z)^2=0,\qquad D^2-d_e(z)^2=0,
\]
where degenerate conics are allowed.
\end{proposition}
\begin{proof}
The quadratic part of each determinant is zero because the two
displacements are parallel. Each row therefore bounds a norm by
an affine function. The three rows of one triple preclude
coincident points: otherwise all three would coincide and their
original positions would have been collinear. The Helly argument
now applies in dimension two with a strict cost sublevel.
The diameter bounds give compactness because some $v_i-v_j$
is nonzero. In a neighbourhood of the feasible set the Laplacian
of the objective is
$s^2\sum_{i<j}(v_i-v_j)^2 d_{ij}(z)^{-s-2}>0$.
At a maximum at least one nonconstant defining polynomial must
therefore vanish.
\end{proof}

\subsection{A sharp Helly number for prescribed area data}
\label{sec:fixed-area}
Centre a planar configuration, writing $x,y$ for its coordinate
columns. Its oriented area matrix is $Y=xy^{\mathsf T}-yx^{\mathsf T}$
and its Gram matrix is $X=xx^{\mathsf T}+yy^{\mathsf T}$. Thus
$X+iY\succeq0$. At fixed $Y$, the squared-altitude constraints
\[
 t^2(e_j-e_i)^{\mathsf T}X(e_j-e_i)
 \le(Y_{ij}+Y_{jk}+Y_{ki})^2
\]
are linear in $X$. The same question is useful for higher rank
skew forms. The number of rows needed depends only on the skew rank.

\begin{theorem}[Fixed skew part]\label{thm:fixed-area}
Let $Y$ be real skew-symmetric of rank $2r>0$. Consider real
symmetric $X$ subject to
\[
 X+iY\succeq0,\qquad \tr(K_jX)\le b_j,\quad 1\le j\le N,
 \qquad K_j\succeq0 .
\]
The system is feasible if every subsystem using at most
$r(r+1)+1$ of the scalar inequalities is feasible. This number is
optimal for general positive costs, even with $Y$ invertible,
$K_j\succ0$ and $b_j>0$. For oriented area data of rank two a
feasible system has a planar realization.
\end{theorem}

\begin{proof}
Let $J=\left(\begin{smallmatrix}0&I_r\\-I_r&0\end{smallmatrix}\right)$
and fix $Y=BJB^{\mathsf T}$ with $B$ of full column rank. We can
restrict to matrices
\[
 X=BTB^{\mathsf T},\qquad T=T^{\mathsf T}\succ0,\qquad TJT=J .
\]
In fact, given any feasible $X$, its kernel is in $\ker Y$ by
Hermitian positivity. On its range let $W=X^{-1/2}YX^{-1/2}$.
Then $I+iW\succeq0$. In real skew normal form the two-dimensional
blocks have singular values at most one. With
$|W|=(-W^2)^{1/2}$, the matrix
$X^{1/2}|W|X^{1/2}\preceq X$ has the form $CC^{\mathsf T}$ with
$CJC^{\mathsf T}=Y$: use the square roots of the nonzero block
singular values in $C$, with the basis ordered according to $J$.
Since $B,C$ span the range of $Y$, we have $C=BR$ with
$RJR^{\mathsf T}=J$. Take $T=RR^{\mathsf T}$. Conversely
$T^{1/2}JT^{1/2}=J$ by functional calculus, so
$T+iJ=T^{1/2}(I+iJ)T^{1/2}\succeq0$. In rank two the two columns
of $BT^{1/2}$ realize the planar data. Centring is automatic if
$Y\mathbf1=0$.

Here is a finite-dimensional proof of the row count.
Put $A_j=B^{\mathsf T}K_jB$ and $d=r(r+1)$.
The symmetric matrices $Z$ with $ZJ+JZ=0$ are precisely the blocks
$\left(\begin{smallmatrix}F&G\\G&-F\end{smallmatrix}\right)$ with
$F,G$ symmetric. This is a space of dimension $d$.
At any admissible $T$, all curves
\[
 T(u)=T^{1/2}\exp(uZ)T^{1/2}
\]
stay admissible and reach every other admissible matrix at $u=1$
as $Z$ varies. Indeed the logarithm of a positive symplectic
matrix anticommutes with $J$, since conjugation by $J$ inverts the
matrix. Each $u\mapsto\tr(A_jT(u))$ is convex by diagonalizing $Z$.

Take one witness per subsystem of at most $d+1$ rows and let $R_0$
bound their traces in the $T$ coordinates. For $\epsilon>0$
minimize
\[
 \epsilon\tr T+\max\{0,\max_j(\tr(A_jT)-b_j)\}.
\]
A minimizer exists because the eigenvalues of $T$ occur in
reciprocal pairs. At the minimum the derivatives of the active
branches, including the common trace term, have zero in their
convex hull as linear forms on the $Z$-space. Otherwise a separating
direction decreases every active branch. By Carath\'eodory's theorem
at most $d+1$ branches suffice. Their convex combination has zero
derivative at the minimum and is convex along the displayed curves.
Its value there is therefore at most its value at a witness for
these rows, hence at most $\epsilon R_0$. All selected branches
attain the original objective at the minimum. Thus the minimizing
$T$ has trace at most $R_0$ and maximum violation at most
$\epsilon R_0$. Compactness as $\epsilon\downarrow0$ proves feasibility.

For sharpness use $Y=J$. Take a basis $E_1,\ldots,E_d$ of the
anticommuting space and $E_{d+1}=-\sum_{i\le d}E_i$. For small
$\alpha>0$, $K_i=I+\alpha E_i$ are positive definite.
The constraints $\tr(K_i X)\le2r-\eta$ with $\eta>0$ cannot
all hold. Their sum contradicts $\tr X\ge2r$, which follows from
the $r$ canonical two-by-two principal blocks of $X+iJ$.
Omitting any one row leaves $d$ independent $E_i$. Choose $Z$
in the same space with $\tr(E_i Z)=-1$ on these rows.
As $\tr Z=0$, their costs at $\exp(uZ)$ are
$2r-\alpha u+O(u^2)$. A single sufficiently small $u>0$ works for
every omission with $\eta=\alpha u/2$.
\end{proof}

\section{The covariance of triangle interpolation gradients}
\label{hist:covariance-section}

Let $P=\{p_1,\ldots,p_n\}\subset\mathbb R^2$ have no collinear triple.
For an unordered triple $T=\{i,j,k\}$, put
\[
 A_T=|\det(p_j-p_i,p_k-p_i)|,
\]
which is twice its area.  Let $U_T:\mathbb R^n\to\mathbb R^2$ send
scalar data on the points to the gradient of their affine interpolant
on $T$.  Columns outside $T$ are zero.  If $X$ is the $n\times2$
coordinate matrix, then $U_T\mathbf1=0$ and $U_TX=I_2$.  Define
\begin{equation}\label{hist:covariance-definition}
 V=\sum_T A_T,\qquad Q=\sum_T A_TU_T^TU_T,\qquad
 M=\sum_T A_TU_T,\qquad B=Q-\frac{M^TM}{V}.
\end{equation}
The sums include every unordered triple.  Thus $B$ is $V$ times the
covariance, with its two output coordinates summed, of $U_T$ under
probability $A_T/V$.  In particular $B$ is positive semidefinite.
Its kernel is precisely the space of affine data: if all the
interpolating gradients agree with a vector $a$, the values
$z_i-a\cdot p_i$ are constant on every triple and hence on $P$.

\begin{theorem}\label{hist:covariance}
For $4\le m\le n-3$, set $N=n-m+1$.  Then
\begin{equation}\label{hist:covariance-finite}
 \operatorname{tr}B\ge
 \left(1-\frac3m\right)
 \frac{N(N-1)^2}{\pi}H_{\lfloor(N-2)/2\rfloor}.
\end{equation}
Consequently,
\begin{equation}\label{hist:covariance-asymptotic}
 \operatorname{tr}B\ge
 \left(\frac1\pi-o(1)\right)n^3\log n,
\end{equation}
uniformly over all configurations with no collinear triple.
The order $n^3\log n$ is optimal: the regular $n$-gon satisfies
\[
 \operatorname{tr}B=\frac2\pi n^3\log n+O(n^3).
\]
\end{theorem}

\begin{proof}[Lower bound]
Put $\pi_j=V^{-1}\sum_{T\ni j}A_T$, so that $\sum_j\pi_j=3$.
The support of each $U_T$, followed by Cauchy--Schwarz, gives
\[
 \|M_{:j}\|^2\le
 \left(\sum_{T\ni j}A_T\right)
 \left(\sum_{T\ni j}A_T\|(U_T)_{:j}\|^2\right)
 =V\pi_jQ_{jj}.
\]
It follows that $B_{jj}\ge(1-\pi_j)Q_{jj}$.  Fewer than $m$ indices
have $\pi_j>3/m$, so choose $N$ other indices $J$.  Positivity gives
\begin{equation}\label{hist:covariance-restriction}
 \operatorname{tr}B\ge\sum_{j\in J}B_{jj}
 \ge\left(1-\frac3m\right)\sum_{j\in J}Q_{jj}
 \ge\left(1-\frac3m\right)\operatorname{tr}Q(P_J).
\end{equation}
The last matrix uses only triples contained in $J$ and keeps their
original coordinates.

We prove the raw-trace inequality
\begin{equation}\label{hist:raw-trace}
 \operatorname{tr}Q(P_J)\ge
 \frac{N(N-1)^2}{\pi}H_{\lfloor(N-2)/2\rfloor}.
\end{equation}
For a triangle of side lengths $a,b,c$,
\[
 A_T\|U_T\|_F^2=\frac{a^2+b^2+c^2}{A_T}.
\]
At a vertex $r$, let $a=|p_j-p_r|$, $b=|p_k-p_r|$, and let $\theta$
be the projective angle between the two incident lines.  Then
\[
 \frac{a^2+b^2}{A_{rjk}}
 =\frac{a/b+b/a}{\sin\theta}\ge\frac2{\sin\theta}.
\]
The three vertex contributions count each squared side twice.
Consequently
\[
 \operatorname{tr}Q(P_J)\ge
 \sum_{r\in J}\sum_{\substack{j<k\\j,k\in J\setminus\{r\}}}
 \frac1{\sin\theta_{rjk}}.
\]
At a fixed root the $s=N-1$ incident lines give distinct points on
the projective circle of length $\pi$.  For
$1\le a\le\lfloor(s-1)/2\rfloor$, the $s$ forward $a$-step arcs
$\alpha_{i,a}$ sum to $a\pi$.  They represent distinct unordered
pairs, also as $a$ varies in this range.  Therefore
\[
 \sum_i\frac1{\sin\alpha_{i,a}}
 \ge\sum_i\frac1{\alpha_{i,a}}\ge\frac{s^2}{a\pi}.
\]
Sum over $a$ and over the roots to obtain \eqref{hist:raw-trace}.
Combining it with \eqref{hist:covariance-restriction} proves the
finite bound.  Taking $m=\lceil\sqrt n\rceil$ proves
\eqref{hist:covariance-asymptotic}.
\end{proof}

\begin{proof}[Sharp order]
Take $p_j=(\cos(2\pi j/n),\sin(2\pi j/n))$.  For a triangle on the
unit circle, with interior angles $\alpha,\beta,\gamma$,
\[
 \frac{a^2+b^2+c^2}{A_T}
 =2(\cot\alpha+\cot\beta+\cot\gamma).
\]
Count the positive circular gaps between consecutive vertices of a
triangle.  A gap of $d$ steps has $n-d-1$ possible third vertices.
Pairing gaps $d$ and $n-d$ gives
\begin{align*}
 \operatorname{tr}Q
 &=2n\sum_{d=1}^{n-2}(n-d-1)\cot\frac{\pi d}{n}\\
 &=2n\sum_{d=1}^{\lfloor(n-1)/2\rfloor}
       (n-2d)\cot\frac{\pi d}{n}
 =\frac2\pi n^3\log n+O(n^3).
\end{align*}
Here $\cot x-1/x$ is bounded on $(0,\pi/2]$.
The doubled area is the sum of the sines of the three circular gap
angles, so the same counting, together with
$\sum_{d=1}^{n-1}d\sin(2\pi d/n)=-(n/2)\cot(\pi/n)$, gives
\[
 V=\frac{n^2}{2}\cot\frac\pi n.
\]
Reflection and rotation symmetry imply $M_{:j}=a p_j$.
Since $M$ is the gradient of $V$ in the point coordinates, homogeneity
gives $\sum_jp_j\cdot M_{:j}=2V$ and hence $a=2V/n$.
Thus
\begin{equation}\label{hist:polygon-covariance}
 \operatorname{tr}B
 =2n\sum_{d=1}^{\lfloor(n-1)/2\rfloor}
     (n-2d)\cot\frac{\pi d}{n}
   -2n\cot\frac\pi n.
\end{equation}
The subtracted term is $O(n^2)$, proving the assertion.
\end{proof}

\subsection{Spectral tails and approximation by low-rank matrices}

The logarithm persists after removing a sublinear number of modes
because each triangle uses only three vertex labels.  A projection of
rank $R$ can have large overlap with the coordinate supports of at most
$O(R)$ labels.  On the other labels the squared norm survives the
projection, and the angular harmonic sum can be applied again.
Figure~\ref{fig:spectral-support} shows how restricting the raw column
norm recovers the triangles of an induced configuration.

\begin{lemma}[A bound from column supports]\label{spectral:support}
Let $X=[X_1\ \cdots\ X_n]$ be a real matrix whose columns are grouped
into $n$ blocks.  Suppose orthogonal projections $E_1,\ldots,E_n$,
acting on the Euclidean space containing the columns, satisfy
\[
 E_jX_j=X_j,\qquad \sum_{j=1}^nE_j\preceq sI.
\]
If $\Pi$ is an orthogonal projection of rank at most $R$ and $m$
is an integer satisfying $sR<m\le n$, there is a set $J$ of at
least $n-m+1$ labels such that
\begin{equation}\label{spectral:support-bound}
 \|(I-\Pi)X\|_F^2
 \ge\left(1-\frac{sR}{m}\right)
       \sum_{j\in J}\|X_j\|_F^2.
\end{equation}
\end{lemma}

\begin{proof}
Put $a_j=\operatorname{tr}(\Pi E_j)$.  Then
\[
 a_j\ge0,\qquad \sum_ja_j\le sR,\qquad
 \|\Pi X_j\|_F^2
 \le\|\Pi E_j\|_{\rm op}^2\|X_j\|_F^2
 \le a_j\|X_j\|_F^2.
\]
Fewer than $m$ labels have $a_j>sR/m$.  Take the other labels for
$J$ and use the orthogonal decomposition
$\|X_j\|_F^2=\|\Pi X_j\|_F^2+\|(I-\Pi)X_j\|_F^2$.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,
 every node/.style={font=\small},line cap=round,line join=round]
\path[use as bounding box] (0,.17) rectangle (15.4,-6.58);
\node[anchor=west,font=\bfseries\small] at (0,0)
 {(a) Project the triangle rows};
\node[anchor=west,font=\bfseries\small] at (7.85,0)
 {(b) Keep the induced triangles};

\node at (3.99,-.50) {vertex columns};
\node[font=\scriptsize] at (2.32,-.83) {$T$};
\foreach \j in {1,...,5}{
 \pgfmathsetmacro{\xx}{2.9+.48*(\j-1)}
 \node at (\xx,-.83) {$X_{\j}$};
}
\foreach \triple/\aa/\bb/\cc [count=\ii from 0] in
 {123/1/2/3,124/1/2/4,125/1/2/5,134/1/3/4,135/1/3/5,
  145/1/4/5,234/2/3/4,235/2/3/5,245/2/4/5,345/3/4/5}{
 \pgfmathsetmacro{\yy}{-1.19-.35*\ii}
 \node[anchor=east,font=\scriptsize] at (2.53,\yy) {$\triple$};
 \foreach \j in {1,...,5}{
  \pgfmathsetmacro{\xx}{2.9+.48*(\j-1)}
  \pgfmathtruncatemacro{\active}{(\j==\aa)||(\j==\bb)||(\j==\cc)}
  \ifnum\active=1
   \fill[teal!16] (\xx-.21,\yy-.145) rectangle (\xx+.21,\yy+.145);
   \node[teal,font=\scriptsize] at (\xx,\yy) {$*$};
  \else
   \node[black!32,font=\scriptsize] at (\xx,\yy) {$0$};
  \fi
 }
}
\draw[black!45] (2.63,-1.00)--(2.59,-1.00)--(2.59,-4.53)--(2.63,-4.53);
\draw[black!45] (5.10,-1.00)--(5.14,-1.00)--(5.14,-4.53)--(5.10,-4.53);
\node[align=center,font=\scriptsize] at (6.14,-2.68)
 {two rows\\per block\\$\sqrt{A_T}U_T$};
\draw[black!55,fill=black!3,rounded corners=1pt]
 (.06,-1.00) rectangle (1.45,-4.53);
\node at (.755,-2.50) {$I-\Pi$};
\node[align=center,font=\scriptsize] at (.755,-3.05)
 {$\operatorname{rank}\Pi$\\$=R$};
\node at (1.71,-2.75) {$\times$};
\node[align=center,font=\scriptsize] at (.755,-.62) {triangle-row\\coordinates};
\node[font=\scriptsize] at (3.53,-4.89)
 {$E_j$ selects the two rows of each triangle containing $j$.};
\node at (3.53,-5.43)
 {$\displaystyle\sum_jE_j=3I,\qquad
   \sum_j\operatorname{tr}(\Pi E_j)=3R.$};

\draw[black!17] (7.39,-.26)--(7.39,-5.77);

\node at (11.58,-.57)
 {$a_j=\operatorname{tr}(\Pi E_j),\qquad
   J=\{j:a_j\le3R/m\}$};
\node[font=\scriptsize] at (11.58,-1.03)
 {At most $m-1$ labels are discarded; $|J|\ge n-m+1$.};
\node at (11.13,-1.53) {Example: $J=\{1,2,3,4\}$};
\node[draw=gold,circle,inner sep=3pt,text=gold] (badlabel) at (14.17,-1.53) {$5$};
\draw[gold] (13.98,-1.72)--(14.36,-1.34);

\foreach \xx/\yy/\aa/\bb/\cc/\tt in
 {9.69/-2.66/1/2/3/123,13.07/-2.66/1/2/4/124,
  9.69/-4.60/1/3/4/134,13.07/-4.60/2/3/4/234}{
 \begin{scope}[shift={(\xx,\yy)}]
  \coordinate (v1) at (-.70,-.34);
  \coordinate (v2) at (.72,-.34);
  \coordinate (v3) at (.50,.44);
  \coordinate (v4) at (-.59,.50);
  \draw[black!16] (v1)--(v2)--(v3)--(v4)--cycle;
  \filldraw[fill=teal!13,draw=teal,thick]
       (v\aa)--(v\bb)--(v\cc)--cycle;
  \foreach \j in {1,...,4}{
   \pgfmathtruncatemacro{\active}{(\j==\aa)||(\j==\bb)||(\j==\cc)}
   \ifnum\active=1
    \fill[teal] (v\j) circle (1.4pt);
   \else
    \fill[black!25] (v\j) circle (1.1pt);
   \fi
  }
  \node[below left,font=\scriptsize] at (v1) {$1$};
  \node[below right,font=\scriptsize] at (v2) {$2$};
  \node[above right,font=\scriptsize] at (v3) {$3$};
  \node[above left,font=\scriptsize] at (v4) {$4$};
  \node[font=\scriptsize] at (0,-.86) {$T=\{\aa,\bb,\cc\}$};
 \end{scope}
}

\draw[black!17] (.06,-5.86)--(15.34,-5.86);
\node at (7.70,-6.32)
 {$\displaystyle
  \|(I-\Pi)X\|_F^2
  \ge\left(1-\frac{3R}{m}\right)
       \sum_{j\in J}\|X_j\|^2
  \ge\left(1-\frac{3R}{m}\right)\operatorname{tr}Q(P_J),
  \qquad 3R<m.$};
\end{tikzpicture}
\caption{The three vertex supports of each triangle are marked in teal.
Each cell in (a) is a $2\times1$ block; $\Pi$ acts on all
triangle-row coordinates. Panel (b) retains the induced triples
after omitting label $5$. The inequalities hold for general $n,R,m$.}
\label{fig:spectral-support}
\end{figure}

Write $\lambda_1(B)\ge\cdots\ge\lambda_n(B)\ge0$.  We use
\[
 L_N=\frac{N(N-1)^2}{\pi}H_{\lfloor(N-2)/2\rfloor}.
\]

\begin{theorem}[Covariance after low-rank approximation]\label{spectral:tail}
For integers $r\ge0$ and $m$ satisfying $3(r+2)<m\le n-3$,
put $N=n-m+1$.
Then
\begin{equation}\label{spectral:finite-tail}
 \sum_{j=r+1}^n\lambda_j(B)
 \ge\left(1-\frac{3(r+2)}m\right)L_N.
\end{equation}
Consequently, uniformly over configurations with no collinear triple,
\begin{equation}\label{spectral:sublinear-tail}
 r=o(n)\quad\Longrightarrow\quad
 \sum_{j=r+1}^n\lambda_j(B)
 \ge\left(\frac1\pi-o(1)\right)n^3\log n.
\end{equation}
For fixed $0<\rho<1/3$ and $3\rho<\tau<1$,
\begin{equation}\label{spectral:bulk}
 \lambda_{\lfloor\rho n\rfloor+1}(B)
 \ge\left(
 \frac{(1-3\rho/\tau)(1-\tau)^3}{\pi(1-\rho)}-o(1)
 \right)n^2\log n.
\end{equation}
\end{theorem}

\begin{proof}
Let $X$ be the matrix obtained by stacking the $2\times n$ blocks
$\sqrt{A_T}U_T$.  Let $E_j$ select both rows of
each triangle containing $j$.  Each column $X_{:j}$ is supported
there, and each triangle has three vertices, so
\begin{equation}\label{spectral:three-supports}
 E_jX_{:j}=X_{:j},\qquad \sum_jE_j=3I.
\end{equation}
Let $\Pi_0$ project onto the two-dimensional space of vectors whose
$T$-block is $\sqrt{A_T}a$ for a fixed $a\in\R^2$.  Then
\[
 Y=(I-\Pi_0)X,\qquad Y^{\mathsf T}Y=B.
\]
Take the span of $r$ leading left singular vectors of $Y$, and add
the range of $\Pi_0$.  The orthogonal projection $\Pi$ onto this
sum has rank at most $r+2$, and
\[
 \|(I-\Pi)X\|_F^2=\sum_{j=r+1}^n\lambda_j(B).
\]
Lemma~\ref{spectral:support} gives a set $J$ of $N$ labels.  In
the surviving column sum, keep only the triangles contained in $J$:
\[
 \sum_{j=r+1}^n\lambda_j(B)
 \ge\left(1-\frac{3(r+2)}m\right)
       \sum_{j\in J}Q_{jj}
 \ge\left(1-\frac{3(r+2)}m\right)
       \operatorname{tr}Q(P_J).
\]
Now use \eqref{hist:raw-trace}.  If $r=o(n)$, choose
$m=\lceil\sqrt{n(r+2)}\rceil$; the hypotheses hold for all large
$n$, and $m/n\to0$.  For \eqref{spectral:bulk}, take
$r=\lfloor\rho n\rfloor$, $m=\lfloor\tau n\rfloor$, and use
\[
 \sum_{j=r+1}^n\lambda_j(B)\le(n-r)\lambda_{r+1}(B).
\]
\end{proof}

For every fixed $0<\rho<1/3$, the theorem gives a subspace of dimension
$\lfloor\rho n\rfloor$ on which the centred triangle-gradient
energy is at least $c_\rho n^2\log n$ times the squared norm of the
vertex data.  The regular polygons in \eqref{hist:polygon-covariance}
show that the order of the spectral tail in
\eqref{spectral:sublinear-tail} is optimal.

\subsection{Total Fisher information}

There is a statistical interpretation with a quantitative consequence.
Use all $2n$ point coordinates as parameters for the probability law
$\pi_T(P)=A_T(P)/V(P)$ on triples.  In a neighbourhood with no collinear
triple, differentiation gives
\[
 \nabla_{p_j}A_T=A_T(U_T)_{:j},\qquad
 \nabla_P\log\pi_T=\operatorname{vec}(U_T-M/V).
\]
Its total Fisher information is therefore
\[
 \mathcal I(P):=\sum_T\pi_T\|\nabla_P\log\pi_T\|^2
 =\frac{\operatorname{tr}B}{V}.
\]

\begin{corollary}\label{hist:fisher}
If $D=\operatorname{diam}P$, then
\[
 \mathcal I(P)\ge
 \left(\frac{4\sqrt3}{\pi}-o(1)\right)\frac{\log n}{D^2},
\]
with an error depending only on $n$.
\end{corollary}

\begin{proof}
Every triangle of diameter at most $D$ has doubled area at most
$\sqrt3D^2/2$.  Thus
$V\le(\sqrt3/2)\binom n3D^2$, and the result follows from
Theorem~\ref{hist:covariance}.
\end{proof}

\subsection{The Fisher information matrix}

The same support argument applies to the full matrix of Fisher
information.  This controls its spectral tails as well as its trace.  Let
\[
 \mathsf F(P)=\sum_T\frac{A_T}{V}
       (\nabla_P\log\pi_T)(\nabla_P\log\pi_T)^{\mathsf T},
 \qquad \pi_T=A_T/V,
\]
with eigenvalues $\eta_1\ge\cdots\ge\eta_{2n}\ge0$.

\begin{corollary}[Fisher information in many directions]\label{spectral:fisher}
If integers $r\ge0$ and $m$ satisfy $3(r+1)<m\le n-3$ and
$N=n-m+1$, then
\begin{equation}\label{spectral:fisher-tail}
 V\sum_{j=r+1}^{2n}\eta_j
 \ge\left(1-\frac{3(r+1)}m\right)L_N.
\end{equation}
In particular, for $r=o(n)$,
\[
 \sum_{j=r+1}^{2n}\eta_j
 \ge\left(\frac{4\sqrt3}{\pi}-o(1)\right)
       \frac{\log n}{D^2}.
\]
For fixed $0<\rho<1/3$ and $3\rho<\tau<1$,
\begin{equation}\label{spectral:fisher-bulk}
 \eta_{\lfloor\rho n\rfloor+1}
 \ge\left(
 \frac{4\sqrt3(1-3\rho/\tau)(1-\tau)^3}{\pi(2-\rho)}-o(1)
 \right)\frac{\log n}{nD^2}.
\end{equation}
\end{corollary}

\begin{proof}
Form a matrix $Z$ with one row
$\sqrt{A_T}\operatorname{vec}(U_T)^{\mathsf T}$ for each triangle.
Group its $2n$ columns into the two coordinates of each vertex.
For the projection $E_j$ onto rows of triangles containing $j$,
again $E_jZ_j=Z_j$ and $\sum_jE_j=3I$.
Centre by projecting off the vector $(\sqrt{A_T})_T$.
The centred Gram matrix is $V\mathsf F(P)$, and this centring
projection has rank one.  Repeat the proof of
Theorem~\ref{spectral:tail}, now with total rank at most $r+1$.
After keeping only triangles inside the surviving label set, the
raw squared norm is $\operatorname{tr}Q(P_J)\ge L_N$.
This proves \eqref{spectral:fisher-tail}.
For the asymptotic claims use
$V\le(\sqrt3/2)\binom n3D^2$ and, for the last one,
$\sum_{j>r}\eta_j\le(2n-r)\eta_{r+1}$.
\end{proof}

\subsection{The change from squared area to area}\label{sec:frame}

There is a weight for which the interpolation gradients have
isotropic covariance on the orthogonal complement of the affine data.
It is $A_T^2$. Reducing the power of $A_T$ by one therefore amounts
to weighting an isotropic system by the reciprocal areas. The
following identities specify the change of centre as well.
For the connection with least squares under volume sampling,
see Derezi\'nski and Warmuth~\cite{DW}.

Translate the points to have centroid zero, let $X$ be their
$n\times2$ coordinate matrix, and set
\[
 S=X^{\mathsf T}X,\quad Y=[\mathbf1\ X],\quad
 U_0=S^{-1}X^{\mathsf T},\quad
 P_0=I-Y(Y^{\mathsf T}Y)^{-1}Y^{\mathsf T}.
\]
For each four-set $W$, let $c_W$ be the vector of the alternating
three-row minors of $Y_W$, extended by zero. Reversing its overall
sign has no effect on any of the formulas below.

\begin{theorem}[Two isotropic systems]\label{thm:frames}
For every planar configuration with no collinear triple,
\begin{align}
 \sum_T A_T^2&=n\det S,&
 \sum_T A_T^2 U_T&=n(\det S)U_0,\label{frames:first}\\
 \sum_T A_T^2(U_T-U_0)^{\mathsf T}(U_T-U_0)
 &= n(\tr S)P_0,&
 \sum_W c_Wc_W^{\mathsf T}&=n(\det S)P_0.\label{frames:second}
\end{align}
Writing $A_{\max}=\max_T A_T$ and $A_{\min}=\min_T A_T$ gives
\begin{equation}\label{frames:sandwich}
 \frac{n\tr S}{A_{\max}}P_0\preceq B
 \preceq\frac{n\tr S}{A_{\min}}P_0 .
\end{equation}
\end{theorem}
\begin{proof}
For data $z$ write $w=P_0z$. Since interpolation reproduces affine
functions, $(U_T-U_0)z=U_Tw$. For either gradient coordinate,
Cramer's rule multiplies that coordinate by $\det Y_T$ by replacing
the corresponding coordinate column of $Y_T$ with $w_T$.
The polarized Cauchy--Binet identity pairs the resulting minors with
the original ones to give zero, since $Y^{\mathsf T}w=0$. The sum
of squared replacement minors is the Gram determinant of the three
columns after replacement. They are mutually orthogonal, so the sum
for replacement of the first spatial coordinate is
$nS_{22}|w|^2$, and for the second it is $nS_{11}|w|^2$.
The original squared minors sum to $\det(Y^{\mathsf T}Y)=n\det S$.
This proves the three identities on triples. The four-row minors
of $[Y\ z]$ are $\pm c_W^{\mathsf T}z$. Their squares sum to
$n(\det S)|w|^2$ by the same argument.

Finally $z^{\mathsf T}Bz=\min_a\sum_T A_T|U_Tz-a|^2$.
For each $a\in\R^2$, compare the sum to its squared-area analogue
using $A_{\min},A_{\max}$, then minimize both sides. The squared-area
minimizer is $U_0z$ by \eqref{frames:first}.
\end{proof}

\subsection{Four-point circuits and deletion}\label{sec:circuits}
Two interpolants on triangles sharing an edge agree along that edge.
Their gradient difference is perpendicular to it and depends on just
one linear combination of the four data values. This gives a positive
four-point comparison for the whole covariance.

For an unordered pair $e$ put $W_e=\sum_{T\supset e} A_T$ and write
$A_{ej}=A_{e\cup\{j\}}$. Define
\[
 D_{\rm ex}=\sum_e\sum_{\substack{j<k\\j,k\notin e}}
   \frac{d_e^2}{W_e A_{ej}A_{ek}}\,
   c_{e\cup\{j,k\}}c_{e\cup\{j,k\}}^{\mathsf T}.
\]

\begin{theorem}[Exchange and deletion]\label{thm:exchange}
For $n\ge4$,
\begin{equation}\label{exchange:compare}
 B\preceq D_{\rm ex}\preceq3B .
\end{equation}
For each label $i$ put $V_i=\sum_{T\ni i}A_T$ and
$C_i=\sum_{T\ni i}A_T(U_T-M/V)$. Extend deleted covariances by zero
in the missing coordinate. Then
\begin{equation}\label{exchange:delete}
 (n-6)B\preceq\sum_i B(P\setminus\{p_i\})
 =(n-3)B-\sum_i\frac{C_i^{\mathsf T}C_i}{V-V_i}
 \preceq(n-3)B .
\end{equation}
\end{theorem}

The first inequality in \eqref{exchange:compare} is the variance
bound for the walk that replaces one point of a triangle. It also
follows from the degree-three walk theorem of Anari, Liu, Oveis
Gharan and Vinzant~\cite{ALOV}, since the generating polynomial is
the volume of the zonotope with generators $x_i(1,p_i)$
\cite{BH}. We give the direct argument.

\begin{proof}
Choose an unordered triangle with probability $A_T/V$ and order
its vertices $i,j,k$ uniformly at random. Given $i$, the matrix
of weights for $(j,k)$ has entries $A_{ijk}$, zero on the diagonal.
It has at most one positive eigenvalue. Indeed, take coordinates
centred at $p_i$, with nonzero first coordinates $x_j$ for the
remaining points, and write $u_j=y_j/x_j$. Then
$A_{ijk}=|x_jx_k|\,|u_j-u_k|$. On $\sum_j b_j=0$ we have
\[
 \sum_{j,k}b_jb_k|u_j-u_k|
 =-2\int_{\R}\left(\sum_{u_j<t}b_j\right)^2dt\le0.
\]
Diagonal scaling preserves the inertia. The constant vector has
positive quadratic form. The form is thus nonpositive on its
orthogonal complement for this bilinear form. Subtracting the
conditional mean proves, for every real function $h$,
\begin{equation}\label{exchange:link}
 \E[h(j)h(k)\mid i]\le \E[h(j)\mid i]^2 .
\end{equation}

On functions of one vertex let $Kh(i)=\E[h(j)\mid i]$. It is
selfadjoint for the vertex marginal. By \eqref{exchange:link} and
exchangeability, $\langle h,Kh\rangle\le\|Kh\|_2^2$.
Thus every eigenvalue $\lambda$ satisfies $\lambda\le\lambda^2$.
This Markov operator is a contraction, and all off-diagonal
transitions are positive. Its only positive eigenvalue is $1$,
with the constants as eigenspace.

Let $f(T)$ be centred, $g(i,j)=\E[f\mid i,j]$ and
$h(i)=\E[f\mid i]$. We have
\[
 \|h\|_2^2=\E\left[g(i,j)\frac{h(i)+h(j)}2\right],\qquad
 \E\left(\frac{h(i)+h(j)}2\right)^2\le\frac12\|h\|_2^2 .
\]
It follows that $\|h\|_2^2\le\|g\|_2^2/2$.
Applying \eqref{exchange:link} at $i$ to $g(i,\cdot)$ gives
$\E[g(i,j)g(i,k)]\le\|h\|_2^2$. Hence the average $\bar g$ of
$g$ on the three edges satisfies
$\|\bar g\|_2^2\le2\|g\|_2^2/3$. As
$\|g\|_2^2=\E[f\bar g]$, we obtain
$\|g\|_2^2\le2\|f\|_2^2/3$.

Apply this to each coordinate of $f(T)=(U_T-M/V)z$. Thus between
one third and all of the variance remains after conditioning on a
uniformly chosen edge. The edge law is $W_e/(3V)$. Expanding the
conditional variance in pairwise differences and multiplying by
$3V$ gives $z^{\mathsf T}D_{\rm ex}z$, since
\[
 |(U_{ej}-U_{ek})z|^2
 =\frac{d_e^2(c_{e\cup\{j,k\}}^{\mathsf T}z)^2}{A_{ej}^2A_{ek}^2}.
\]
For the last identity subtract the affine interpolant on $ej$.
Only the datum at $k$ remains, of magnitude $|c^{\mathsf T}z|/A_{ej}$,
where $c=c_{e\cup\{j,k\}}$. Divide by the altitude $A_{ek}/d_e$.

For deletion, now let $i$ be a fixed label and retain the old centre $M/V$. Each triple
survives $n-3$ deletions, and recentering after deleting $i$
subtracts $|C_i z|^2/(V-V_i)$. This gives the identity.
With $\pi_i=V_i/V$, apply Cauchy--Schwarz to
$C_i z=V\E[(\one_{\{i\in T\}}-\pi_i)f(T)]$ and obtain
$|C_i z|^2\le V\pi_i(1-\pi_i)z^{\mathsf T}Bz$.
Summing and using $\sum_i\pi_i=3$ gives the lower bound.
\end{proof}

\begin{corollary}\label{cor:many-deletions}
For a uniformly chosen $m$-point subset $S$ of $P$, $6\le m\le n$,
\[
 \frac{\binom m6}{\binom n6}B(P)\preceq \E B(S)
 \preceq\frac{\binom m3}{\binom n3}B(P).
\]
\end{corollary}
\begin{proof}
Delete one uniformly chosen label at a time and apply
\eqref{exchange:delete} conditionally at each step. The products
of the two one-step factors telescope.
\end{proof}

\section{Projective stresses and the geometry of six points}
\label{sec:stress}

Assume $n\ge4$ and $t=w_3(P)>0$. At a root $r$, the positive
areas $A_{rij}$ involve all pairs of the other labels. Their matrix
has an inverse supported on consecutive directions. A change of sign
at the closing edge produces a positive semidefinite stress. We first
construct it, then show that the stresses at different roots detect
whether a convex hexagon lies on a conic.

\subsection{Inverse areas and the Hessian of the angular gaps}
Choose axes with $a_j=x_j-x_r\ne0$ for $j\ne r$.
In this subsection order those $m=n-1$ labels by their slopes
$s_j=(y_j-y_r)/a_j$. Write $g_j=s_{j+1}-s_j>0$ and
$L=s_m-s_1$. Put $D_a=\operatorname{diag}(a_j)$ and
let $L_g$ be the path Laplacian with form
$\sum_{j<m}(f_{j+1}-f_j)^2/g_j$.

\begin{theorem}[Two forms on the projective cycle]\label{thm:twoforms}
Let $A_r=(A_{rij})_{i,j\ne r}$ with zero diagonal. Its inertia is
$(1,m-1,0)$ in the order positive, negative, zero. Its inverse
has off-diagonal entries $1/(2A_{rij})$ on the cyclic neighbour
pairs and zero elsewhere, and
\[
 \det A_r=(-1)^{m-1}2^{m-2}\prod_{j=1}^m A_{r,j,j+1}
\]
with cyclic indexing. Let $R_r z=(z_j-z_r)_{j\ne r}$, and define
\[
 B_r=D_a^{-1}\left(L_g-\frac{(e_m-e_1)(e_m-e_1)^{\mathsf T}}{L}\right)D_a^{-1},
 \qquad \Sigma_r=R_r^{\mathsf T}B_rR_r .
\]
The forms $-2A_r^{-1}$ and $B_r$ have identical proper principal
minors. The latter has inertia $(m-2,0,2)$. On the chamber of the
given slope order, with fixed abscissae,
\[
 \Sigma_r=\nabla_y^2\left(\sum_{j<m}g_j\log g_j-L\log L\right),
 \qquad \ker\Sigma_r=\operatorname{span}(\mathbf1,x,y).
\]
\end{theorem}
\begin{proof}
We have $A_r=|D_a|D_s|D_a|$ with $(D_s)_{ij}=|s_i-s_j|$.
The distance matrix of a path has a simple inverse. We include
the calculation, for which see also the tree-distance discussion
in~\cite[Appendix A]{Baker}. Direct multiplication gives
\[
 -2D_s^{-1}=L_g-(e_1+e_m)(e_1+e_m)^{\mathsf T}/L.
\]
Indeed the interior second differences of a distance column
vanish except at its corner, and its two endpoint values sum to $L$.
Subtract successive rows and columns in decreasing index order.
The trailing block is diagonal with entries $-2g_j$, the border
entries are $g_j$, and the top left entry is zero. Its Schur
complement is $L/2$, giving the determinant formula after scaling.
On vectors $u$ of sum zero, the quadratic form of $D_s$ is
$-2\sum_{j<m}g_j(\sum_{i\le j}u_i)^2$.
This proves the inertia assertion.

For $f=D_a^{-1}R_rz$ the Hessian in the statement has form
\begin{equation}\label{eq:root-form}
 z^{\mathsf T}\Sigma_r z=
 \sum_{j<m}\frac{(f_{j+1}-f_j)^2}{g_j}
     -\frac{(f_m-f_1)^2}{L}.
\end{equation}
This is nonnegative by Cauchy--Schwarz, with equality precisely for
$f_j=\alpha+\beta s_j$. This also gives the stated inertia of $B_r$.
After diagonal sign conjugation, its only difference from
$-2A_r^{-1}$ is the sign of the closing off-diagonal pair.
Every proper induced subgraph of the cycle is a forest. On a forest,
successive sign choices along edges remove the discrepancy.
Thus the corresponding proper principal matrices are orthogonally
similar.
\end{proof}

\subsection{Polar triangles, deletion and rigidity}

Recall the four-point circuit $c_W$ of Section~\ref{sec:frame}.
The following formula works for every triangulation of the abstract
polygon whose vertices are the nonroot labels in projective order.
That polygon is specified by the order of the lines through $p_r$.

\begin{theorem}[Positive circuit expansion]\label{thm:polar}
For every such triangulation $\mathcal T$,
\begin{equation}\label{eq:wheel-circuits}
 \Sigma_r=\sum_{\{i,j,k\}\in\mathcal T}
    \frac{c_{\{r,i,j,k\}}c_{\{r,i,j,k\}}^{\mathsf T}}
         {A_{rij}A_{rjk}A_{rki}}.
\end{equation}
In the root diagonal each term equals twice the area of the triangle
of lines $(p_j-p_r)\cdot u=1$ for the three indicated nonroot
labels. The sum is independent of the triangulation.
For any nonroot label $j$,
\[
 \Sigma_r(P)-\operatorname{ext}\Sigma_r(P\setminus\{p_j\})
       =\frac{(\Sigma_r)_{:j}(\Sigma_r)_{j:}}{(\Sigma_r)_{jj}},
\]
where extension inserts a zero row and column and the stress on
three points is zero.
\end{theorem}
\begin{proof}
Splitting a chord from $s_i$ to $s_k$ at $s_j$, $i<j<k$,
changes the Dirichlet sum by
\[
 \frac{(f_j-f_i)^2}{s_j-s_i}+
 \frac{(f_k-f_j)^2}{s_k-s_j}-
 \frac{(f_k-f_i)^2}{s_k-s_i}
 =
 \frac{\det\begin{pmatrix}1&s_i&f_i\\1&s_j&f_j\\1&s_k&f_k\end{pmatrix}^{\!2}}
 {(s_j-s_i)(s_k-s_j)(s_k-s_i)} .
\]
Multiplying the three determinant rows by $a_i,a_j,a_k$ gives
the affine determinant with the root row subtracted.
Its square is $(c_{\{r,i,j,k\}}^{\mathsf T}z)^2$.
The denominator acquires exactly the same factor in passing to
the three areas. Starting from the edge $1m$, split recursively
using the triangle incident to each new chord. All internal terms
cancel, leaving \eqref{eq:root-form}. This proves
\eqref{eq:wheel-circuits}, including its invariance under the choice
of axes. At $z=-e_r$, $f_j=1/a_j$. The lines $u_1+s_j u_2=f_j$
intersect in pairs at second coordinates $(f_j-f_i)/(s_j-s_i)$.
Taking the determinant of the two edge vectors gives exactly the
displayed quotient as doubled area.

Choose a triangulation with $j$ an ear. Only that ear contains $j$.
Its rank-one term has nonzero $jj$ entry, and the other terms give
the smaller stress. Reading its $j$th column gives the formula.
\end{proof}

Let $H_r=\sum_{j\ne r}(\Sigma_r)_{jj}$. If $\alpha,\beta$ are
the angular gaps next to $j$, direct substitution of the slope
differences gives
\[
 (\Sigma_r)_{jj}=\frac{\cot\alpha+\cot\beta}{d_{rj}^2}.
\]
For example, use
$\cot(\arctan v-\arctan u)=(1+uv)/(v-u)$ on the two gaps.
The closing gap subtracts $1/L$ in slope coordinates.
A gap $\gamma$ between labels $i,j$ contributes
$\cot\gamma(d_{ri}^{-2}+d_{rj}^{-2})$ to $H_r$.
For $\gamma\le\pi/2$ this is at most $2\gamma/t^2$ by the two
altitudes, and otherwise it is nonpositive. As each circuit has
coordinate sum zero, its squared root coefficient is at most three
times the sum of the three other squares. Hence
\begin{equation}\label{eq:stress-trace}
 H_r=-2\tr A_r^{-1}\le 2\pi/t^2,\qquad
 H_r\le\tr\Sigma_r\le4H_r .
\end{equation}

\begin{corollary}[A universally rigid wheel at each root]\label{cor:rigid}
The $n-1$ distances from any prescribed root and the $n-1$ distances
between its cyclic projective neighbours determine the labelled
configuration up to congruence in every Euclidean dimension.
\end{corollary}
\begin{proof}
The stress has zero row sums and its only off-diagonal entries are
on these pairs. For any realization $q_i$ the energy
$\sum_{i,j}(\Sigma_r)_{ij}q_i\cdot q_j$ is therefore a linear combination
of their squared distances. It is zero for the original points.
Positive semidefiniteness forces each new coordinate into the affine
kernel. Thus $q_i=Ap_i+b$. The quadratic form $A^{\mathsf T}A-I$
vanishes on three distinct spoke directions, so it vanishes identically.
\end{proof}

For related constructions of universally rigid frameworks with this
edge count see Kelly and Micheletti~\cite{KM}. Here the inverse-area
formula gives the stress even when the prescribed root is interior.

\subsection{A signed reciprocal-area identity}\label{sec:area-sign}

The same projective gaps that give the logarithm in
\eqref{hist:raw-trace} give
\begin{equation}\label{eq:recip-area}
 \sum_T A_T^{-1}\ge
 \frac{n(n-1)^2}{3\pi D^2} H_{\lfloor(n-2)/2\rfloor}.
\end{equation}
Indeed, at a root each pair with projective separation $\theta$
contributes at least $1/(D^2\sin\theta)$. The forward-arc sum
counts each triangle at most three times. In contrast the estimate
$\sum_r H_r\le2\pi n/t^2$ in \eqref{eq:stress-trace} uses just
consecutive directions. The following identity specifies which
reciprocal areas occur when the diagonal terms are collected.

For any affine function with values $w_i$ on $P$, put
\[
 H(w)=\sum_r\sum_{j\ne r}(\Sigma_r)_{jj}w_r w_j^2,\qquad
 L(w)=\sum_r(\Sigma_r)_{rr}w_r^3.
\]
\begin{proposition}\label{prop:cubic}
There are coefficients $\sigma_T\in\{-3,-1,0,1\}$ depending only on
the order type for which
\[
 H(w)-L(w)=2\sum_{T=\{i,j,k\}}\sigma_T\frac{w_iw_jw_k}{A_T}.
\]
For each point outside the list of three vertices take its barycentric
coordinates relative to $T$ and record at each vertex whether the
other two coordinates have the same sign. There are four patterns,
$111$ and the three unit vectors. If only $111$ occurs then
$\sigma_T=-3$. If $111$ and exactly one unit vector occur then
$\sigma_T=-1$. If $111$ is absent and at most two unit vectors occur
then $\sigma_T=1$. In all other cases $\sigma_T=0$.
\end{proposition}
\begin{proof}
Use $\Sigma_rw=0$ to eliminate the spokes in
$w^{\mathsf T}\Sigma_rw=0$, multiply by $w_r$, and sum.
This gives $\sigma_T=-A_T\sum_{r\in T}(\Sigma_r)_{jk}$ where
$\{j,k\}=T\setminus\{r\}$. At $r$ the line to another point is
inside the projective interval of positive combinations of the rays
to $j,k$ exactly when its two corresponding barycentric coefficients
have the same sign. Thus $j,k$ are neighbours precisely when that
column of bits is constant. In the slope chart of
\eqref{eq:root-form}, a gap between consecutive finite slopes has
entry $-1/(a_ja_k|s_j-s_k|)$, and the closing gap has the opposite
sign. An empty positive-combination interval therefore contributes
$+1$ to $\sigma_T$, and an empty complementary interval contributes
$-1$. Counting the constant columns gives the four cases.
\end{proof}

For a convex polygon $\sigma_T=1$ precisely for triangles containing
a boundary edge, and otherwise it vanishes. In fact, each open
boundary arc between successive vertices of $T$ gives a different
unit vector, as is seen by taking signs of the three oriented areas.
Thus even in convex position the cubic omits all triples with three
nonempty intervening arcs.

\subsection{A conic detected by six stresses}\label{sec:conic}

Under an invertible projective change of chart
$G(1,p_i)^{\mathsf T}=w_i(1,p_i')^{\mathsf T}$, $w_i\ne0$,
write $D_w=\operatorname{diag}(w_i)$. Then
\begin{equation}\label{eq:stress-projective}
 \Sigma_r(P')=\frac{|w_r|}{|\det G|}D_w\Sigma_r(P)D_w.
\end{equation}
Indeed, the projective order at the root is preserved up to reversal.
Each unsigned area is multiplied by
$|\det G|/|w_iw_jw_k|$. On a four-set $W$ the circuit changes by
$\det(G)D_w/\prod_{i\in W}w_i$, up to an overall sign.
Substitute in \eqref{eq:wheel-circuits}. In particular a linear
dependence of the stresses is independent of the chart.

\begin{theorem}[The six-point criterion]\label{thm:conic}
For a strictly convex hexagon the six root stresses are linearly
dependent if and only if the vertices lie on a conic. Their span
then has dimension five. For every strictly convex configuration
of $n\ge7$ vertices the $n$ root stresses are linearly independent.
\end{theorem}

\begin{proof}
First let $n=6$ and take cyclic order $0,\ldots,5$.
Map the first four vertices to the square
$(0,0),(1,0),(1,1),(0,1)$ in that order. This can be done with
positive denominators: the relation obtained by crossing the two
diagonals permits positive scalings to the square frame.
The other two vertices are on the interior sides of edges $01$
and $23$, so their transformed homogeneous coordinates satisfy
$y>0$ and $w-y>0$, hence $w>0$. Write the remaining points as
$(a,b),(c,d)$ in this chart. Positivity of oriented areas in
cyclic order gives $a,c<0$ and $0<d<b<1$. Indeed,
$ad-bc>0$ and $ad-bc-a+c>0$ give
$(1-b)/(1-d)<a/c<b/d$. Put
\[
 \begin{gathered}
 A=a+b-1,\quad B=ad-bc,\quad U=B+b-d,\quad V=U-a+c,\quad Z=B-a+c,\\
 C=a(a-1)d(d-1)-b(b-1)c(c-1).
 \end{gathered}
\]
Here $B,U,V,Z$ are respectively the doubled areas on
$045,145,245,345$. The determinant of the six rows
$(1,x_i,y_i,x_i^2,x_iy_i,y_i^2)$ is $C$.

We give the elimination for a relation $\sum_i l_i\Sigma_i=0$.
At a vertex of a convex polygon the projective order of
the remaining vertices is their boundary order, up to orientation.
A rim edge is therefore either a boundary edge or a pair at cyclic
distance two. The opposite entries $03,14,25$ receive only the
two spoke terms each. They give
\[
 l_3=\frac{c(b-1)}{ad}l_0,\qquad
 l_4=-\frac{b(a-1)Z}{AU}l_1,\qquad
 l_5=\frac{(c-1)(d-1)B}{(c-d)V}l_2 .
\]
For clarity, all entries can be obtained by taking at each root
$r$ the fan from $r+1$ in \eqref{eq:wheel-circuits}.
The three pairs of spoke entries are
\[
 \left(\frac{b-1}{a},-\frac d c\right),\quad
 \left(-\frac Z{AU},-\frac1{b(a-1)}\right),\quad
 \left(-\frac B{(c-d)V},\frac1{(c-1)(d-1)}\right).
\]
Substitution in entries $02,13$ gives the two rows below on
$(l_0,l_1,l_2)$, after multiplication by $c-d$ and $adA$:
\[
 \begin{pmatrix}c-d&c-d&-d\\
 c(b-1)A&ad(b-1)&adA\end{pmatrix}.
\]
The minor on the first two columns is $-(b-1)(c-d)(cA-ad)\ne0$.
Thus every possible relation is proportional to
\begin{equation}\label{eq:hex-lambda}
 \lambda=\left(-ad,\ dA,\ (b-1)(c-d),\ -c(b-1),\
       -\frac{bd(a-1)Z}{U},\
        \frac{(b-1)(c-1)(d-1)B}{V}\right).
\end{equation}
Write $R=\sum_r\lambda_r\Sigma_r$. The same fan formula gives
\begin{equation}\label{eq:hex-principal}
 R_{\{0,1,2\},\{0,1,2\}}=
 -\frac{(b-d)C}{UV}
 \begin{pmatrix}
 (1-c)U/(dB)&-(1-c)/d&0\\
 -(1-c)/d&(d-c)/d&-1\\
 0&-1&(a+b-1)/(b-1)
 \end{pmatrix}.
\end{equation}
In particular $R_{12}=(b-d)C/(UV)$.
Every stress annihilates the affine data, and any data vector
can be made zero at $3,4,5$ by subtracting an affine function.
Thus this principal block determines the whole form.
The equivalence and the dimension in the conic case follow.

Now let $n\ge7$ and take two vertices $r,j$ at cyclic distance at
least three. Their pair lies on no other root's rim, since deleting
one vertex from the boundary cycle can only join vertices at distance
two. The spoke entry is
\[
 (\Sigma_r)_{rj}=
 \frac{A_{j-1,j,j+1}}{A_{r,j-1,j}A_{r,j,j+1}}>0 .
\]
This follows by taking the ear at $j$ in \eqref{eq:wheel-circuits}.
The same holds with the labels reversed. Coefficients of a
relation therefore have opposite signs or both vanish across
each such pair. The graph of these pairs is connected and contains
an odd cycle. For $n=7$ the step three gives a seven-cycle.
For $n=8$ it connects all vertices, and $0,3,6,2,5,0$ is an odd
cycle. For $n\ge9$ steps three and four connect all vertices,
and $0,3,6$ form a triangle. All coefficients vanish.
\end{proof}

The difference of the two alternating sums has a definite sign away from the conic (Figure~\ref{fig:conic}). Let
$c_1,c_2,c_3$ be the circuit vectors of the ordered sets
$0145,1245,2345$ and put
\[
 K=\frac{1-c}{dBU}c_1c_1^{\mathsf T}+
   \frac1{UV}c_2c_2^{\mathsf T}+
   \frac{1-a}{(1-b)VZ}c_3c_3^{\mathsf T}.
\]
Their first three coordinates are, up to sign,
$(U,-B,0),(0,V,-U),(0,0,Z)$. Expanding this principal block and
using \eqref{eq:hex-principal} gives
\[
 \boxed{\displaystyle
 \sum_{r=0}^5\lambda_r\Sigma_r=-\frac{(b-d)C}{UV}K.}
\]
All three weights in $K$ are positive. Its kernel consists of
affine data. The signs of $\lambda$ alternate, so the two positive
sums of three stresses are strictly ordered on the affine quotient
unless $C=0$. The sign of $C$ is intrinsic for the given labelling:
a chart change multiplies the determinant by
$(\det G)^4/\prod_i w_i^2$. The zero set also has Pascal's
description. Intersect lines $01,34$, then $12,45$, then $23,50$.
The determinant of the three homogeneous intersections, formed by
cross products, is $-C$ when both points on each line are taken in the order shown.
See also Caminata and Schaffler~\cite{CS}.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small, x=1cm,y=1cm]
\foreach \shift/\alphaX/\avalue/\signC/\relR in {
  0/-.375/{-3/8}/{C<0}/{R\succ0},
  5/-.25/{-1/4}/{C=0}/{R=0},
  10/-.125/{-1/8}/{C>0}/{R\prec0}}{
 \begin{scope}[xshift=\shift cm]
 \node[font=\small\bfseries] at (0,2.4) {$a=\avalue$};
 \begin{scope}[scale=2.48,xshift=-.5cm,yshift=-.5cm]
  \path (0,0) coordinate(a) (1,0) coordinate(b) (1,1) coordinate(c)
    (0,1) coordinate(d) (\alphaX,.75) coordinate(e) (-.25,.25) coordinate(f);
  \fill[teal!5] (a)--(b)--(c)--(d)--(e)--(f)--cycle;
  \draw[black!48,densely dashed,thick] (.5,.5) ellipse [x radius=.81649658,y radius=.63245553];
  \draw[thick,black!75] (a)--(b)--(c)--(d)--(e)--(f)--cycle;
  \draw[gold,very thick] (-.375,.75)--(-.125,.75);
  \foreach \p/\lab/\position in {a/0/below left,b/1/below right,c/2/above right,d/3/above left,f/5/left}{
    \fill[teal] (\p) circle[radius=1.1pt] node[\position,inner sep=3.5pt,black] {$\lab$};}
  \draw[gold,fill=white,very thick] (e) circle[radius=1.55pt] node[above left,inner sep=4pt,black] {$4$};
 \end{scope}
 \node at (0,-2.02) {$\signC,\qquad\relR$};
 \end{scope}
}
\end{tikzpicture}
\caption{Five fixed points and a moving sixth. The four vertices of
the unit square are labelled $0,1,2,3$. Fix $p_5=(-1/4,1/4)$ and
move $p_4=(a,3/4)$ along the marked segment. The dashed conic is
$x(x-1)+(5/3)y(y-1)=0$ and $C=-(3/16)(a+1/4)(a-5/4)$.
The signs of $R$ refer to the quotient by affine data.
Throughout the motion all six vertices stay in strictly convex position.}
\label{fig:conic}
\end{figure}

\subsection{Covariance of the gradients on adjacent triangles}
\label{sec:angular-cov}

In Section~\ref{hist:covariance-section} we sampled every triple
with its area as weight. Now choose a root and a projective direction.
The direction lies between successive rays at that root and selects
their triangle. We compare the resulting covariance to the sum of
the wheel stresses.

Write $e(\theta)=(\cos\theta,\sin\theta)$ and
$p_j-p_r=\epsilon_j d_{rj}e(\theta_j)$ on a fixed projective
half-circle. For scalar data $z$ set
\[
 f_r(\theta_j)=\epsilon_j(z_j-z_r)/d_{rj},\qquad
 f_r(\theta+\pi)=-f_r(\theta).
\]
Interpolate on each gap by the unique solution of $f''+f=0$ with
the prescribed endpoints. Define
\[
 v_r(\theta)=e(\theta)f_r(\theta)+e'(\theta)f_r'(\theta),
 \qquad u_r=\frac1\pi\int_0^\pi v_r,\quad
 \bar u=\frac1n\sum_r u_r.
\]
Differentiation makes $v_r$ constant on each gap. Its scalar
products with the two bounding displacement vectors are the
prescribed differences of the data. Thus $v_r$ is precisely the
interpolating gradient there.

\begin{theorem}[Angular covariance]\label{thm:angular-covariance}
Let $\Sigma_*=\sum_r\Sigma_r$, $c=nt/D$, and define
$z^{\mathsf T}B_{\rm ang}z=\sum_r\int_0^\pi|v_r-\bar u|^2d\theta$.
Then
\[
 \Sigma_*\preceq B_{\rm ang}\preceq
 \left(\frac54+\frac{24}{c^2}\right)\Sigma_* .
\]
At one root, using its own mean, the comparison is
\[
 \frac45\int_0^\pi|v_r-u_r|^2d\theta
 \le z^{\mathsf T}\Sigma_rz
 \le \int_0^\pi|v_r-u_r|^2d\theta .
\]
The coefficient $4/5$ is optimal on the full space of antiperiodic
$H^1$ functions.
\end{theorem}

\begin{proof}
On a gap of length $\gamma$ with values $a,b$, integration by parts
gives $\int(f'^2-f^2)=\cot\gamma(a^2+b^2)-2ab/\sin\gamma$.
The closing value is the negative of the first. In the slope chart
$(-\pi/2,\pi/2)$ the off-diagonal terms are therefore
$-1/(a_i a_{i+1}g_i)$ and $1/(a_1 a_m L)$ on the closing edge
in the nonroot block. The cotangent identity above gives its
diagonal. Consequently
\[
 E_r:=z^{\mathsf T}\Sigma_r z=\int_0^\pi(f_r'^2-f_r^2)\,d\theta.
\]
Integration by parts gives $\int v_r=2\int e f_r$, so the first
harmonic of $f_r$ is $u_r\cdot e$. Write the remaining Fourier
coefficients as $a_j,b_j$ for odd $j\ge3$. Then
\[
 E_r=\frac\pi2\sum_j(j^2-1)(a_j^2+b_j^2),\qquad
 \int_0^\pi|v_r-u_r|^2=\frac\pi2\sum_j(j^2+1)(a_j^2+b_j^2).
\]
The least ratio is $4/5$ at $j=3$. Also
$\sum_{j\ge3,\ j\ {\rm odd}}(j^2-1)^{-1}=1/4$ by telescoping.
Cauchy--Schwarz at each original direction gives
\[
 |z_j-z_r-u_r\cdot(p_j-p_r)|^2\le d_{rj}^2 E_r/(2\pi).
\]

To use one mean for all roots, let $X$ have rows $p_j-\bar p$,
let $U$ have rows $u_r$, and set $J=I-\mathbf1\mathbf1^{\mathsf T}/n$.
For $R_{rj}=z_j-z_r-u_r\cdot(p_j-p_r)$, centring in both indices
gives $JRJ=-(JU)X^{\mathsf T}$. For $\lambda=\lambda_{\min}(X^{\mathsf T}X)$
we obtain
\[
 \lambda\sum_r |u_r-\bar u|^2\le\|R\|_F^2
 \le\frac{(n-1)D^2}{2\pi}\sum_r E_r .
\]
In each projection the odd and even subsequences of the ordered
coordinates have spacing at least $t$. For $h$ numbers with this
spacing the sum of squared deviations from their mean is at least
$h(h^2-1)t^2/12$, by summing squared pair differences and dividing
by $h$. Adding the two bounds gives
$\lambda\ge n(n^2-4)t^2/48$ for even $n$ and
$\lambda\ge n(n^2-1)t^2/48$ for odd $n$.
The variance about $\bar u$ adds $\pi\sum_r|u_r-\bar u|^2$
to the sum of the local variances. Since $n(n-1)\le n^2-4$,
the stated comparison follows.
\end{proof}

\subsection{How the two covariance laws differ}
\begin{proposition}\label{prop:mode-contrast}
For the regular $n$-gon on the unit circle and every fixed $K\ge2$,
the real Fourier modes of frequencies $2,\ldots,K$ span, for
large $n$, a space of dimension $2K-2$ on which
\[
 z^{\mathsf T}Bz\ge c_K n^2 z^{\mathsf T}\Sigma_*z .
\]
\end{proposition}
\begin{proof}
At root angle $\alpha$ the complex mode of frequency $k$ gives
the following signed radial data at the other points $\alpha+2u$:
\[
 \frac{e^{ik(\alpha+2u)}-e^{ik\alpha}}{2\sin u}
   = i e^{ik\alpha}\sum_{j=0}^{k-1} e^{i(2j+1)u}.
\]
The ray angle differs from $u$ by a fixed rotation at that root.
The displayed extension has bounded $H^1$ norm for $k\le K$.
The sine interpolant minimizes $\int(f'^2-f^2)$ on each gap:
integration by parts kills the cross term and the zero-boundary
remainder has nonnegative energy by the interval Poincar\'e
inequality. Thus for Fourier coefficient vector $a$ on these modes
we have $z^{\mathsf T}\Sigma_*z\le C_K n|a|^2$.

By rotation symmetry the columns of $M$ in
\eqref{hist:covariance-definition} are rotations of one fixed
vector. Orthogonality gives $Mz=0$ for $n>2K$.
On the space of these trigonometric polynomials, interpolation
gradients on nondegenerate triples of the circle have trivial
common kernel: a function with all gradients zero is constant.
A finite list of triples suffices by finite dimensionality.
Choose disjoint small arcs around the three points of each triple.
By continuity the sum of the area-weighted squared gradients for
one choice from each arc is bounded below by $c_K|a|^2$, uniformly
in the choices. Average over the regular polygon vertices in
these arcs. Each triple of arcs contains $\gtrsim_K n^3$ choices,
and the finite list has bounded multiplicity. Hence
$z^{\mathsf T}Qz\ge c'_K n^3|a|^2$. This proves the claim.
\end{proof}
In particular, removing a bounded number of modes does not give a
uniform comparison of $B$ to $D^2\Sigma_*$. The distinction lies in
the weights and in which triples are observed.

\section{Four-point energy and finite occupancy}
\label{sec:higher-trajectory}

The three-point width \(w_3(P)\) may vanish when only three points are
collinear. The four-point width still gives a useful energy estimate.
There is one necessary exception: one pair may approach coincidence
while the other two vertices of a nondegenerate triangle remain fixed.
After omitting that pair, the critical reciprocal-square energy has a
logarithmic saving.

For a set \(P\) of at least four points, choose one shortest unordered
pair \(e_*\) and put
\[
 E_2^*(P)=
 \sum_{\substack{p,q\in P,\ p\ne q\\\{p,q\}\ne e_*}}
             \frac1{|p-q|^2}.
\]
The sum is ordered. For \(T\ge e^6\), define
\begin{equation}\label{traj:BT}
 \begin{split}
 h(T)&=1+\log(1+8T/3),\\
 B(T)&=18\pi\sqrt T+
 \frac{288\pi T}{\log T}
       \bigl[1+\log(1+10h(T))\bigr].
 \end{split}
\end{equation}

\begin{theorem}[Critical energy under a four-point restriction]
\label{traj:four-point-energy}
Let \(P\subset\mathbb R^2\) consist of \(n\ge4\) distinct points, let
\(D=\operatorname{diam}P\), and suppose
\(0<\delta\le w_4(P)\). If \(T=D/\delta\ge e^6\), then
\begin{equation}\label{traj:four-point-energy-finite}
 \boxed{\displaystyle
 \delta^2E_2^*(P)
 \le 10B(T)+\frac{1152\pi T}{\log T}.}
\end{equation}
In particular,
\begin{equation}\label{traj:four-point-energy-asymptotic}
 \delta^2E_2^*(P)=
 O\!\left(\frac{D}{\delta}
          \frac{\log\log(D/\delta)}{\log(D/\delta)}\right)
 \qquad(D/\delta\longrightarrow\infty).
\end{equation}
All collinear triples are permitted.
\end{theorem}

For example, the four points
\((0,0),(\varepsilon,0),(1,0),(0,1)\) have
\(w_4(P)=1/\sqrt2\), whereas their untrimmed reciprocal-square energy
tends to infinity as \(\varepsilon\downarrow0\).
Thus an estimate under the four-point hypothesis must allow this
single-pair exception.

The energy bound follows from a count at every distance scale.
For \(C\ge1\), let
\[
 e_C(P)=\#\{\{p,q\}\subset P:|p-q|\le C\delta\}.
\]

\begin{theorem}[Short pairs]\label{thm:four-point-separation}
Under the hypotheses of Theorem~\ref{traj:four-point-energy},
\begin{equation}\label{eq:four-point-separation}
 e_C(P)\le18\pi C\sqrt T+
 \frac{288\pi CT}{\log T}
       \bigl[1+\log(1+10C h(T))\bigr]
 \qquad(C\ge1).
\end{equation}
Consequently, the slightly larger but simpler bound
\begin{equation}\label{traj:short-profile}
 e_C(P)\le C\left[B(T)+\frac{288\pi T}{\log T}\log C\right]
\end{equation}
holds for every \(C\ge1\).
\end{theorem}

The proof uses trajectories obtained by projection. Two points whose
projections are close remain close while the projection direction
changes slowly, provided their transverse separation is small.
Under the four-point restriction, two such pairs cannot meet during
that time: their four points would occupy the same short interval.
This makes the representative velocities a Lipschitz function of
their initial positions. A reciprocal-distance estimate then bounds
how many pairs can occur.

\subsection{A finite slope estimate}

A finite family of trajectories \(y_i+s x_i\), \(s\in\mathbb R\), has
\emph{depth \(q\)} if every open unit interval contains at most \(q\)
positions at every time, counted with multiplicity. Here \(x_i\) is
the velocity and \(y_i\) the offset. We first give the estimate that
will be applied to representatives of narrow groups of trajectories.

\begin{lemma}\label{lem:capacity-slope}
Let \((X_i,Y_i)_{i=1}^m\), \(m\ge2\), have depth \(q\ge2\), and suppose
\[
 |X_i-X_j|\ge1,\qquad |Y_i-Y_j|\ge\tfrac34,\qquad
 |X_i-X_j|\le B|Y_i-Y_j|\quad(i\ne j).
\]
If the offsets lie in an interval of length \(L\), then
\begin{equation}\label{eq:capacity-slope}
 \frac{m}{L}\left(H_{m-1}-\frac32+\frac{3}{2m}\right)
 \le(q-1)\left[
 1+\log\left(1+\frac{5BH_{m-1}}{q-1}\right)\right].
\end{equation}
\end{lemma}

\begin{proof}
Fix \(i\). Each \(j\ne i\) determines an interval of slopes
\[
 I_{ij}=\{a:|Y_j-Y_i-a(X_j-X_i)|<1/2\}.
\]
At one slope, at most \(q-1\) of these intervals can be active;
otherwise \(q+1\) positions, including the \(i\)th, would lie in an
open unit interval. The center and length of \(I_{ij}\) are
\[
 s_j=\frac{Y_j-Y_i}{X_j-X_i},
 \qquad |I_{ij}|=\frac1{|X_j-X_i|}.
\]
Its half-length is at most \(2|s_j|/3\), because the offsets are
\(3/4\)-separated. Consequently the interval avoids zero, and
convexity gives
\[
 \int_{I_{ij}}\frac{da}{|a|}\ge\frac1{|Y_j-Y_i|}.
\]
For \(|s_j|\le R\), all these intervals lie in
\(1/(3B)\le|a|\le5R/3\). Their total integral, counting
multiplicity, is at most \(2(q-1)\log(1+5BR)\). The remaining terms
are bounded using the velocity separation:
\[
 \sum_{|s_j|>R}\frac1{|Y_j-Y_i|}
 \le\frac1R\sum_{j\ne i}\frac1{|X_j-X_i|}
 \le\frac{2H_{m-1}}R.
\]
Choosing \(R=H_{m-1}/(q-1)\) and summing over \(i\) gives the upper
bound for the ordered reciprocal-offset energy.

For the lower bound, order the offsets increasingly. For a rank
distance \(j\), the sum of the \(m-j\) differences
\(Y_{i+j}-Y_i\) is at most \(jL\). Cauchy--Schwarz therefore gives
\[
 \sum_{i\ne\ell}\frac1{|Y_i-Y_\ell|}
 \ge\frac2L\sum_{j=1}^{m-1}\frac{(m-j)^2}{j}
 =\frac{2m^2}{L}
       \left(H_{m-1}-\frac32+\frac{3}{2m}\right).
\]
Comparison proves \eqref{eq:capacity-slope}.
\end{proof}

\subsection{Groups that cannot meet}

Suppose a block contains \(r\) trajectories and has small offset span.
While its span remains less than \(1/2\), a meeting with another such
block puts their union in an open unit interval. The condition
\(2r>q\) therefore rules out the meeting. When \(r=q\), the block
excludes even a single outside trajectory; that stronger observation
will later remove the need to prescribe a velocity scale.

\begin{theorem}\label{thm:heavy-blocks}
Let \(A,C>0\) and let \(M\) be a positive integer. In a depth-\(q\)
family, let \(N\) pairwise disjoint blocks each contain \(r\)
trajectories, where \(2r>q\). Suppose every block has offset span
less than \(1/4\), all its offsets lie in \([-AT,AT]\), and its
velocity diameter is at most \(C/T\). Choose the member of least
offset as its representative, and suppose each open velocity interval of
length \(1/T\) contains at most \(M\) representatives.
For \(T\ge e^6\),
\begin{equation}\label{eq:heavy-blocks}
\begin{split}
 N\le {}&M\sqrt T+
 \frac{8AM(q-1)T}{\log T}\\
 &{}\times\left[
 1+\log\left(1+
 \frac{20C[1+\log(1+8AT/3)]}{q-1}\right)\right].
\end{split}
\end{equation}
In particular, for fixed \(q,A,C,M\),
\(N=O(T\log\log T/\log T)\).
\end{theorem}

\begin{proof}
Two least-offset representatives are separated by at least \(3/4\).
Otherwise their two blocks would have union of offset span less
than one and cardinality \(2r>q\).
Let \(d_i,d_j\) be the velocity diameters of two blocks. Both remain
of span less than \(1/2\) for
\[
 |s|\le\frac1{4\max(d_i,d_j)}.
\]
Their representatives cannot meet during this time. The crossing
time therefore satisfies
\begin{equation}\label{traj:heavy-chase}
 |x_i-x_j|\le4\max(d_i,d_j)|y_i-y_j|
 \le\frac{4C}{T}|y_i-y_j|.
\end{equation}
If both diameters vanish, considering all times gives the same
conclusion.

Order the representatives by velocity and retain the first and then
every \(M\)th one. The retained count is
\(m=\lceil N/M\rceil\), and their velocities are separated by at least
\(1/T\). Set \(X_i=Tx_i\), \(Y_i=y_i\).
For \(m\ge2\), Lemma~\ref{lem:capacity-slope} and
\eqref{traj:heavy-chase} give
\[
 \frac{m}{2AT}
 \left(H_{m-1}-\frac32+\frac{3}{2m}\right)
 \le(q-1)\left[
 1+\log\left(1+\frac{20CH_{m-1}}{q-1}\right)\right].
\]
If \(m<\sqrt T\), the first term in \eqref{eq:heavy-blocks}
suffices. Otherwise
\[
 H_{m-1}-\frac32+\frac{3}{2m}
 \ge\log m-\frac32\ge\frac14\log T.
\]
Also \(m\le1+8AT/3\), by offset separation, and hence
\(H_{m-1}\le1+\log(1+8AT/3)\).
Substitution and \(N\le Mm\) prove the theorem.
\end{proof}

\subsection{Short pairs and the energy integral}

\begin{proof}[Proof of Theorem~\ref{thm:four-point-separation}]
Take a point of \(P\) as origin and rotate coordinates, writing
each point as \((X,W)\). The trajectories with
\[
 x=X/D,\qquad y=W/\delta
\]
have depth three: a unit interval of
\(W/\delta+sX/D\) is a physical strip of width
\(\delta/\sqrt{1+(s\delta/D)^2}\le\delta\).
The open-strip formulation includes the case \(\delta=w_4(P)\).
Also \(|y|\le T\), and every open velocity interval of length
\(1/T=\delta/D\) contains at most three points.

Call a short pair active when \(|\Delta W|<\delta/4\).
The active-pair graph has maximum degree at most two. Indeed, a
vertex and three active neighbors would project into an interval
of length less than \(\delta/2\).
A greedy matching retains at least one third of the active edges.
Apply Theorem~\ref{thm:heavy-blocks} to its pairs with
\[
 q=3,\qquad r=2,\qquad A=1,\qquad M=3.
\]
Each pair has velocity diameter at most \(C/T\). Thus the number
of active edges is at most
\[
 3\left\{3\sqrt T+
 \frac{48T}{\log T}[1+\log(1+10Ch(T))]\right\}.
\]
A pair of length \(d\le C\delta\) is active for a fraction
\[
 \frac2\pi\arcsin\bigl(\min\{1,\delta/(4d)\}\bigr)
 \ge\frac1{2\pi C}
\]
of rotation angles. Averaging proves
\eqref{eq:four-point-separation}.
Finally \(1+10C h(T)\le C(1+10h(T))\) for \(C\ge1\), which gives
\eqref{traj:short-profile}.
\end{proof}

\begin{lemma}\label{traj:two-short-edges}
If \(P\) has at least four points, then any two distinct unordered
pairs \(e,f\) satisfy
\[
 w_4(P)\le d_e+d_f.
\]
Consequently, if \(0<\delta\le w_4(P)\), every pair other than one
chosen shortest pair has length at least \(\delta/2\).
\end{lemma}

\begin{proof}
If \(e=\{a,b\}\) and \(f=\{c,d\}\) are disjoint, use the line
through \(a,c\). The perpendicular distances of \(b,d\) from this
line are at most \(d_e,d_f\), so all four points lie in a strip of
width at most \(d_e+d_f\).
If the pairs share a vertex, write them as \(\{a,b\},\{a,c\}\) and
choose a fourth point \(d\). The same argument uses the line \(ad\).
For a shortest pair \(e_*\), the inequality
\(\delta\le d_{e_*}+d_e\le2d_e\) applies to every \(e\ne e_*\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{traj:four-point-energy}]
For \(a\ge1/2\), let \(N(a)\) count the pairs \(e\ne e_*\) with
\(d_e/\delta\le a\). Lemma~\ref{traj:two-short-edges} and integration
of the distribution function give
\[
 \frac{\delta^2}{2}E_2^*(P)
 =2\int_{1/2}^{\infty}\frac{N(a)}{a^3}\,da.
\]
On \([1/2,1]\), use \(N(a)\le e_1(P)\le B(T)\).
On \([1,\infty)\), use \eqref{traj:short-profile}.
The elementary integrals
\[
 2\int_{1/2}^{1}a^{-3}\,da=3,\qquad
 \int_1^\infty a^{-2}\,da=1,\qquad
 \int_1^\infty\frac{\log a}{a^2}\,da=1
\]
therefore yield
\[
 \frac{\delta^2}{2}E_2^*(P)
 \le 5B(T)+\frac{576\pi T}{\log T}.
\]
This is \eqref{traj:four-point-energy-finite}.
Since \(B(T)=O(T\log\log T/\log T)\), it also proves
\eqref{traj:four-point-energy-asymptotic}.
\end{proof}

\begin{corollary}\label{cor:four-point-thinning}
Fix \(c>0\). If \(|P|=n\), \(\delta=cD/n\), and
\(\delta\le w_4(P)\), then for all sufficiently large \(n\)
one can discard
\[
 O_c\!\left(n\sqrt{\frac{\log\log n}{\log n}}\right)
\]
points so that the remaining points have pairwise distance at least
\[
 \delta\sqrt{\frac{\log(D/\delta)}{\log\log(D/\delta)}}.
\]
\end{corollary}

\begin{proof}
Set \(C=\sqrt{\log T/\log\log T}\) in
Theorem~\ref{thm:four-point-separation}, and select one endpoint
from each pair of length at most \(C\delta\). Their union is a
vertex cover of size at most \(e_C(P)\). Delete that union and use
\(T=n/c\).
\end{proof}

\subsection{A cluster estimate at every finite occupancy}\label{sec:clusters}

The threshold for the preceding argument is particularly simple.
If a strip admits at most $q$ points, two disjoint groups of
$r$ points cannot meet while both are narrow provided $2r>q$.
For $r>2$ we keep track of the width of a group as well as its
diameter. A long, narrow group is visible during a short but
quantifiable interval of angles.

\begin{theorem}[Thin clusters at finite occupancy]\label{thm:clusters}
Let $q\ge2$, $q/2<r\le q$ be integers, $n\ge q+1$,
$0<\delta\le w_{q+1}(P)$ and $T=D/\delta\ge e^6$.
For $|S|=r$ write $d_S=\diam S$. Let $\mathcal A$ consist of the
$r$-sets $S\subseteq P$ with $w(S)\le\delta/8$.
For every $C\ge1$,
\begin{equation}\label{eq:cluster-count}
 \#\{S\in\mathcal A:d_S\le C\delta\}
 \le C_q CT\frac{\log\log T+\log C}{\log T}.
\end{equation}
There is one set $J\subset P$ of at most $q-1$ points, independent
of the exponent, such that for every $s>1$
\begin{equation}\label{eq:cluster-energy}
 \sum_{\substack{S\in\mathcal A\\ S\not\subseteq J}}
     \left(\frac{\delta}{d_S}\right)^s
 \le C_{q,s}\frac{T\log\log T}{\log T}.
\end{equation}
The same estimate holds for all $r$-sets of diameter at most
$\delta/8$, since each of them belongs to $\mathcal A$.
When $r=2$ there is no width restriction. For $r=q$ there
are no exceptional terms.
\end{theorem}

\begin{proof}
Use the rotated coordinates of Theorem~\ref{thm:four-point-separation}.
At a fixed angle call a group active if its offset span is less
than $1/4$ and its diameter is at most $C\delta$. All members of
active groups containing a given point have offsets within $1/4$
of that point. Their union has at most $q$ points, so the point
belongs to at most $\binom{q-1}{r-1}$ active groups. A maximal
disjoint family thus has size at least the number of groups divided
by $r\binom{q-1}{r-1}$.

The velocity diameter of each group is at most $C/T$. Every open
velocity interval of length $1/T$ contains at most $q$ points,
by projection on the other axis. Apply
Theorem~\ref{thm:heavy-blocks} with $A=1$ and $M=q$.
This bounds the number of active groups by
\[
 O_q\!\left(\sqrt T+
   \frac{T}{\log T}\,[1+\log(1+C\log T)]\right).
\]
If $S\in\mathcal A$ has $d_S\le C\delta$, rotate a minimizing
normal through an angle of absolute value less than $1/(8C)$.
Every projected difference changes by less than $\delta/8$.
Thus $S$ is active on at least a fraction $1/(4\pi C)$ of the
projective circle. Averaging proves \eqref{eq:cluster-count}.

For the exceptional set take the union $J$ of all $r$-sets of
diameter strictly less than $\delta/2$. Two such sets must meet.
Otherwise the line joining one point of each gives a strip of
width less than $\delta$ containing their union, as in
Lemma~\ref{traj:two-short-edges}. Any two points in $J$ are
therefore at distance less than $\delta$, by using a point common
to their two sets. If $|J|\ge q+1$ this is already impossible.
If $|J|=q$, project normally to a line through one point of $J$
and one outside point. The latter adds nothing to the projected
range of $J$, again a contradiction.

Every remaining diameter is at least $\delta/2$.
The terms with $d_S\le\delta$ cost at most $2^s$ times the
count at $C=1$. On $2^j\delta<d_S\le2^{j+1}\delta$, use the
count at $2^{j+1}$ and the bound $2^{-js}$ per term.
The series $\sum_{j\ge0}(1+j)2^{-j(s-1)}$ converges.
\end{proof}

Both cutoffs have geometric content. A group of $q-1$ points
may shrink to one vertex of a fixed triangle, with a single
point at each other vertex. The width of the full $(q+1)$-set
stays bounded below, while all $r$-sets in that group collapse.
For $2r\le q$ one can instead shrink $r$ points onto each of
arbitrarily many centres in general position. Every $q+1$ labels
then use at least three centres. For each fixed collection of
centres, all these $(q+1)$-sets have a common positive lower width
for sufficiently small perturbations. The energy cannot be bounded
after discarding only a bounded number of labels in this range.

\begin{corollary}[Separation of clusters]\label{cor:cluster-removal}
Under the hypotheses of Theorem~\ref{thm:clusters}, for fixed $c>0$
and $\delta=cD/n$, deleting
$O_{q,c}(n\sqrt{\log\log n/\log n})$ points leaves a set in which
every strip of width $\delta/8$, intersected with any disk of
diameter $\delta\sqrt{\log T/\log\log T}$, contains at most
$\lfloor q/2\rfloor$ points.
\end{corollary}
\begin{proof}
Take $r=\lfloor q/2\rfloor+1$ and $C=\sqrt{\log T/\log\log T}$.
Delete one point from each group counted in \eqref{eq:cluster-count}.
Every forbidden intersection would contain such a group.
\end{proof}

\subsection{Saturated blocks at different velocity scales}

When a block has \(q\) members in a depth-\(q\) family, a single
outside trajectory cannot meet it while it remains narrow.
This makes the smallest velocity diameter control the full family,
which removes the prescribed scale from Theorem~\ref{thm:heavy-blocks}.

\begin{proposition}\label{prop:saturated-blocks}
In a depth-\(q\) family, consider \(N\) disjoint blocks of exactly
\(q\) trajectories, all with offsets in \([-AT,AT]\) and offset
span less than \(1/4\). Suppose their positive velocity diameters
\(d_i\) span intervals with disjoint interiors. Then
\[
 N=O_{q,A}(T\log\log T/\log T).
\]
No velocity range or prescribed velocity scale is required.
\end{proposition}

\begin{proof}
Block \(i\) remains of span less than \(1/2\) for
\(|s|\le1/(4d_i)\). Every outside trajectory is excluded from a
meeting with any member of that block during this interval. Thus
\[
 |x_i-x_j|\le4d_i|y_i-y_j|
\]
for a chosen member of block \(i\) and any outside point \(j\).
Their offsets are separated by at least \(3/4\).
Let \(d=\min_i d_i\).
Using a member of a minimum-diameter block shows that the full
velocity range is at most \((16AT+1)d\).
The disjoint velocity intervals therefore satisfy
\(\sum_i d_i\le(16AT+1)d\), and at least half the blocks have
\[
 d_i\le\frac{2(16AT+1)d}{N}.
\]
Take their lower-velocity endpoints and put \(X_i=x_i/d\),
\(Y_i=y_i\). The velocities are one-separated, and
\[
 |X_i-X_j|\le\frac{8(16AT+1)}N|Y_i-Y_j|.
\]
If \(N\le T/\log T\), there is nothing further to prove.
Otherwise the displayed coefficient is \(O_A(\log T)\), and the
retained count lies between \(T/(2\log T)\) and \(1+8AT/3\).
Lemma~\ref{lem:capacity-slope} gives the stated estimate.
\end{proof}

The four-point energy theorem gives control even when \(w_3(P)=0\).
To prove \(n\Phi_4(n)\to0\), an additional simultaneous-occupancy
argument is required: a single trajectory may cross a close pair
at depth three, whereas a second close pair is excluded.

\section{Stationary trajectories, velocity atoms and independent thinning}
\label{sec:atomicity}

The estimate for saturated blocks also constrains stationary trajectory
laws. We use the order $(x,y)$ for velocity and offset. Let $\Xi$ be a
locally finite counting measure on $K\times\R$, where $K\subset\R$ is
compact, whose law is invariant under
\[
 (x,y)\longmapsto(x,y+a+bx),\qquad a,b\in\R.
\]
Assume that $\Xi$ has depth two, with multiplicities counted. For a
velocity set $J$ and an offset interval $W$, write $N_J(W)$ for its
count. Let $\mu$ be the random velocity intensity of its spatial
invariant component. Thus, for every bounded interval $W$ and Borel
set $J\subseteq K$,
\begin{equation}\label{atoms:mean}
 \E[N_J(W)\mid\mu]=|W|\mu(J),\qquad \mu(K)\le2.
\end{equation}
The spatial ergodic theorem constructs this measure by long-window
counts. Bounded velocities imply that it is unchanged by shears, since
each fixed shear affects the long-window count only near its endpoints.
In addition, suppose that a finite deterministic measure $\nu$ satisfies
\begin{equation}\label{atoms:variance}
 \E\bigl(N_J(W)-|W|\mu(J)\bigr)^2\le |W|\nu(J).
\end{equation}
We extend $\mu,\nu$ by zero outside $K$, and interpret velocity counts
with the same convention.

For large $T$, put $f(T)=\log\log T/\log T$. Let $D_I(T)$ be the
number of distinct velocities in $I$ represented by particles in
$[-T,T]$.

\begin{theorem}\label{atoms:theorem}
Under \eqref{atoms:mean}--\eqref{atoms:variance}, the measure $\mu$ is
purely atomic almost surely. More quantitatively, let $I,J\subseteq\R$
be bounded intervals at positive distance, let $e>0$, and set
$H=\{\mu(J)\ge e\}$. Then
\begin{align}
 \E[\one_H D_I(T)]&=O\bigl(Tf(T)^{1/2}\bigr),
 \label{atoms:distinct}\\
 \E\!\left[\one_H\mu\{x\in I:\mu(\{x\})\le(2T)^{-1}\}\right]
 &=O\bigl(f(T)^{1/4}\bigr).
 \label{atoms:small}
\end{align}
The constants may depend on $I,J,e,\nu$. The conclusion allows random
atom locations, so the averaged velocity intensity may be diffuse.
\end{theorem}

A pair with nearly equal velocities remains close for a long
time.  At depth two this excludes trajectories whose velocities
are separated from the pair.  Shear invariance moves the paired
offsets from a long window into a narrow one with an exact area
factor, while the variance hypothesis bounds the probability
that the resulting exclusion interval contains no particles
from $J$.  The saturated-block estimate bounds the number of
pairs on that event.  Balancing the velocity cutoff against
these two bounds gives the exponent $1/2$ in
\eqref{atoms:distinct}; a second-moment estimate gives the
exponent $1/4$ in \eqref{atoms:small}.

\begin{proof}
Fix $T$. In each equal-velocity class choose a maximal subset with
mutual offset distances greater than $8T$, equivariantly under
translations and shears. One construction assigns independent
continuous priorities and greedily accepts vertices in the graph
joining equal-velocity particles at distance at most $8T$.
The graph has bounded degree by depth two. The probability of a
decreasing priority path of length $m$ from a given vertex is at most
$\Delta^m/(m+1)!$, where $\Delta$ is its degree bound. Hence there is
almost surely no infinite decreasing path, and the greedy rule is
well defined. It is maximal and has the required invariance.

Let $\lambda$ be the expected selected unit count in $I$, with
$\one_H$ included inside the expectation. Every velocity counted by
$D_I(T)$ has a selected representative in $[-9T,9T]$. Consequently,
\begin{equation}\label{atoms:dominated-count}
 \E[\one_H D_I(T)]\le18T\lambda.
\end{equation}

For selected particles with distinct velocities $x_i<x_j$, define
their crossing coordinates by
\[
 z_l=\frac{x_l-x_i}{x_j-x_i},\qquad
 h_l=y_l-(1-z_l)y_i-z_ly_j.
\]
For any condition on these crossing data, the expected pair count
with $(y_i,y_j)$ in a bounded Borel set is a constant times its area.
Indeed, disintegrate the locally finite pair measure by the distinct
velocities and the crossing data. Translations and shears act on
the two offsets by the invertible linear map
$(a,b)\mapsto(a+bx_i,a+bx_j)$. The conditional offset measure is
therefore translation invariant on $\R^2$, and hence is a multiple
of Lebesgue measure. One may first use compactly supported tests
and a countable dense subgroup, then extend by continuity and
monotone approximation. The thinning, its priority marks, and $H$
are invariant under the same action. This is the pair change of
variables also used in~\cite[Section 2]{Speciel}.

Write $d=\dist(I,J)>0$. Consider selected pairs in $I$ such that
\begin{equation}\label{atoms:crossing-test}
 0<x_j-x_i\le C/T,
 \qquad |h_l|>T\quad\hbox{whenever }x_i<x_l<x_j,
\end{equation}
where the intermediate particles are selected. In the window
$[-3T,3T]$, selected velocities are distinct. Order them by velocity
and retain consecutive pairs whose two offsets belong to $[-2T,2T]$.
An intermediate particle with $|h_l|\le T$ would belong to the
larger window by convex interpolation. The expected number satisfying
\eqref{atoms:crossing-test}, with $\one_H$ included, is at least
\[
 2T\lambda-1-|I|T/C.
\]
Here the outer particles remove at most two pairs each, and at most
$|I|T/C$ consecutive velocity gaps exceed $C/T$.

Put $R=dT/(8C)$, taking $C$ large enough that $1\le R\le T/2$.
Restrict the two offsets instead to $[-R,R]$ with
$|y_i-y_j|<1/4$. The new region has area at least $R/2$, whereas
the previous square has area $16T^2$. The pair identity gives expected
count at least
\begin{equation}\label{atoms:pair-lower}
 \frac{R}{32T^2}\bigl(2T\lambda-1-|I|T/C\bigr).
\end{equation}
These pairs are consecutive among selected velocities in $[-R,R]$:
an intermediate offset there would have $|h_l|\le2R\le T$.
They are disjoint, because two pairs sharing a particle would put
three offsets in an interval of length less than $1/2$.
Their velocity intervals therefore have disjoint interiors.
Proposition~\ref{prop:saturated-blocks}, with depth two and window
parameter $R$, bounds their number by $O(Rf(R))$.

The presence of any such pair excludes every $J$-particle from
$[-R,R]$. Such a particle would meet one of the paired trajectories
in time at most $2R/d=T/(4C)$, during which the pair remains within
$1/2$. On $H$, \eqref{atoms:variance} gives
\[
 \PP\{H,\ N_J([-R,R])=0\}\le\frac{\nu(J)}{2Re^2}.
\]
The expected pair count is consequently $O(f(R))$. Combining this
with \eqref{atoms:pair-lower} yields
\[
 \lambda=O\bigl(T^{-1}+C^{-1}+Cf(R)\bigr).
\]
Take $C=f(T)^{-1/2}$. Then $R$ is a constant multiple of
$T\sqrt{f(T)}$, so $f(R)=O(f(T))$. Equation
\eqref{atoms:dominated-count} proves \eqref{atoms:distinct}.

To prove \eqref{atoms:small}, put $l=2T$ and let $n_x$ be the
multiplicity of velocity $x$ in $[-T,T]$. Apply
\eqref{atoms:variance} to refining finite partitions of $K$ and sum
over their cells. The sums of squared cell masses of the signed
measure $N_{dx}([-T,T])-l\mu(dx)$ converge to its squared atomic
masses. Fatou's lemma gives
\[
 \E\sum_x\bigl(n_x-l\mu(\{x\})\bigr)^2\le l\nu(K).
\]
For the atoms with $\mu(\{x\})\le1/l$, the inequality
$(a+b)^2\le2a^2+2b^2$, together with
$(l\mu(\{x\}))^2\le l\mu(\{x\})$, implies
\[
 \E\sum_{\mu(\{x\})\le1/l}n_x^2=O(l).
\]
Only $D_I(T)$ distinct velocities contribute in $I$. Cauchy--Schwarz
and \eqref{atoms:distinct} therefore bound their expected total
multiplicity on $H$ by $O(Tf(T)^{1/4})$. Conditional expectation
using \eqref{atoms:mean}, including tests measurable in $\mu$,
identifies that expected multiplicity with $l$ times the left side
of \eqref{atoms:small}.

As $T\to\infty$, \eqref{atoms:small} excludes diffuse mass in $I$
on $H$. Every nonzero diffuse component has positive mass in an
interval separated from another interval of positive mass. Taking
a countable family of rational intervals and positive rational $e$
proves the atomicity assertion.
\end{proof}

\begin{remark}
The atoms may move between invariant components.  To see this,
let $V$ have any probability law $\rho$ on the compact set $K$,
let $U$ be independent and uniform on $\mathbb T$, and set
\[
 \Xi=\sum_{m\in\mathbb Z}\delta_{(V,m+U)}.
\]
Conditional on $V$, every translation or shear merely changes
the uniform offset $U$.  Thus $\Xi$ is stationary and
shear invariant, and it has depth one.  Its component
intensity is $\mu=\delta_V$.  If $W$ has length $l$ and
$\{l\}$ denotes its fractional part, then
\[
 \E\bigl(N_J(W)-l\mu(J)\bigr)^2
   =\rho(J)\{l\}(1-\{l\})\le l\rho(J).
\]
The hypotheses hold with $\nu=\rho$, while
$\E\mu=\rho$ can be diffuse.
\end{remark}

\subsection{Insertion and thinning at every finite depth}\label{sec:thin}

There are two different measures on velocities. The first is the
intensity of a stationary component, as above. The second is the
conditional intensity of the points deleted in a random thinning,
given the points that remain. For the second measure we can treat
every finite depth and remove the variance assumption.

Use the same coordinates $(x,y)$ for velocity and offset and the
same compact velocity set $K$. For a locally finite counting measure
$\xi$ put
\[
 B_{a,b}=\{(x,y):a<y-bx<a+1\},\qquad
 Q(\xi)=\sup_{a,b\in\R}\xi(B_{a,b}).
\]
Every finite witness survives a small change in $(a,b)$. Thus
rational pairs suffice in the supremum. Let $\Xi$ be stationary
under offset translations and shears, with $Q(\Xi)\le q$ almost
surely for a fixed integer $q$. Let $Y$ be obtained by retaining
each point independently with probability $p\in(0,1)$ and let
$X=\Xi-Y$. Write $\eta_Y=\E[X\mid Y]$ for the conditional mean
measure. We allow multiplicities.

\begin{theorem}[Prediction after thinning]\label{thm:thin}
Almost surely $Q(Y)=Q(\Xi)$, and deleting any finite set from $\Xi$
also preserves its capacity. There is a countable $Y$-measurable set
$A_Y\subset K$ such that $\eta_Y$ is supported on $A_Y\times\R$.
In particular all the deleted velocities belong to $A_Y$ almost surely.

Suppose that the intensity $\E\Xi(dx,[0,1))$ is atomless. In a
bounded offset interval $I$ condition on the event $E$ that at
least one point was deleted there, assumed to have positive
probability. If $Z$ is the velocity of a uniformly chosen deleted
point there, then
\[
 I(Z;Y\mid E)=\infty .
\]
For every finite $b$ a finite partition of the velocities and
finitely many bounded-window counts of $Y$ already give mutual
information greater than $b$ under this conditioned law.
\end{theorem}

The first observation is recurrence. A saturated strip recurs in
infinitely many disjoint translates, and some of these copies keep
all their points. The second is a rigidity of measures. Any diffuse
part of the conditional velocity law would distribute its mass
uniformly in the offset, putting positive mass back in a saturated
strip.

\begin{lemma}[Diffuse velocities]\label{lem:diffuse}
Let $M$ be a nonnegative random measure on $K\times\R$, invariant
in law under $(x,y)\mapsto(x,y+a+bx)$, with finite second moments
on bounded offset windows. Suppose almost surely
$M(\{x\}\times[-j,j])=0$ simultaneously for all $x\in K$ and
positive integers $j$. Then $M(dx,dy)=m(dx)\,dy$ almost surely
for a random finite atomless measure $m$ on $K$.
\end{lemma}

\begin{proof}
The second moment measure $\E[M\otimes M]$ gives zero mass to the
velocity diagonal. For two different velocities $x,x'$ the offsets
$(y,y')$ are translated by $(a+bx,a+bx')$. This linear map of
$(a,b)$ is invertible. More explicitly, change variables to the
unique $(u,v)$ with $y=u+vx$ and $y'=u+vx'$. Invariance translates
$(u,v)$ arbitrarily, so the measure factors as Lebesgue measure in
these two variables times a measure on $(x,x')$. One can first work
on $|x-x'|\ge\epsilon$ and then exhaust the complement of the diagonal.
Changing back absorbs the Jacobian into the velocity measure. Hence
\[
 \E[M(dx,dy)M(dx',dy')]=\kappa(dx,dx')\,dy\,dy'.
\]
The mass of $\kappa$ is finite by testing on two unit windows.
For continuous $a$ on $K$ and compactly supported continuous $h$ on
$\R$ with integral zero, this gives
$\E(\int a(x)h(y)M(dx,dy))^2=0$.
Use countable dense families of tests. Subtracting from $h$ its
integral times one fixed continuous probability density of compact
support shows that $M$ is the asserted product. Atomlessness follows
by restriction to a unit window.
\end{proof}

This is the planar shear form of the invariance principle for
stationary flat measures. See Kallenberg~\cite{Kallenberg} for
the general setting.

\begin{proof}[Proof of Theorem~\ref{thm:thin}]
For each rational strip choose an integer offset translation larger
than its offset span. Poincar\'e recurrence for each event
$\{\Xi(B_{a,b})\ge j\}$ gives infinitely many disjoint translates
witnessing that event whenever it occurs, almost surely. Take the
countable intersection. A positive capacity $q_0=Q(\Xi)$ is
witnessed by some rational strip. Finite deletion leaves a witness,
and independent thinning keeps all $q_0$ points on each of infinitely
many disjoint witnesses with independent probability $p^{q_0}$.
The zero-capacity case is immediate.

The joint law of $(X,Y)$ is invariant, so the law of the conditional
mean measure $\eta_Y$ is invariant as well, by uniqueness of
conditional expectation. Bounded offset windows have a deterministic
mass bound by covering them with open unit intervals. Consequently
\[
 \rho_Y(dx)=\int_{\R}\frac{\eta_Y(dx,dy)}{1+y^2}
\]
is finite. Let $A_Y$ be its atoms. The graph of $A_Y$ is measurable
by shrinking intervals around the tested velocity. A velocity lies
in $A_Y$ exactly when its whole fibre has positive mass. Removing
these fibres commutes with translations and shears, so the remaining
measure has the law required in Lemma~\ref{lem:diffuse}. Write it as
$m(dx)\,dy$.

On every rational strip with $Y(B)=Q(Y)$ the deleted count is zero
almost surely. The event is determined by $Y$, hence $\eta_Y(B)=0$
there. These implications hold simultaneously. Each such strip has
$m(dx)\,dy$ mass $m(K)$, so $m=0$. Conditional expectation of the
deleted count outside $A_Y$ on each bounded window now proves the
pointwise assertion.

Under the conditioning on $E$, the law of $Z$ has no atoms, since
each fixed velocity has zero expected original count on the window.
The joint law of $(Z,Y)$ assigns probability one to the graph
$z\in A_Y$. The product of its marginals assigns probability zero
to that graph. This gives infinite relative entropy. To see the
finite assertion, approximate the graph in measure for the sum of
the two laws by finite unions of rectangles from generating
algebras. Use finite velocity partitions and counts on bounded
rectangles with rational endpoints. The counts have finite range.
The joint and product probabilities of these approximants tend to
one and zero, respectively. Their binary relative entropies tend
to infinity, and data processing gives the conclusion.
\end{proof}

\subsection{Excluding an insertion at every offset}

Call $(x,y)$ admissible for $\xi$ if adding a point there leaves
$Q(\xi)$ unchanged. This defines a closed set $A(\xi)$, the
complement of the union of the saturated open strips. In defining
that union rational parameters again suffice. For a closed set $F$
write $F_x=\{y:(x,y)\in F\}$.

\begin{theorem}[Insertion at a diffuse velocity]\label{thm:insertion}
For every fixed finite atomless measure $\nu$ on $K$, almost surely
\[
 \nu\{x:A(\Xi)_x\ne\varnothing\}=0.
\]
Given $\Xi$, choose a velocity whose conditional law is absolutely
continuous with respect to $\nu$. Inserting one point of that velocity
at any measurably chosen offset produces a law singular to the
original law. Moreover the reduced Campbell measure
\[
 C^!(H)=\E\sum_{z\in\Xi} H(z,\Xi-\delta_z),\qquad H\ge0,
\]
is singular to $(\nu(dx)\,dy)\otimes\mathcal L(\Xi)$.
\end{theorem}

\begin{proof}
For any closed random set $F$ invariant in law under the action,
apply Lemma~\ref{lem:diffuse} to
\[
 \one_{\{\dist(y,F_x)<\epsilon\}}\,\nu(dx)\,dy
\]
for all positive rational $\epsilon$. Distance to the empty set
is infinite. Joint measurability follows by writing the open distance
test as a countable union of tests for intersection with compact
vertical segments. For $\nu$-almost every $x$, each such density
is constant almost everywhere in $y$. A nonempty proper closed
section has an interval in its complement. For small enough
$\epsilon$ the density then takes both values on intervals of
positive length. Thus almost every section is empty or all of $\R$.

For $F=A(\Xi)$ a single saturated strip removes an interval at every
velocity. Only empty sections remain for $\nu$-almost all velocities.
The insertion raises capacity by one, and deleting that point
lowers it again. By Theorem~\ref{thm:thin}, the original law gives
probability zero to the existence of such a point. Finally
$C^!$ is carried by $\{(z,\xi):z\in A(\xi)\}$, since deletion
preserves capacity before reinsertion. This set has zero product
measure by the section assertion.
\end{proof}

In particular, a process nonempty with positive probability admits no
Papangelou conditional intensity relative to $\nu(dx)\,dy$, since
such an intensity would be a density of $C^!$ for the displayed
product measure. For the terminology see Holroyd and Soo~\cite{HS}
and Georgii and Yoo~\cite{GY}.

\section{Common strips in quasiperiodic configurations}
\label{hist:quasiperiodic-section}

Let $\mathbb T=\mathbb R/\mathbb Z$.  Given functions
$f:\mathbb T\to\mathbb R$ and $g:\mathbb T\to(0,\infty)$,
a frequency $\omega\in\mathbb R$, and an initial phase
$\theta\in\mathbb T$, define
\begin{equation}\label{hist:code}
 G_j(\theta)=\sum_{r=0}^{j-1}g(\theta+r\omega),\qquad
 p_j^{(N)}=\left(\frac{G_j(\theta)}N,f(\theta+j\omega)\right),
 \qquad 0\le j<N.
\end{equation}
The first coordinate increases strictly.  Write $P_N$ for this configuration; as above, $w_k(P_N)$ is the
least width of a closed strip containing $k$ of its points.  For a continuous function $a$, let
$\omega_a(s)=\sup_{\operatorname{dist}(u,v)\le s}|a(u)-a(v)|$
be its modulus of continuity, extended constantly beyond the diameter
of the torus.  Put $g_*=\min g$.

The same return of the phase can be used at every starting label.
This permits both a strip through a prescribed point and a family
of disjoint tuples covering most of the configuration.  The strips
may depend on the tuples; all points of each tuple lie in one strip.

\begin{theorem}\label{hist:one-frequency}
Suppose $f\in C^1(\mathbb T)$ and
$g\in C(\mathbb T;(0,\infty))$.  Let $2\le k\le N$, put
$F_1=\|f'\|_\infty$, and choose an integer
\[
 1\le Q\le\left\lfloor\frac{N-1}{k-1}\right\rfloor.
\]
Set
\begin{equation}\label{rotation:Q-bound}
 H_Q=\frac{k-1}{Q+1},\qquad
 B_k(Q)=2H_Q\left[
       \omega_{f'}(H_Q)+\frac{F_1}{g_*}\omega_g(H_Q)\right].
\end{equation}
There is an integer $1\le q\le Q$ such that every progression
\[
 \{p_j^{(N)},p_{j+q}^{(N)},\ldots,p_{j+(k-1)q}^{(N)}\},
 \qquad 0\le j\le N-1-(k-1)q,
\]
lies in a strip of width at most $B_k(Q)$.
The configuration contains pairwise disjoint such tuples covering
all but at most $(k-1)Q$ points.  If $kQ\le N$, every point of
$P_N$ belongs to at least one such tuple.
\end{theorem}

\begin{proof}
Among the $Q+1$ phases $0,\omega,\ldots,Q\omega$, two cyclic
neighbours have distance at most $1/(Q+1)$.  Their difference
gives integers $1\le q\le Q$ and $p$ such that
\[
 h=q\omega-p,\qquad |h|\le\frac1{Q+1}.
\]
When $h=0$, all the stated progressions are horizontal.
For general $h$, fix any admissible starting label $j$ and put
$\varphi=\theta+j\omega$.  The displacement between consecutive
points of the progression is governed by
\[
 U_q(\psi)=\sum_{r=0}^{q-1}g(\psi+r\omega)\ge qg_*.
\]
Writing the coordinates within the progression as $(x_\ell,y_\ell)$
gives
\[
 x_\ell-x_0=\frac1N\sum_{b=0}^{\ell-1}U_q(\varphi+bh),
 \qquad y_\ell=f(\varphi+\ell h),\qquad 0\le\ell<k.
\]
The line through $(x_0,y_0)$ with slope
$a=Nhf'(\varphi)/U_q(\varphi)$ cancels the first-order change of
$f$ along the phase progression.  Its vertical residual is
\begin{equation}\label{hist:residual}
\begin{split}
 R_\ell={}&f(\varphi+\ell h)-f(\varphi)-\ell h f'(\varphi)\\
 &{}-\frac{hf'(\varphi)}{U_q(\varphi)}
       \sum_{b=0}^{\ell-1}
       [U_q(\varphi+bh)-U_q(\varphi)].
\end{split}
\end{equation}
With $H=(k-1)|h|\le H_Q$, the first line has absolute value
at most $H\omega_{f'}(H)$.  The bounds
\[
 |U_q(\varphi+bh)-U_q(\varphi)|\le q\omega_g(H),
 \qquad U_q(\varphi)\ge qg_*
\]
bound the second line by $H(F_1/g_*)\omega_g(H)$.
The width of the strip between the extreme residuals is
$(\max R_\ell-\min R_\ell)/\sqrt{1+a^2}$, which is at most
$B_k(Q)$.  The argument is uniform in $j$.

For each residue class modulo $q$, list its labels in increasing
order and partition them into successive groups of $k$ labels.
Each group is one of the progressions just considered.  Each of
the $q$ residue classes leaves fewer than $k$ labels unused, so
the total number of unused labels is at most $(k-1)q\le(k-1)Q$.
Finally, if $kQ\le N$, each residue class has at least
$\lfloor N/q\rfloor\ge k$ labels.  Every label in that class
belongs to some $k$ consecutive labels of the class, proving
the assertion through a prescribed point.
\end{proof}

\begin{corollary}\label{rotation:prescribed-point}
Under the hypotheses of Theorem~\ref{hist:one-frequency}, let
$2\le k\le N$ and put $H_N=k(k-1)/N$.  Every prescribed point
of $P_N$ belongs to a $k$-point subset contained in a strip of
width at most
\begin{equation}\label{hist:one-frequency-modulus}
 2H_N\left[\omega_{f'}(H_N)+\frac{F_1}{g_*}\omega_g(H_N)\right].
\end{equation}
In particular, for each fixed $k$ these widths are $o(1/N)$
uniformly in $\omega$ and $\theta$, including rational frequencies.
If $f'$ and $g$ are Lipschitz, put
\[
 A_{f,g}=\operatorname{Lip}(f')
       +\frac{F_1}{g_*}\operatorname{Lip}(g).
\]
Then the width through every prescribed point is at most
\begin{equation}\label{hist:quadratic-code}
 \frac{2A_{f,g}k^2(k-1)^2}{N^2}.
\end{equation}
If $A_{f,g}>0$, every point therefore belongs to a strip of
width $1/N$ containing at least
$\lfloor(N/(2A_{f,g}))^{1/4}\rfloor$ points for all sufficiently
large $N$.  If $A_{f,g}=0$, then $f$ is constant and all
points are collinear.
\end{corollary}

\begin{proof}
Take $Q=\lfloor N/k\rfloor$.  Then $kQ\le N$ and
$H_Q<(k-1)k/N=H_N$.  The assertion follows from
Theorem~\ref{hist:one-frequency}, using monotonicity of the
moduli of continuity.  Continuity gives the uniform $o(1/N)$
statement, and the Lipschitz estimates give
\eqref{hist:quadratic-code}.
For the occupancy assertion, use
$k=\lfloor(N/(2A_{f,g}))^{1/4}\rfloor$ and
$k^2(k-1)^2\le k^4$.
\end{proof}

\begin{corollary}\label{rotation:near-partition}
Fix $k\ge2$, $f\in C^1(\mathbb T)$, and
$g\in C(\mathbb T;(0,\infty))$.  Uniformly in $\omega$ and
$\theta$, all but $o(N)$ points of $P_N$ can be partitioned
into $k$-point subsets, each contained in a strip of width
$o(1/N)$.  Consequently, after deletion of any $\alpha N$
points with fixed $\alpha<1/k$, at least
\[
 \left(\frac1k-\alpha-o(1)\right)N
\]
pairwise disjoint $k$-point subsets remain, each contained
in a strip of width $o(1/N)$.

If $f'$ and $g$ are Lipschitz, the following finite tradeoff holds
for every admissible $Q$: all but at most $(k-1)Q$ points
can be partitioned into $k$-point subsets of strip width at most
\begin{equation}\label{rotation:packing-tradeoff}
 \frac{2A_{f,g}(k-1)^2}{(Q+1)^2}.
\end{equation}
In particular, every choice with $\sqrt N=o(Q)$ and $Q=o(N)$ gives
the preceding almost complete partition into strips of
width $o(1/N)$ for fixed $k$.  The conclusion also holds with
growing tuple size $k=k_N=o(N^{1/4})$: all but $o(N)$ points
can be partitioned into $k_N$-point subsets, each contained
in a strip of width $o(1/N)$.
\end{corollary}

\begin{proof}
Write
$\sigma(t)=\omega_{f'}(t)+(F_1/g_*)\omega_g(t)$.
Since $\sigma(t)\to0$ as $t\downarrow0$, there are integers
$a_N\to\infty$, with $a_N\le\sqrt N$, such that
\[
 a_N\sigma((k-1)a_N/N)\longrightarrow0.
\]
For completeness, for all sufficiently large $N$ one may take
the largest integer $j\le\sqrt N$ such that
$\sigma((k-1)j/N)\le j^{-2}$.  Every fixed $j$ eventually
satisfies this condition, so this choice tends to infinity.
Let $Q_N=\lfloor N/a_N\rfloor$, which is admissible for large
$N$.  Theorem~\ref{hist:one-frequency} leaves at most
$(k-1)Q_N=o(N)$ points uncovered, while
\[
 N B_k(Q_N)
 \le 2(k-1)a_N\sigma((k-1)a_N/N)\longrightarrow0.
\]
There are therefore $(1/k-o(1))N$ disjoint tuples.
Each deleted point destroys at most one tuple, proving the
deletion assertion.  Finally, the Lipschitz bounds substituted
into \eqref{rotation:Q-bound} give
\eqref{rotation:packing-tradeoff}.
For $k_N=o(N^{1/4})$, take $Q=\lfloor N^{3/4}\rfloor$.
The number of uncovered points is at most
$(k_N-1)Q=o(N)$, and
$N B_{k_N}(Q)=O(A_{f,g} k_N^2/\sqrt N)=o(1)$.
\end{proof}

The same conclusions hold after perturbing every retained point by
Euclidean distance at most $\varepsilon_N=o(1/N)$: enlarging each
strip by $\varepsilon_N$ on both sides increases its width by
at most $2\varepsilon_N$.

If $f'$ and $g$ are H\"older continuous with exponent
$0<\alpha\le1$, the same bound gives
\begin{equation}\label{hist:holder-code}
 \text{anchored width}\le
 2\left([f']_{\alpha}+
       \frac{\|f'\|_\infty}{g_*}[g]_{\alpha}\right)
 \left(\frac{k(k-1)}N\right)^{1+\alpha},
\end{equation}
where $[a]_\alpha=\sup_{u\ne v}|a(u)-a(v)|/\dist(u,v)^\alpha$.
Here the strip can contain any prescribed point, for every $2\le k\le N$.
For a fixed smoothness class this is a polynomial saving, uniformly
in the frequency, for every fixed occupancy.

The residual identity \eqref{hist:residual} also identifies the
extra cancellation needed for a cubic rate.  At a phase
maximizing $f'$, the second derivative of $f$ vanishes.
A bounded-type frequency supplies both a return denominator
comparable to $N/k$ and an admissible starting phase within
$O(1/N)$ of that extremum.  At these return denominators,
the derivatives of the block sums $U_q$ remain uniformly
bounded.  These facts reduce both terms of the residual to
order $N^{-3}$ for fixed $k$.

Here $C^{r,1}$ denotes the class of functions with $r$ continuous
derivatives whose $r$th derivative is Lipschitz.

\begin{theorem}\label{hist:cubic-code}
Let $\omega$ be irrational with every continued-fraction coefficient
at most $A$.  Suppose $f\in C^{2,1}(\mathbb T)$ and
$g\in C^{1,1}(\mathbb T;(0,\infty))$.  Put
\[
 L_2=\operatorname{Lip}(f''),\qquad L_g=\operatorname{Lip}(g'),\qquad
 C=256(A+1)\left[L_2+\frac{\|f'\|_\infty L_g}{g_*}\right].
\]
For $2\le k\le(N+1)/2$,
\begin{equation}\label{hist:cubic-bound}
 w_k(P_N)\le \frac{Ck^6}{N^3},
\end{equation}
uniformly in $\theta$.
\end{theorem}

\begin{proof}
We first record two elementary estimates.  If $q$ is a convergent
denominator and $q^+$ is the next, then
\[
 |q\omega-p|<1/q^+,\qquad q^+\le(A+1)q.
\]
The first $m$ orbit points have covering radius
\begin{equation}\label{hist:covering}
 r_m\le\frac{3(A+1)}{2m}.
\end{equation}
Indeed, choose a convergent denominator $q\le m<q^+$.
The first $q$ multiples of $\omega$ lie within $1/q^+$ of a
permutation of the equally spaced $q$-grid.  Thus
$r_m\le1/(2q)+1/q^+\le3(A+1)/(2m)$.
For each convergent denominator one also has
\begin{equation}\label{hist:derivative-sum}
 \|U_q'\|_\infty\le L_g.
\end{equation}
To prove this, compare $g'(\psi+r\omega)$ with
$g'(\psi+rp/q)$ for $0\le r<q$.  Their summed errors are at most
$L_g(q-1)/(2q^+)\le L_g/2$.  The rational points permute the
$q$-grid, whose Riemann sum differs from $q\int_{\mathbb T}g'=0$
by at most $L_g/2$.  This proves \eqref{hist:derivative-sum}.

Choose the largest convergent denominator
$q\le Q=\lfloor(N-1)/(2(k-1))\rfloor$, and set $h=q\omega-p$.
The next denominator exceeds $Q$, so
\[
 |h|<\frac{2(k-1)}{N-1},\qquad
 \frac1q\le\frac{4(A+1)(k-1)}{N-1}.
\]
There are $M=N-(k-1)q\ge(N+1)/2$ allowable starting labels.
Choose $\varphi_*$ maximizing $f'$, so that $f''(\varphi_*)=0$.
By \eqref{hist:covering}, an allowed starting phase $\varphi$ lies
within $\delta\le3(A+1)/N$ of $\varphi_*$.  Use the line and
residuals from \eqref{hist:residual}, with $H=(k-1)|h|$.
Since $|f''(\varphi+u)|\le L_2(\delta+|u|)$, Taylor's formula gives
\[
 |f(\varphi+\ell h)-f(\varphi)-\ell h f'(\varphi)|
 \le L_2\left(\frac{\delta H^2}{2}+\frac{H^3}{6}\right).
\]
By \eqref{hist:derivative-sum},
$|U_q(\varphi+bh)-U_q(\varphi)|\le L_gb|h|$.
The remaining part of $R_\ell$ is therefore at most
$\|f'\|_\infty L_gH^2/(2g_*q)$ in absolute value.
The strip width is at most
\[
 L_2\left(\delta H^2+\frac{H^3}{3}\right)
 +\frac{\|f'\|_\infty L_g}{g_*q}H^2.
\]
Finally use $H\le4k^2/N$, $\delta\le3(A+1)/N$, and
$1/q\le8(A+1)k/N$.  Each resulting coefficient is bounded by the
stated $C$, giving \eqref{hist:cubic-bound}.
\end{proof}

For occupancy at width $1/N$, a horizontal strip near a maximum of
$f$ gives a stronger bound than inversion of
\eqref{hist:cubic-bound}.

\begin{proposition}\label{hist:horizontal-occupancy}
Suppose $\omega$ has continued-fraction coefficients at most $A$,
and $f\in C^{1,1}(\mathbb T)$.  Put
$L=\operatorname{Lip}(f')$ and $C_A=3(A+1)/2$.
If $C_A(k+1)/N\le1/2$, then
\begin{equation}\label{hist:horizontal-bound}
 w_k(P_N)\le\frac{LC_A^2(k+1)^2}{2N^2}.
\end{equation}
This estimate holds for every positive continuous $g$.
If $f$ is nonconstant, a strip of width $1/N$ therefore contains
at least $c_{f,A}\sqrt N$ points for all sufficiently large $N$,
where $c_{f,A}>0$.  If $f$ is constant, all the points are collinear.
\end{proposition}

\begin{proof}
At a maximum $\varphi_*$ of $f$, one has $f'(\varphi_*)=0$ and
\[
 0\le f(\varphi_*)-f(\varphi)
 \le\frac L2\operatorname{dist}(\varphi,\varphi_*)^2.
\]
The largest gap between the first $N$ phases is at most
$G=2r_N\le2C_A/N$.  The closed arc of radius
$\delta=C_A(k+1)/N$ centred at $\varphi_*$ contains at least $k$
phases.  Otherwise its at most $k$ gaps, including its boundary gaps,
would each have length at most $G$, giving $2\delta\le kG<2\delta$.
The corresponding ordinates lie in a horizontal strip of width
$L\delta^2/2$, proving the estimate.  For example, when $L>0$,
any fixed $0<c_{f,A}<\sqrt2/(C_A\sqrt L)$ gives the occupancy claim
for all sufficiently large $N$.
\end{proof}

The cubic estimate improves the fixed-$k$ rate, whereas
\eqref{hist:horizontal-bound} gives the stronger occupancy conclusion
at width $1/N$.  Both statements concern $k$ points in a single strip.

\subsection{Arbitrary subsets of the rotation configuration}
The return in Theorem~\ref{hist:one-frequency} works at every starting
label. We can therefore choose strips before any points are deleted
and group the surviving points afterwards (Figure~\ref{fig:subsets}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.48cm,y=.70cm,>=Latex,font=\small]
 \node[anchor=west,font=\bfseries] at (-1.15,1.06)
 {One return step, chosen before the deletions};
 \foreach \row in {0,1,2}{
  \pgfmathsetmacro{\yy}{-\row*1.24}
  \node[anchor=east] at (-.3,\yy) {$\row$};
  \foreach \m in {0,1,2}{
    \pgfmathsetmacro{\xx}{10*\m}
    \filldraw[fill=teal!5,draw=teal!50,rounded corners=2pt]
      (\xx+.35,\yy-.46) rectangle (\xx+9.65,\yy+.46);
    \foreach \j in {1,...,9}{
     \pgfmathtruncatemacro{\idx}{27*\m+3*(\j-1)+\row}
     \node[font=\scriptsize,inner sep=0pt,black!60] at (\xx+\j,\yy+.19) {\idx};
    }
  }
 }
 \foreach \row in {0,1,2}{
  \pgfmathsetmacro{\yy}{-\row*1.24-.17}
  \foreach \col in {0,1,2}{
   \pgfmathsetmacro{\xx}{10*\col}
   \foreach \j in {1,...,9}
    \draw[black!40] (\xx+\j,\yy) circle[radius=2.1pt];
  }
 }
 \foreach \row/\col/\oneA/\oneB/\oneC in
 {0/0/1/3/4,0/0/5/7/9,0/1/3/4/5,0/2/1/2/3,0/2/5/7/8,
  1/0/1/2/4,1/0/5/6/7,1/1/1/2/6,1/2/4/5/6,
  2/0/2/3/6,2/1/1/3/4,2/1/7/8/9,2/2/1/2/3,2/2/4/5/6,2/2/7/8/9}{
  \pgfmathsetmacro{\yy}{-\row*1.24-.17}
  \pgfmathsetmacro{\xx}{10*\col}
  \draw[teal,thick] (\xx+\oneA,\yy)--(\xx+\oneC,\yy);
  \foreach \j in {\oneA,\oneB,\oneC}
   \fill[teal] (\xx+\j,\yy) circle[radius=2.1pt];
 }
 \foreach \row/\col/\j in
 {0/1/6,0/1/9,0/2/9,1/0/8,1/0/9,1/1/7,1/2/8,1/2/9,2/0/7}{
  \pgfmathsetmacro{\yy}{-\row*1.24-.17}
  \pgfmathsetmacro{\xx}{10*\col+\j}
  \fill[gold] (\xx-.14,\yy-.1) rectangle (\xx+.14,\yy+.1);
 }
 \node[anchor=west,font=\scriptsize] at (-1.3,-3.70)
 {Open circles are deletions.\qquad Joined dots form a triple.\qquad Squares are unused labels.};
\end{tikzpicture}
\caption{Partition by residue and then by blocks. Here $N=81$,
$L=9$, $q=3$ and $k=3$. For example $\omega=1/3+1/200$ admits
this step. One strip contains every point of a shaded block.
After arbitrary deletions, consecutive surviving labels within
the block form triples, leaving at most two unused labels.
The triples need not be arithmetic progressions.}
\label{fig:subsets}
\end{figure}

\begin{corollary}[Common strips after arbitrary deletions]
\label{rotation:subsets}
Under the hypotheses of Theorem~\ref{hist:one-frequency}, fix
$2\le L\le N$ and put $h=L(L-1)/N$. One can partition $P_N$ into
fewer than $2N/L$ sets, each contained in a strip of width at most
\[
 b_L=2h\left[\omega_{f'}(h)+
           \frac{\|f'\|_\infty}{g_*}\omega_g(h)\right].
\]
For every $m$-point subset $S\subseteq P_N$ and every $2\le k\le m$,
one can group its points into disjoint $k$-tuples in these strips
with fewer than $2(k-1)N/L$ points left over.

If $f'$ and $g$ are Lipschitz, then
\[
 w_k(S)\le 32 A_{f,g}\frac{k^4N^2}{m^4}.
\]
Whenever $k^4N^2=o(m^3)$, all but $o(m)$ points of $S$ can be
partitioned into $k$-tuples of width $o(1/m)$, uniformly in $S$,
the frequency and the phase. For fixed $k$ this holds if
$m/N^{2/3}\to\infty$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{hist:one-frequency} with tuple size $L$ and
$Q=\lfloor N/L\rfloor$. Its step $q\le Q$ gives at least $L$
labels per residue class modulo $q$. Every run of $L$ successive
labels in a class lies in a strip of width at most $b_L$, since
$(L-1)/(Q+1)\le h$. Split each class into consecutive blocks of
size $L$ and a possible shorter final block. The latter lies in
the strip for the last full run of $L$ labels. A class of size $a$
gives $\lceil a/L\rceil<a/L+1$ blocks. Summing gives fewer than
$N/L+q\le2N/L$ blocks. Group the points of $S$ within each block,
leaving at most $k-1$ unused per block.

Under the Lipschitz hypotheses, $b_L\le2A_{f,g}L^4/N^2$.
Take $L=\min\{N,\lceil2(k-1)N/m\rceil\}$. If $L=N$ there is one
block. Otherwise the unused count is strictly less than $m$,
so at least one tuple exists. In both cases $L\le2kN/m$, which
gives the stated finite bound.

Finally, $k^4N^2=o(m^3)$ says that $kN/m=o((N^2/m)^{1/4})$.
Take $L$ to be the ceiling of the geometric mean of these two
scales. Then $kN/L=o(m)$ and $L^4/N^2=o(1/m)$.
\end{proof}

\subsection{Two phase coordinates}

The same construction \eqref{hist:code} is defined on $\mathbb T^2$
with $\theta,\omega\in\mathbb T^2$.  Assume the rotation by $\omega$
is dense, meaning that its orbit is dense in $\mathbb T^2$.
For functions on this torus use the Euclidean torus distance and
operator norm in the modulus of the Hessian.

With two phase coordinates, simultaneous Dirichlet approximation
gives a phase return of order $N^{-1/2}$.  The resulting quadratic
Taylor error has the critical order $N^{-1}$.  Its coefficient
vanishes at a maximum of the directional derivative of $f$.
The proof chooses an admissible starting phase approaching that
maximum and uses uniform convergence of the averages of
$\nabla g$ to zero.  Both residual coefficients then tend to
zero, yielding $o(N^{-1})$.

\begin{theorem}\label{hist:two-frequency}
Let $f\in C^2(\mathbb T^2)$ and
$g\in C^1(\mathbb T^2;(0,\infty))$, and fix a dense rotation
$\omega$.  For every fixed $k\ge2$,
\[
 \sup_{\theta\in\mathbb T^2}Nw_k(P_N)\longrightarrow0.
\]
\end{theorem}

\begin{proof}
Put $Q=\lfloor(N-1)/(2(k-1))\rfloor$.  Divide the unit square into
$s^2$ squares, where $s=\lfloor\sqrt Q\rfloor$.  Two of the first
$s^2+1$ orbit points occupy one square.  Their difference yields
$1\le q\le Q$ and a nonzero lift $h=q\omega-p$, $p\in\mathbb Z^2$,
with $\|h\|\le2\sqrt2/\sqrt Q$.  As $N\to\infty$, such denominators
$q$ tend to infinity, because the fixed dense rotation has no
nonzero integer return.  Put $e=h/\|h\|$ and
$M=N-(k-1)q\ge(N+1)/2$.

Choose $\varphi_*$ maximizing $D_e f$.  Then
$D_e^2f(\varphi_*)=0$.  Let $r_M$ be the covering radius of the
first $M$ orbit points; density implies $r_M\to0$.
An allowable starting phase $\varphi$ lies within $r_M$ of
$\varphi_*$.  Define
\[
 E_g(q)=\sup_\psi\left\|
 \frac1q\sum_{r=0}^{q-1}\nabla g(\psi+r\omega)\right\|,
 \qquad H=(k-1)\|h\|.
\]
Fit the line with slope
$N\|h\|D_e f(\varphi)/U_q(\varphi)$ through the first point of
this progression.  The residual identity \eqref{hist:residual},
with $hf'$ replaced by $\|h\|D_e f$, applies.  The first residual
term is bounded by
$H^2\omega_{D^2f}(r_M+H)/2$, since $D_e^2f$ vanishes at
$\varphi_*$.  The second is bounded by
$H^2(\|\nabla f\|_\infty/g_*)E_g(q)/2$.  Therefore
\begin{equation}\label{hist:two-frequency-finite}
 w_k(P_N)\le H^2\left[
 \omega_{D^2f}(r_M+H)+
 \frac{\|\nabla f\|_\infty}{g_*}E_g(q)\right].
\end{equation}
The Dirichlet bound gives
$H^2\le32(k-1)^3/(N-1)$.  Also $H\to0$ and $r_M\to0$.
Finally $E_g(q)\to0$: uniform ergodic averages for a dense torus
translation apply to each continuous partial derivative of $g$,
whose integral is zero.  One can see this directly by uniformly
approximating each derivative by a trigonometric polynomial;
the average of each nonconstant character is a geometric sum
converging uniformly to zero.  Every term in the bracket tends to
zero independently of $\theta$, proving the theorem.
\end{proof}

\subsection{A fixed step in any number of phase coordinates}
\label{sec:torus}

For triples a different choice of the return step works in every
finite dimension. Fix the step before choosing $N$. We arrange
that three successive points for this step have equal secant slopes
at one phase and a vertical span bounded away from zero. A nearby
triple then has a long side even though its horizontal span is of
order $1/N$.

Use \eqref{hist:code} on the flat torus $\T^d$. Suppose that
$\omega$ generates a dense rotation, $f\in C^1(\T^d)$ and $g$ is
continuous and positive. Write $r_m$ for the covering radius of
$0,\omega,\ldots,(m-1)\omega$. Put
\[
 u_q(\varphi)=\sum_{i=0}^{q-1}g(\varphi+i\omega),\qquad
 v_q(\varphi)=f(\varphi+q\omega)-f(\varphi)
\]
and define
\[
 \Delta_q(\varphi)=
 u_q(\varphi)v_q(\varphi+q\omega)
 -u_q(\varphi+q\omega)v_q(\varphi).
\]

\begin{theorem}[A fixed arithmetic triple]\label{thm:fixed-step}
If $f$ is nonconstant, some $q\ge1$ and some phase $\varphi_*$
satisfy
\[
 \Delta_q(\varphi_*)=0,\qquad
 v_q(\varphi_*),\,v_q(\varphi_*+q\omega)>0.
\]
Write $v_*$ for the sum of the two positive increments. For all
large $N$, uniformly in the initial phase, there is a triple
of labels $j,j+q,j+2q$ of width at most
\[
 \frac{2}{Nv_*}\,\omega_{\Delta_q}(r_{N-2q}).
\]
For Lipschitz $g$ this is $O(r_{N-2q}/N)$.
\end{theorem}

\begin{proof}
Choose a phase $\varphi_0$ and a unit vector $e$ with
$D_e f(\varphi_0)>4c>0$. Set $H(t)=D_e f(\varphi_0+te)$.
The component $(a,b)$ of $\{H>c\}$ containing zero is bounded,
since $f$ is bounded. Thus $H(a)=H(b)=c$.
Density gives arbitrarily late returns
$q\omega=\epsilon e_q\bmod\mathbb Z^d$ with
$\epsilon\downarrow0$ and $e_q\to e$ through unit directions.
Indeed, every tail visits each open cone truncated at a positive
radius. With $\bar g=\int_{\T^d}g$, set
\[
 R_q(t)=\frac{q\bar g}{\epsilon}\,
 \frac{v_q(\varphi_0+te_q)}{u_q(\varphi_0+te_q)}.
\]
The functions $R_q$ converge uniformly to $H$ on $[a,b]$.
The numerator difference quotient averages $D_{e_q}f$ along a
segment of length $\epsilon$. In the denominator $u_q/q\to\bar g$
uniformly by the character argument just used in dimension two.

For a sufficiently late return, $R_q$ is positive throughout
$[a,b]$ and a maximum $t_0$ lies at distance greater than
$\epsilon$ from both endpoints. The difference
$R_q(t+\epsilon)-R_q(t)$ is nonnegative at $t_0-\epsilon$
and nonpositive at $t_0$. A zero gives the required phase.
Fix this $q$. Choose $j<N-2q$ so that
$\varphi=\theta+j\omega$ lies within $r_{N-2q}$ of $\varphi_*$.
The determinant of the two successive displacement vectors is
$\Delta_q(\varphi)/N$ and the long side has length at least
$v_*/2$ for all large $N$. Division proves the width estimate.
\end{proof}

\begin{corollary}[Stability under anisotropic errors]\label{cor:anisotropic}
Keep any $N-o(N)$ labels. Allow horizontal perturbations $o(1/N)$
and vertical perturbations $o(1)$, both uniform in the labels,
and denote the resulting configuration by $\widetilde P_N$.
Then $Nw_3(\widetilde P_N)\to0$. The conclusion is uniform on
compact families of the stated data in the $C^1$, uniform and
torus topologies respectively, provided every limiting rotation
is dense.
\end{corollary}
\begin{proof}
Consider any convergent sequence of data. If the limiting $f$ is
constant, the vertical range $b_N$ tends to zero. Among $m=N-o(N)$
points the least span of three consecutive ordinates is at most
$2b_N/(m-2)$.

Otherwise fix $q,\varphi_*$ for the limiting data. For every fixed
neighbourhood of $\varphi_*$ a positive proportion of starting
phases lies in it for all large $N$, uniformly in the initial phase.
Indeed, take a continuous nonnegative test supported there with
positive integral. For any finite trigonometric approximation,
each nonzero frequency has its geometric-sum denominator bounded
away from zero along the sequence, by density of the limit rotation.
At most three candidate triples are destroyed per deleted label.
Thus surviving starting phases can be chosen to tend to $\varphi_*$.
The fixed-step determinants are $o(1/N)$ and the vertical spans
stay positive, by continuity in the data. Each horizontal difference
is $O(1/N)$, so bilinearity changes the determinant by $o(1/N)$
under the stated errors. This proves the limit along every convergent
subsequence of data, hence the uniform assertion.
\end{proof}

For instance, $g(\varphi)=a+b(\varphi+\omega)-b(\varphi)$ with
$a>\max b-\min b$ and $b$ continuous gives horizontal coordinates
$(ja+b(\theta+j\omega)-b(\theta))/N$. In this example the fixed-step
conclusion allows errors in height much larger than the strip width.

\section{Bourgain's strip-occupancy question}
\label{sec:bourgain}

The common-strip theorem reaches width $O(kD/n)$ for most prescribed
pairs in arbitrary configurations. For a fixed number of points,
the rotation theorems give a vanishing multiple of $1/n$, with
polynomial rates under additional smoothness. The four-point energy
bound gives a logarithmic saving while permitting collinear triples.
At general depth the cluster estimate controls each group larger
than half the allowed occupancy once it fits in a sufficiently
narrow strip.

\begin{question}
Does every sequence of $n$-point sets in the unit square have maximum
occupancy in strips of width $1/n$ tending to infinity?
Equivalently, is $\Phi_m(n)=o(1/n)$ for every fixed $m\ge4$?
\end{question}

At depth three, two narrow pairs cannot meet, so the finite block
estimate applies once enough such pairs have been located at
controlled relative velocity scales. For an arbitrary configuration the pairs may occur
at different velocities and different times. The common return
in Section~\ref{hist:quasiperiodic-section} makes a single direction
work throughout each tuple. The corresponding issue for arbitrary
sets is to force enough simultaneous encounters while retaining
control of those relative scales.

\end{document}